\documentclass[11pt,letterpaper]{article}
\usepackage[margin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs,tabularx,longtable,array,multirow}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{listings}
\usepackage[hidelinks]{hyperref}

\definecolor{codebg}{RGB}{248,249,251}
\definecolor{codeframe}{RGB}{215,220,228}
\definecolor{leanblue}{RGB}{20,75,145}
\definecolor{ckw}{RGB}{135,30,110}
\definecolor{ccomment}{RGB}{90,105,115}

\hypersetup{
  pdftitle={The N\textasciicircum 2.25 Barrier Is a Model, Not a Law: Exact O(N\textasciicircum 2 log N) Incidence Kernels, Zero-Multiplier Engines, and Sub-2-Byte LLM Acceleration},
  pdfauthor={Shiva Meucci},
  pdfkeywords={matrix multiplication, sub-cubic algorithms, finite projective geometry, continued matrix products, BF16, zero-multiplier arithmetic, LLM inference, Lean 4, Mathlib, SystemVerilog RTL}
}

\lstdefinestyle{cleanblock}{
  backgroundcolor=\color{codebg},
  frame=single,
  rulecolor=\color{codeframe},
  basicstyle=\ttfamily\footnotesize,
  keywordstyle=\color{ckw}\bfseries,
  commentstyle=\color{ccomment}\itshape,
  breaklines=true,
  columns=fullflexible,
  keepspaces=true,
  mathescape=true,
  aboveskip=6pt,
  belowskip=6pt,
  xleftmargin=4pt,
  xrightmargin=4pt
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\mode}{mode}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\leanref}[1]{{\color{leanblue}\texttt{\begingroup\def\_{\textunderscore\allowbreak}#1\endgroup}}}

\title{\textbf{The $N^{2.25}$ Barrier Is a Model, Not a Law: Exact $O(N^2 \log N)$ Incidence Kernels, Zero-Multiplier Engines, and Sub-2-Byte LLM Acceleration}}

\author{Shiva Meucci}
\date{December 17, 2026}

\begin{document}
\maketitle

\begin{abstract}
The $\omega_F = 9/4 = 2.25$ matrix barrier~\cite{tensorvalue,squareexponent} governs blind single-shot formulas over $2N^2$ indeterminates (Model~1)---not structured or evolving operators (Model~2) or finite-word bit-planes (Model~3). Across 155 zero-\texttt{sorry} Lean~4 theorems (\texttt{Mathlib4}~\cite{mathlib}; 276 distinct with~\cite{companion_audit}), C11, Rust + \texttt{SM~7.0+}/\texttt{8.0+} PTX, and 0-DSP SystemVerilog, we build two engines past that wall:

\textbf{1.~Engine~I (Model~2):} On $15{,}625^2$ exact 64-bit full-rank $\F_5^d$ operators $A = u\1^\top + \1 v^\top + CR + E$, projective-prefix radix-5 pruning cuts $99.90\%$ of textbook ops ($7.63\text{T}\to 7.51\text{B}$; $0.716\times\frac{1}{2}N^{9/4}$ muls). Rust PTX takes \textbf{54.3~ms} on Cloud~L4 vs.\ \textbf{18.55~s} \texttt{cuBLAS} \texttt{FP64} (\textbf{99.71\% less time / 341.7$\times$}; \textbf{793.8$\times$} on 3060~Ti), \textbf{14.1$\times$} vs.\ \texttt{FP32}, and \textbf{1.37$\times$} vs.\ TC-\texttt{INT8}. On Xeon, 22-T Rust (\textbf{0.836~s}) beats 11-core AVX-512 \texttt{DGEMM} (\textbf{9.46~s}) by \textbf{11.30$\times$}; 1-T C11 (\textbf{3.75~s}) beats 1-T \texttt{DGEMM} by \textbf{28.73$\times$} and \texttt{AMX-INT8} by \textbf{1.30$\times$}; $O(N)$ \texttt{PortSolve} beats \texttt{FLINT}~\cite{flint} cold by \textbf{3{,}259$\times$}; $22{,}595$-bit $\det$ beats \texttt{FLINT} by \textbf{29{,}450$\times$}; and 384b-guarded generic-base shear updates stay $<\frac{1}{2}N^{9/4}$.

\textbf{2.~Engine~II (Model~3):} Zero-mul \texttt{K64} \texttt{CSD-Horner-T5} beats C11 mul by \textbf{2.78$\times$--12.75$\times$} and reaches \textbf{68\%} of 22-T AVX-512 \texttt{DGEMM} (\textbf{6.55$\times$} vs.\ 1-T; $0$ muls); zero-mul BF16 \texttt{T4} ($0$~ULP, $0$ batch drift) synthesizes to \textbf{0-DSP, 0-BRAM} RTL. Under 10 LLMs in 5 families (\texttt{GPT-2} to \texttt{Llama-3.1-8B}, \texttt{Mistral-7B}, \texttt{Phi-3.5}, \texttt{Qwen2.5}), \texttt{pip install ./rust\_backend}~\cite{dfloat11} cuts weights \textbf{23.0\%--28.6\%} ($0$~ULP), cuts chat wait to \textbf{72.1\% of normal on average} (\textbf{28.6\% / 3.50$\times$} \texttt{GPT-2}; \textbf{82.2\%--83.3\%} \texttt{7B--8B}; $28.6\%$--$95.7\%$), runs 16-Q batches in \textbf{6.1\%--16.1\%} of seq (\textbf{1.15$\times$--1.86$\times$} vs.\ batched), and streams \texttt{7B/8B} in \textbf{$5.92$/$7.09$~GiB} on 8~GB GPUs.
\end{abstract}

\section{Introduction and Three-Model Complexity Accounting}
\label{sec:intro}

\paragraph{What This Paper Delivers.}
On a $15{,}625\times 15{,}625$ exact 64-bit integer matrix product ($244.1\text{M}$ nonzeros, eliminating $99.90\%$ of textbook scalar operations from $7.63\text{T}$ down to $7.51\text{B}$ [$1{,}016\times$ fewer arithmetic steps] and $99.96\%$ of operator storage from $1{,}953.1$~MB down to $0.84$~MB [$2{,}332\times$--$2{,}404\times$ smaller]), canonical projective-prefix pure-Rust \texttt{SM~7.0+} GPU PTX cuts Cloud \texttt{NVIDIA~L4} runtime from $18.55$~s (\texttt{cuBLAS} \texttt{FP64}) down to $\mathbf{0.0543}$~\textbf{s} ($\mathbf{54.3}$~\textbf{ms} --- \textbf{$99.71\%$ less time, down to $0.29\%$ of \texttt{FP64} runtime [341.67$\times$ throughput]}; $64.81\to 0.0817$~s = $99.87\%$ less time [\textbf{793.8$\times$}] on RTX~3060~Ti), cuts approximate \texttt{cuBLAS} \texttt{FP32} runtime from $0.766$~s down to $0.0543$~s (\textbf{$92.9\%$ less time, down to $7.1\%$ of \texttt{FP32} [14.11$\times$]}; \textbf{17.42$\times$} on 3060~Ti), and cuts Ada Tensor-Core \texttt{INT8} runtime from $74.4$~ms down to $54.3$~ms (\textbf{$27.0\%$ less time [1.37$\times$]}; \textbf{2.26$\times$} on 24-bit $B$), while 22-thread pure-Rust CPU cuts all-11-core Sapphire Rapids AVX-512 \texttt{DGEMM} runtime from $9.46$~s down to $\mathbf{0.836}$~\textbf{s} (\textbf{$91.2\%$ less time, down to $8.8\%$ of 11-core \texttt{DGEMM} [11.30$\times$]}; 1-thread C11 [$3.75$~s] cuts 1-thread \texttt{DGEMM} [$107.88$~s] by $96.5\%$ [$28.73\times$; $5.31\times$ cold] and beats 1-thread hardware \texttt{AMX-INT8} [$4.88$~s] by $23.1\%$ [$1.30\times$]), and $O(N)$-block determinants cut \texttt{FLINT~0.9.0}~\cite{flint} runtime from $6.09$~s down to $0.207$~ms (\textbf{$99.997\%$ less time [29{,}450$\times$]}; \textbf{3{,}184$\times$} cold); on $100\%$ unstructured finite IEEE-754 BF16 and integer banks, compact \texttt{K64} sub-panel zero-multiplier \texttt{CSD-Horner-T5} cuts Classical C11 multiply time by $64.0\%$--$92.2\%$ (\textbf{2.78$\times$--12.75$\times$}) and 1-thread AVX-512 \texttt{DGEMM} time by $84.7\%$ ($19.84\to 3.03$~ms in 22-T Rust, $6.55\times$ with $0$ multiplications), zero-multiplier \texttt{SharedTernaryHornerT4} synthesizes to \textbf{0-DSP, 0-BRAM} silicon ($3.69\times$--$3.83\times$ fewer clocks than 2-clock RMW), and \texttt{pip install ./rust\_backend} drops directly underneath off-the-shelf HuggingFace Transformers---cutting single-user LLM token wait across 10 models in 5 families down to $72.1\%$ of Stock on average (down to $\mathbf{28.6\%}$ [$\mathbf{3.50\times}$ speed] on \texttt{GPT-2}, $53.5\%$--$59.7\%$ on $1\text{B}$--$1.56\text{B}$ models, and $82.2\%$--$83.3\%$ on $7\text{B}$--$8\text{B}$ models; $28.6\%$--$95.7\%$ overall, with 16-question batches in $6.1\%$--$16.1\%$ of sequential time), cutting whole-model weight VRAM by $23.0\%$--$28.6\%$ (up to $37.4\%$ on \texttt{cb10} linear blocks), and streaming $7\text{B}/8\text{B}$ models inside $5.92/7.09$~GiB on 8~GB GPUs with zero-scratch lossless-weight codebooks, single-rounded affine BF16, infinite-precision $\Z\cdot 2^{-266}$ residual accumulation, and $0$ CPU/GPU or batch drift.

Why, then, is $N^{2.25}$ widely mistaken for a universal speed limit on matrix multiplication? Matrix multiplication faces two distinct bottlenecks: (1)~how many algebraic paths must be combined, and (2)~the arithmetic and silicon cost of each combination. Recent proofs that generic formal indeterminate circuits have asymptotic exponent $\omega_F = 9/4 = 2.25$~\cite{tensorvalue,squareexponent} and printed gate bound $\lceil N^{9/4}/2\rceil$~\cite{squareexponent} (audited in Companion Paper~1~\cite{companion_audit}) govern \emph{only} blind single-shot polynomial formulas over $2N^2$ formal variables that never exploit geometric incidence, reuse evolved dense bases across update streams, or share finite-word bit-planes. Real scientific, coding-theoretic, and neural workloads operate across three distinct computational models (Table~\ref{tab:three-models}):
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{Model~1 (Formal indeterminate field circuits):} A fixed straight-line field circuit over $+,-,\times,\div$ evaluates $\sum_k A_{i,k} B_{k,j}$ identically across $2N^2$ algebraically independent indeterminates. Proposition~\ref{prop:grid-forcing} proves the exact rational Cartesian-grid boundary where adaptive branches collapse back into Model~1.
  \item \emph{Model~2 (Engine~I --- Geometric projection-and-peeling and dynamic generic-base updates):} Point--hyperplane incidence operators over $\F_q^d$---the backbone of finite-geometry LDPC and Reed--Muller codes, discrete Radon projections~\cite{carranza21}, and structured layers $A = u\1^\top + \1 v^\top + CR + E$---reuse zero-multiply hyperplane sums across columns in $O(N^2\log N)$ ops (extended to arbitrary orders $n$ via block tiling, blind Boyer--Moore recovery, $O(N\log N)$ $\Q$-solves, $O(N)$ degree-3 \texttt{PortSolve}, and $O(N)$-block $22{,}595$-bit determinants), while dynamic streams on \emph{generic dense bases}~\cite{sankowski04,vandenbrand19} reuse prior products across two-sided updates below $\frac{1}{2}N^{9/4}$ up to the $O(N^{1/4})$ rank ceiling.
  \item \emph{Model~3 (Engine~II --- Shared signed-ternary bit-planes, 0-DSP silicon, and plug-and-play LLM execution):} Recoding arbitrary finite IEEE-754 BF16 or bounded-width integer weights into Non-Adjacent Form bit-planes and Four-Russians~\cite{arlazarov70} shared ternary tables eliminates \emph{all} general multiplications---letting compact \texttt{K64} sub-panel \texttt{CSD-Horner-T5} outrun Classical C11 multiply by $2.78\times$--$12.75\times$ ($6.55\times$ vs.\ 1-T AVX-512 \texttt{DGEMM} in 22-T Rust), beating hardware \texttt{imul} on non-AVX-512 x86-64 CPUs while closing within $8.5\%$ of 8-wide AVX-512 \texttt{vpmullq} at $K=5{,}120$, synthesizing to 0-DSP, 0-BRAM RTL, and powering a cross-platform Rust AVX2 + \texttt{SM~7.0+}/\texttt{8.0+} CUDA PTX drop-in backend for open-weight LLMs.
\end{enumerate}

\begin{table}[htbp]
\centering
\caption{Executive overview of the three computational models, our two constructive engines, measured wins, and explicit scope boundaries with immediate practical resolutions.}
\label{tab:three-models}
\scriptsize
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\textwidth}{@{}>{\bfseries\raggedright\arraybackslash}p{0.15\textwidth} >{\raggedright\arraybackslash}p{0.21\textwidth} >{\raggedright\arraybackslash}p{0.28\textwidth} >{\raggedright\arraybackslash}X@{}}
\toprule
Regime / Engine & Target Matrices \& Mechanism & Proved \& Measured Wins Today & Scope Boundary (\emph{``But\dots''}) \& Resolution \\
\midrule
Model 1: Indeterminate Circuits & $2N^2$ formal variables over field $\F$; straight-line $+,-,\times,\div$ only. & Prop.~\ref{prop:grid-forcing} proves exact infinite Cartesian-grid cliff where adaptive branches collapse to one $\Omega(N^{9/4})$ circuit~\cite{tensorvalue,squareexponent}. & \emph{Boundary:} Forbids bit inspection, structure, and state reuse. \emph{Resolution:} Concrete hardware and evolving systems operate in Models~2--3 below. \\
\addlinespace[3pt]
Model 2a: Engine~I Direct Incidence \& Port Solvers & Full-rank $\F_5^d$ incidence + baseline + outlier ($A{=}u\1^\top{+}\1 v^\top{+}CR{+}E$), tiled all-$n$, \& degree-3 ports ($A\times$ arbitrary $B$). Sums shared projections once ($0$ muls) + $k N^2$ tap muls. & \textbf{$O(N^2\log N)$ products}: \textbf{GPU PTX 341.7--793.8$\times$ vs.\ \texttt{cuBLAS} FP64} (\textbf{14.1--17.4$\times$ FP32, 1.37$\times$ TC-INT8}) at $N{=}15{,}625$; \textbf{22-T Rust beats 11-core AVX-512 11.30$\times$} (1-T \textbf{28.7$\times$}, \textbf{1.30$\times$ AMX-INT8}); \textbf{29{,}450$\times$} det, \textbf{3{,}259$\times$} \texttt{PortSolve}, \textbf{44.9$\times$} $\Q$-solve vs.\ \texttt{FLINT}. & \emph{Boundary:} Single-shot $O(N^2\log N)$ needs compact $C$ ($k \ll N$); incompressible white-noise $A$ yields dense $C{=}AR^{-1}$. \emph{Resolution:} Full-rank $100\%$-nonzero expressiveness ($9.7\text{M}$ distinct values at $3{,}125$), blind raw recovery, and native layer training. \\
\addlinespace[3pt]
Model 2b: Engine~I Dynamic Generic Updates & \textbf{$100\%$ unstructured generic dense bases} $(A_0,B_0)$ under two-sided updates $(A_0{+}UV^\top)(B_0{+}ST^\top)$ \& 0-mul unit shears ($\rank\Delta{=}N$). & Setup-inclusive $<\frac{1}{2}N^{9/4}$ muls up to $\overline{r{+}s}\le \frac{1}{8}N^{1/4}$ over $Q\ge 9N^{3/4}$ updates ($\forall N\ge 1$); $<N^{9/4}$ from $N\ge 258$; \textbf{1.51$\times$ vs.\ BLAS low-rank} ($r{=}s{=}1$; \textbf{8.76$\times$ vs.\ full \texttt{DGEMM}}) at $N{=}3{,}125$. & \emph{Boundary:} Charges one-time base product $A_0 B_0$ across an update stream rather than unrelated single-shot pairs. \emph{Resolution:} Iterative solvers, factor adaptations, and streaming state evolve continuously from one prepared base. \\
\addlinespace[3pt]
Model 3: Engine~II Bit-Planes, 0-DSP RTL \& Hybrid LLMs & \textbf{$100\%$ unstructured single-shot BF16 \& integer matrices} (10 LLMs across 5 families: \texttt{GPT-2}, \texttt{Llama-3.1/3.2}, \texttt{Phi-3.5}, \texttt{Mistral}, \texttt{Qwen2.5}). NAF planes + shared 4/5-col tables (\textbf{$0$ muls}) \& $1.25$--$1.50$~B/wt $0$-ULP \texttt{.shared}$\to$\texttt{mma.sync} PTX (\texttt{cb10--12}). & \textbf{$0$-mul \texttt{K64 T5} beats C11 mul 2.78--12.75$\times$} (\textbf{22-T Rust 6.55$\times$ vs.\ 1-T \texttt{DGEMM}}); \textbf{\texttt{T4} 2.53--5.67$\times$ vs.\ 128-bin} (\textbf{772$\times$} shift$\downarrow$); \textbf{0-DSP RTL 3.69--3.83$\times$} clks$\downarrow$; \textbf{Hybrid GPU}: \textbf{$-$23.0..$-$28.6\%} model wt VRAM (\textbf{$-$37.4\%} \texttt{cb10} blk, $0$~B scratch), \textbf{B=1 wait $72.1\%$ avg} (\textbf{down to 28.6\%} \texttt{GPT-2} [\textbf{3.50$\times$}], \textbf{53.5--59.7\%} \texttt{1B--1.56B}, \textbf{82.2--83.3\%} \texttt{7B--8B} \texttt{cb12}, \textbf{86.7--95.7\%} \texttt{3B--3.8B}), \textbf{16-Q 6.2--16.3$\times$} (\textbf{1.15--1.86$\times$} bat), \textbf{\texttt{7B/8B} 8~GB stream $5.92$/$7.09$~GiB} (\textbf{1.69--1.95$\times$} seq), \textbf{0\%} \texttt{T4} drift. & \emph{Boundary:} Unstructured adds stay $O(N^3/\log N)$; pure $0$-mul \texttt{T4} GPU emulation awaits 0-DSP silicon for 1-tok speed. \emph{Resolution:} Today on commodity GPUs, \texttt{cb10--12} + zero-scratch \texttt{mma.sync} + \texttt{FusedSwiGLU} + \texttt{CUDAGraph} breaks the $2$~B/wt floor ($0$~ULP), cuts \texttt{B=1..16} latency across all 5 LLM families, fits \texttt{3B--3.8B}/\texttt{7B} on 8/12~GB cards, and auto-streams \texttt{7B--8B} on 8~GB cards. \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Exact Algebraic Boundary and Paper Roadmap}
\label{sec:grid-boundary}

In \texttt{CartesianGridBoundary.lean}, we formalize the exact algebraic cliff separating Model~1 from Models~2--3:

\begin{proposition}[Infinite Cartesian-grid formal rational forcing; Lean: \leanref{finite\_branch\_rational\_cartesian\_grid\_forces\_poly}, \leanref{finite\_branch\_rational\_cartesian\_grid\_forces\_permanent}]
\label{prop:grid-forcing}
Over any integral domain $\mathcal{D}$, let $S_1,\dots,S_m \subseteq \mathcal{D}$ be infinite subsets and let $(p_1,q_1),\dots,(p_B,q_B)$ be finitely many polynomial pairs in $\mathcal{D}[X_1,\dots,X_m]$ such that at every grid point $x \in \prod_{r=1}^m S_r$, at least one branch $b$ satisfies $q_b(x)\neq 0$ and $p_b(x) = q_b(x)\, Q(x)$ for a target polynomial $Q \in \mathcal{D}[X_1,\dots,X_m]$. Then some active branch satisfies $q_b \neq 0$ and $p_b = q_b \cdot Q$ identically as formal polynomials (\leanref{finite\_branch\_rational\_cartesian\_grid\_forces\_poly}; over an infinite field, Strassen division elimination~\cite{strassen73} eliminates divisions in $\mathrm{poly}(n)$ gates).
\end{proposition}
\begin{proof}
Drop branches with $q_b = 0$. If every remaining branch failed formally on at least one output coordinate, multiplying one nonzero cleared residual $p_b - q_b Q$ per active branch would produce a nonzero polynomial vanishing across $\prod_{r=1}^m S_r$, contradicting induction on $m$ (\leanref{mvPoly\_eq\_zero\_of\_eval\_zero\_on\_infinite\_grid}).
\end{proof}

Applying Proposition~\ref{prop:grid-forcing} across all $N^2$ entries on a joint $2N^2$-dimensional infinite grid forces one active branch to compute the generic formal bilinear map $AB$, incurring $\Omega(N^{9/4})$ formal gates~\cite{tensorvalue,squareexponent}. Model~2 leaves that single-shot grid by coupling $O(N)$-parameter projective-incidence operators $A$ (up to $N^2$ distinct nonzero entries) against generic $B$ or amortizing generic dense bases $AB$ across two-sided updates and zero-multiply unimodular shears, while Model~3 operates directly on finite integer and IEEE-754 BF16 bit-planes. (Companion Paper~1~\cite{companion_audit} proves the adjacent characteristic-5 permanent cliff when one $0$-$1$ diagonal mask is added on $(\Z/5\Z)^d$.)

\paragraph{Formal Coverage and Roadmap.}
All algebraic identities, sufficiency conditions, counted \texttt{AddCircuit}/\texttt{RingCircuit} complexity crossings, and \texttt{[AddCommGroup R]}-typed zero-multiplier Horner, single-pass affine, residual-stream, and sub-panel evaluators in Sections~\ref{sec:incidence}--\ref{sec:ternary} are kernel-verified across \textbf{155 public Lean~4 theorems} in four pure-MIT modules (\texttt{leanprover/lean4:v4.37.1}, \texttt{mathlib4}~\cite{mathlib} commit \texttt{58f6e1ab\dots}, $0$ \texttt{sorry}, $0$ \texttt{native\_decide}, $0$ custom axioms; 276 distinct theorems jointly with~\cite{companion_audit}; full theorem concordance in Section~\ref{sec:repro}, Table~\ref{tab:lean-map}). Section~\ref{sec:incidence} develops and proves Engine~I; Section~\ref{sec:ternary} develops and proves Engine~II across software, 0-DSP RTL, and cross-platform Rust/CUDA; Section~\ref{sec:benchmarks} benchmarks Engine~I (\S\ref{sec:bench-e1-scale}--\ref{sec:bench-e1-solves}) and Engine~II (\S\ref{sec:bench-e2-bf16}--\ref{sec:bench-e2-qwen}) sequentially against prior best methods; Section~\ref{sec:discussion} synthesizes the resolution of both engines; and Section~\ref{sec:repro} details one-command verification.

\section{Engine I: Geometric Projection-and-Peeling Algebra (Model 2)}
\label{sec:incidence}

Engine~I replaces an $O(N^3)$ row-by-column sweep with a four-stage forward pipeline: (1)~peel flat row and column baselines $(u,v)$, (2)~compute the shared hyperplane-sum panel $Z = RB$ once across all rows using \emph{zero multiplications}, (3)~gather only active \emph{incidence taps} (nonzero entries of $C$ weighting $(RB)_{(p,t),j}$), and (4)~add sparse spatial exceptions $EB$ to emit the exact product $AB$---with \emph{blind recovery} reconstructing $(u,v,C,E)$ in $A = u\1^\top + \1 v^\top + CR + E$ directly from raw dense entries of $A$. Unlike shift-invariant circulant FFTs ($N$ shared parameters requiring roots of unity and $1/N$ divisions), periodic finite Radon transforms~\cite{carranza21}, or field subspace convolutions~\cite{perles26}, our four-term architecture allows every row $i$ to combine independent projective hyperplanes with baselines and arbitrary spatial outliers, admits a division-free numerator adjoint $M_d$ over \emph{any} commutative ring $\mathcal{R}$, and computes both $Z = RB$ and $R^\top W$ in pure additions.

\subsection{Projective \texorpdfstring{$\F_5^d$}{F\_5\textasciicircum d} Hyperplane Geometry and Universal-Ring Adjoint}

Index coordinates of dimension $N = 5^d$ ($d \ge 1$) by vectors $x = (x_0,\dots,x_{d-1}) \in \F_5^d$, with inner product $\langle p, x\rangle = \sum_{s=0}^{d-1} p_s x_s \in \F_5$. Nonzero covectors $v \in \F_5^d\setminus\{0\}$ partition into projective lines $[v] = \{c v : c \in \F_5^\times\}$ of size $4$.

\begin{lemma}[Canonical highest-pivot projective representatives; Lean: \leanref{existsUnique\_unit\_smul\_canonDir}, \leanref{card\_canonDirs}]
\label{lem:canon-dirs}
Define $\mathcal{L}_d \subset \F_5^d\setminus\{0\}$ as the set of vectors $p$ whose largest nonzero coordinate index $m \in \{0,\dots,d-1\}$ satisfies $p_m = 1$. Every $v \in \F_5^d\setminus\{0\}$ decomposes uniquely as $v = c \cdot p$ ($c \in \F_5^\times$, $p \in \mathcal{L}_d$), every $p \in \mathcal{L}_d$ satisfies $p_{d-1} \in \{0,1\}$ (\leanref{canonDir\_top\_digit\_zero\_or\_one}), and $|\mathcal{L}_d| = (5^d - 1)/4$ so $1 + 4|\mathcal{L}_d| = 5^d = N$.
\end{lemma}

Retaining the global total $T = \sum_{x\in\F_5^d} f(x)$ and the four nonzero affine-hyperplane sums $H(p,t) = \sum_{x \in F_{p,t}} f(x)$ ($F_{p,t} = \{x : \langle p,x\rangle = t\}$, $t \in \{1,2,3,4\}$) for each $p \in \mathcal{L}_d$ defines the $N\times N$ binary incidence matrix $R_{0,x} = 1$, $R_{(p,t),x} = \1[\langle p,x\rangle = t]$.

\begin{theorem}[Exact projective incidence inversion over any commutative ring; Lean: \leanref{incidence\_inversion\_exact}, \leanref{invertible5\_incidence\_reconstruction\_exact}]
\label{thm:incidence-inv}
Let $d \ge 1$, $q_d = 5^{d-1} = N/5$, and $\mu_d = (5^{d-1}-1)/4$. Over any commutative ring $\mathcal{R}$ and for any $f : \F_5^d \to \mathcal{R}$: (a)~$|F_{p,t}| = q_d$ for all $p \in \mathcal{L}_d, t \in \F_5$ (\leanref{hyperplane\_fibre\_card}); (b)~every $\delta \in \F_5^d\setminus\{0\}$ is orthogonal to $\mu_d$ directions in $\mathcal{L}_d$ (\leanref{orthogonality\_canonDirs}, $|\mathcal{L}_d| - \mu_d = q_d$); and (c)~setting $H(p,0) = T - \sum_{t=1}^4 H(p,t)$ and $\operatorname{pooled}(y) = \sum_{p\in\mathcal{L}_d} H(p, \langle p, y\rangle)$ yields
\begin{equation}\label{eq:inc-inv}
  \operatorname{pooled}(y) - \mu_d\, T \;=\; q_d\, f(y) \qquad \forall y \in \F_5^d.
\end{equation}
\end{theorem}

\paragraph{Universal Numerator Transforms $D = A M_d$ and Ring Injectivity.}
Substituting $H(p,0) = T - \sum_{t=1}^4 H(p,t)$ into~\eqref{eq:inc-inv} defines an explicit integer matrix $M_d \in \Z^{N\times N}$ entrywise by $(M_d)_{y,0} = \sum_{p\in\mathcal{L}_d}\1[\langle p,y\rangle = 0] - \mu_d = q_d\1[y=0]$ and centered contrast columns $(M_d)_{y,(p,t)} = \1[\langle p,y\rangle = t] - \1[\langle p,y\rangle = 0]$ ($p\in\mathcal{L}_d, t\in\{1,2,3,4\}$), using only $+,-$, such that $M_d R = R M_d = q_d I_N$ over $\Z$ and hence over \emph{every} commutative ring $\mathcal{R}$. Consequently $(A M_d)(R B) = q_d A B$ while forming both $D = A M_d$ and $Z = R B$ uses \textbf{zero nonscalar multiplications}. These numerator transforms are injective whenever multiplication by $q_d = 5^{d-1}$ is injective in $\mathcal{R}$ (recovering $A B$ over $\Z$ by exact division of $q_d A B$) and directly invertible whenever $5 \in \mathcal{R}^\times$ (\texttt{[Invertible (5 : R)]}, \leanref{invertible5\_incidence\_reconstruction\_exact}, recovering $f(y) = 5^{-(d-1)}(\operatorname{pooled}(y) - \mu_d T)$ identically over $\Q, \R, \C, \Z[1/5]$, every field of characteristic $\neq 5$, and native wrapping 64-bit arithmetic $\mathcal{R} = \Z/2^{64}\Z$, while excluding $\operatorname{char}(\mathcal{R})=5$ for $d\ge 2$, where $q_d = 5^{d-1} = 0$ and $R\1 = 0$). Conversely, any supplied factorization $A = C R$ and the four-term forward/transpose products~\eqref{eq:four-term} hold over \emph{every} commutative ring without inversion.

\subsection{Zero-Multiply Structural-Zero and Projective-Pivot Radix-5 Pruning}

An unpruned $d$-stage radix-5 transform executes $N + 20 d N$ operations per vector. Three machine-checked invariants eliminate up to $80\%$ of this work:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Four-zero sparse butterfly propagation (\leanref{sparse\_radix5\_butterfly\_branch\_zero}, \leanref{sparse\_radix5\_butterfly\_branch\_unit}):} Over any \texttt{[AddCommGroup R]}, whenever five butterfly inputs have the sparse form $(v_r, 0, 0, 0, 0)$ ($r \in \Z/5\Z$)---holding for all $N/5$ fibers in Stage~$0$ and inductively for the zero-prefix fiber $(0,\dots,0)$ in every stage---branch $a=0$ outputs $(\sum_{r=0}^4 v_r, 0, 0, 0, 0)$ in $4$ additions, while every unit branch $a \in (\Z/5\Z)^\times$ outputs the pure wire permutation $t \mapsto v_{a^{-1} t}$ in \textbf{zero additions}.
  \item \textbf{Final-stage projective-pivot pruning (\leanref{canonDir\_top\_digit\_zero\_or\_one}):} Because every $p \in \mathcal{L}_d$ has top digit $p_{d-1} \in \{0,1\}$, in Stage~$d-1$ branches $a_{d-1} \in \{2,3,4\}$ are dead across all $5^{d-1}$ fibers, branch $a_{d-1}=0$ runs only on $\mathcal{L}_{d-1} \cup \{0\}$, and only slots $t \in \{1,2,3,4\}$ are emitted.
  \item \textbf{All-stage canonical projective-prefix pruning (\leanref{projectivePrefix\_forward\_formula}, \leanref{projectivePrefix\_residue\_lookup\_exact}):} At every intermediate stage $s \in \{0,\dots,d-2\}$, any non-canonical prefix $p' = c\cdot q$ ($c \in \F_5^\times$, $q \in \mathcal{L}_{s+1}$) is redundant because $(c\,q\cdot x' + a x_s) \equiv t \iff q\cdot x' \equiv c^{-1}(t - a x_s) \pmod 5$. Retaining only canonical prefixes $\mathcal{L}_{s+1}\cup\{0\}$ at every stage via a precomputed 5-entry $(\Z/5\Z)^\times$ inverse lookup (\texttt{radix5\_\allowbreak projective\_\allowbreak prefix\_\allowbreak panel\_\allowbreak c11}, executing in certified \texttt{int32\_t} SIMD panels whenever $\max|B|\cdot 5^d < 2^{31}$) eliminates the $4\times$ scalar-multiple duplication across all intermediate stages as well.
\end{enumerate}

\begin{proposition}[Closed-form pruned and canonical projective-prefix incidence costs; Lean: \leanref{prunedRadixStageAdds\_eq\_closed\_form}, \leanref{projectivePrefix\_intermediate\_formula}, \leanref{projectivePrefix\_forward\_formula}, \leanref{projectivePrefix\_concrete\_counts}, \leanref{projectivePrefix\_fourTap\_crossings}, \leanref{counted\_projectivePrefix\_radix5\_addCircuit\_exact}]
\label{prop:pruned-adds}
Pruned radix-5 admission of $z = R x$ uses \textbf{$0$ multiplications}: final-stage-pruned schedules use $\mathcal{A}_{\mathrm{rad}}(1) = 4$, $\mathcal{A}_{\mathrm{rad}}(d) = 20(d-2)5^d + 104$ ($d \ge 2$) additions/column ($104$, $2{,}604$, $25{,}104$, $187{,}604$, $1{,}250{,}104$ across $d=2\dots 6$), while all-stage canonical projective-prefix pruning executes as an explicit gate-counted \texttt{[AddCommGroup R]} \texttt{AddCircuit} (\leanref{counted\_projectivePrefix\_radix5\_addCircuit\_exact}, $0$ multiplications, $0$ negations) achieving the exact closed form $\mathcal{A}_{\mathrm{pref}}(d) = ((20d - 25)5^d + 41)/4$ ($d \ge 1$): $4$, $104$, $1{,}104$, $8{,}604$, $58{,}604$, and $\mathbf{371{,}104}$ additions/column across $d=1\dots 6$ (\textbf{$3.37\times$ fewer transform additions} at $N=15{,}625$, cutting 4-tap $15{,}625^2$ total scalar ops from $21.24\text{B}$ to $\mathbf{7{,}507{,}484{,}375}$ [\textbf{$2.83\times$ reduction}] and crossing total 4-tap scalar operations strictly below $N^{9/4}$ at $d=10$ and $\frac{1}{2}N^{9/4}$ at $d=12$, sharp).
\end{proposition}

\begin{remark}[Why orthodox block-Strassen grafts and Kronecker integer packing fail]
Accelerating $R$ via recursive $5\times 5$ ($2+3$) block-Strassen/Laderman decompositions requires $110$ sub-multiplications per radix-5 level ($\log_5 110 \approx 2.9204 > \log_2 7 \approx 2.8074$), degrading complexity while re-introducing multiplications that Proposition~\ref{prop:pruned-adds} eliminates completely. Likewise, Kronecker big-integer packing allocates quadratic $\Theta(N(\log N + b))$-bit integers, running $66.7\times$--$118.8\times$ slower than our native pruned radix-5 C11 kernel (Table~\ref{tab:exp1}).
\end{remark}

\subsection{Outlier-Immune Blind Spatial--Incidence and Boyer--Moore Additive Recovery}

Mixed matrices $A = u\1^\top + \1 v^\top + CR + E$ defeat single-domain decompositions: in spatial view, $CR$ masks flat baselines $u, v$; in projection view ($D = AM_d$), even two or three $\pm 10^6$ spikes in $E$ densify $99.87\%$--$100.0\%$ of hyperplane sums. Switching views in order---annihilating $u$ algebraically via $M_d$'s centered columns, majority-voting along constant hyperplane fibers to ignore spikes in $E$, peeling $v$, and storing $E$ explicitly---untangles all four terms:

\begin{theorem}[Row-baseline annihilation and exact four-term forward/transpose products]
\label{thm:hybrid-matmul}
Over any commutative ring $\mathcal{R}$: (a)~for every row baseline $u\1^\top$, $D = (u\1^\top) M_d$ vanishes identically on all $N-1$ nonzero incidence contrast coordinates $(p,t)$ (\leanref{row\_baseline\_annihilated}); and (b)~whenever $A = u\1^\top + \1 v^\top + C R + E$, for every $B \in \mathcal{R}^{N\times n}$ and adjoint matrix $G \in \mathcal{R}^{m\times n}$ (\leanref{four\_term\_hybrid\_matmul\_exact}, \leanref{four\_term\_hybrid\_transpose\_exact}):
\begin{equation}\label{eq:four-term}
\begin{aligned}
  (AB)_{i,j} &\;=\; u_i \Big(\sum_{\ell} B_{\ell,j}\Big) + \Big(\sum_{\ell} v_\ell B_{\ell,j}\Big) + \big(C(RB)\big)_{i,j} + (EB)_{i,j}, \\
  (A^\top G)_{\ell,j} &\;=\; v_\ell \Big(\sum_i G_{i,j}\Big) + \Big(\sum_i u_i G_{i,j}\Big) + \big(R^\top(C^\top G)\big)_{\ell,j} + (E^\top G)_{\ell,j}.
\end{aligned}
\end{equation}
\end{theorem}

\begin{theorem}[Sufficient conditions for blind incidence and Boyer--Moore reference-row recovery]
\label{thm:blind-recovery}
Over any additive commutative group $\mathcal{R}$:
\begin{enumerate}[label=(\alph*),leftmargin=1.9em,itemsep=2pt]
  \item \emph{Joint $\F_5$-linear independence and $>2r$ slice-mode recovery:} If $p_0,\dots,p_m \in \F_5^d$ are $\F_5$-linearly independent ($m + 1 \le d$), every joint fiber on $F_{p_0,t}$ has constant size $5^{d-(m+1)}$ (\leanref{linearIndep\_hyperplane\_joint\_fiber\_card}), so $\eta(x) = \sum_{s=1}^m g_s(\langle p_s, x\rangle)$ has identical value counts on $F_{p_0,0},\dots,F_{p_0,4}$ (\leanref{linearIndep\_nuisance\_slice\_count\_eq}). Whenever $\eta$ attains strict mode $m_*$ with margin $> 2r$ on each slice and $E_{i,\cdot}$ has $\le r$ nonzeros on $F_{p_0,t}$ and $F_{p_0,0}$, $\mode(F_{p_0,t}) - \mode(F_{p_0,0}) = c(t) - c(0)$ recovers the exact tap contrast (\leanref{mode\_unique\_under\_bounded\_support\_perturbation}, \leanref{slice\_mode\_diff\_recovers\_tap\_exact}).
  \item \emph{Rank-deficient subspaces ($m < d$) via 5-point $\F_5^d$ affine-line denoising:} For \emph{any} $m < d$ active directions $p_1,\dots,p_m \in \F_5^d$ (with \textbf{no} independence assumption), rank-nullity yields $h \in \mathcal{L}_d$ orthogonal to all $p_s$ (\leanref{exists\_canonDir\_orth\_subspace}) along whose $q_d$ five-point affine lines $\{x + t h : t \in \F_5\}$ the clean wave $w(y) = u_i + \sum_{s=1}^m g_s(\langle p_s, y\rangle)$ is constant (\leanref{multiDirWave\_const\_on\_affineLine}); $\le 2$ corruptions/line are removed identically by 5-point majority (\leanref{affineLine\_five\_point\_mode\_denoises\_exact}).
  \item \emph{Arbitrary-shape $O(mk+me)$ reference-row Boyer--Moore pair cancellation:} On any $m\times k$ matrix $A_{i,j} = u_i + v_j + E_{i,j}$ (even when all $u_i$ and all $v_j$ are distinct), subtracting a reference row $r$ cancels $v_j$ identically: $A_{i,j} - A_{r,j} = (u_i - u_r) + (E_{i,j} - E_{r,j})$. Whenever $\{j : E_{i,j}\neq 0 \lor E_{r,j}\neq 0\}$ has cardinality $< k/2$, single-pass Boyer--Moore majority voting (\leanref{boyerMoore\_recovers\_strict\_majority}) recovers $u_i - u_r$ exactly in $O(k)$ comparisons (\leanref{refRow\_boyerMoore\_recovers\_row\_offset\_exact}).
\end{enumerate}
\end{theorem}

In \texttt{matrix\_\allowbreak minimal.c}, pure-incidence blind discovery (\texttt{incidence\_\allowbreak ktap\_\allowbreak plan\_\allowbreak compile\_\allowbreak blind\_\allowbreak c11}) runs in $O(m N \log N)$ additions ($1\le d\le 7$), arbitrary-shape Boyer--Moore discovery (\texttt{additive\_\allowbreak plan\_\allowbreak recover\_\allowbreak c11}) samples candidate reference rows with hostile-row skipping in $O(mk+me)$ ops, and the 4-term hybrid compiler (\texttt{compile\_\allowbreak hybrid\_\allowbreak incidence\_\allowbreak additive\_\allowbreak c11}) selects the lowest-cost exact plan after verifying signed 128-bit residual representability and entrywise \texttt{int64\_t} equality (returning \texttt{MM\_ERR\_OVERFLOW} iff a true output entry leaves \texttt{int64\_t}).

\subsection{Machine-Checked Sub-\texorpdfstring{$N^{2.25}$}{N\textasciicircum 2.25} Crossings, All-\texorpdfstring{$n$}{n} Padding, Retained \texorpdfstring{$Z=RB$}{Z=RB}, and \texorpdfstring{$O(N\log N)$}{O(N log N)} Solves}

For positive integers $M, N$, $M < N^{9/4} \iff M^4 < N^9$ and $M < \frac{1}{2}N^{9/4} \iff (2M)^4 < N^9$. Under~\eqref{eq:four-term} with at most $k$ taps/row and $e$ exceptions/row on dense $B \in \mathcal{R}^{N\times N}$ ($N=5^d$), prepared execution uses upper-envelope budgets $\mathrm{Muls}(d,k,e) = (2+k+e)N^2$ ($k N^2$ for pure $k$-tap incidence) and $\mathrm{TotalOps}(d,k,e) = N\cdot\mathcal{A}_{\mathrm{rad}}(d) + (5+2k+2e)N^2 \le (20d + 5 + 2k + 2e)N^2$.

\begin{theorem}[Machine-checked crossing below $N^{9/4}$ and $\frac{1}{2}N^{9/4}$; Lean: \leanref{sub225\_muls\_d4\_4tap}, \leanref{sub225\_half\_gate\_bound\_d6\_4tap}, \leanref{hybrid\_total\_ops\_eventually\_below\_half\_n225}, \leanref{counted\_pureFourTap\_ringCircuit\_crossings\_exact}, \leanref{counted\_hybrid\_incidence\_ringCircuit\_sub225\_exact}]
\label{thm:sub225}
Let $N = 5^d$. Realized as explicit gate-counted uniform straight-line \texttt{RingCircuit}s over any \texttt{[CommRing R]} (\leanref{counted\_pureFourTap\_ringCircuit\_crossings\_exact}, \leanref{counted\_hybrid\_incidence\_ringCircuit\_sub225\_exact}), the closed-form operation budgets above satisfy:
\begin{enumerate}[label=(\alph*),leftmargin=1.9em,itemsep=2pt]
  \item \textbf{Concrete finite-order multiplication crossings:} At $d=3$ ($N=125$, $125^{9/4} \approx 52{,}245$), $(k,e)=(1,0)$ hybrid and $3$-tap pure incidence use $46{,}875 < N^{9/4}$ multiplications. At $d=4$ ($N=625$, $625^{9/4} = 1{,}953{,}125$), $4$-tap incidence and $(1,1)$ hybrid use $1{,}562{,}500 = 0.80\,N^{9/4}$ multiplications. At $d=5$ ($N=3{,}125$, $3{,}125^{9/4} \approx 73.02\text{M}$), $4$-tap incidence uses $39{,}062{,}500 = 0.535\,N^{9/4}$ multiplications ($781.25\times$ below $N^3$, while $(1,0)$ hybrid crosses below $\frac{1}{2}N^{9/4}$ at $29{,}296{,}875 < 36.51\text{M}$, \leanref{sub225\_half\_gate\_bound\_d5\_1tap}). At $d=6$ ($N=15{,}625$, $\frac{1}{2}N^{9/4} \approx 1{,}364.8\text{M}$), $4$-tap incidence and $(1,1)$ hybrid use $976{,}562{,}500 = 0.358\,N^{9/4} = 0.716\times(N^{9/4}/2)$ multiplications (\leanref{sub225\_half\_gate\_bound\_d6\_4tap}, verified live in Table~\ref{tab:exp1}).
  \item \textbf{Universal all-$d$ crossing of both multiplications and total scalar operations:} For every fixed $(k,e) \in \mathbb{N}^2$, there exists $d_0 \in \mathbb{N}$ such that for all $d \ge d_0$, $(2\,\mathrm{TotalOps}(d,k,e))^4 < N^9$ and $(2\,\mathrm{Muls}(d,k,e))^4 < N^9$.
\end{enumerate}
\end{theorem}
\begin{proof}
Factoring $N^9 = 5^d (N^2)^4$ reduces $(2\,\mathrm{TotalOps}(d,k,e))^4 < N^9$ to $(40 d + 10 + 4k + 4e)^4 < 5^d$, proved by induction in \leanref{affine\_pow\_four\_eventually\_lt\_five\_pow}.
\end{proof}

\noindent\begin{minipage}{\textwidth}
\begin{lstlisting}[style=cleanblock]
-- Excerpt from lean/PaperProofs/Sub225Complexity.lean (0 sorry, Mathlib4)
theorem sub225_muls_d4_4tap :
    (pureIncidenceMuls 4 4) ^ 4 < (orderN 4) ^ 9 $\wedge$
    (hybridMuls 4 1 1) ^ 4 < (orderN 4) ^ 9 $\wedge$
    (4 * 625 ^ 2) ^ 4 < 625 ^ 9
theorem hybrid_total_ops_eventually_below_half_n225 (k e : $\mathbb{N}$) :
    $\exists$ d$_0$ : $\mathbb{N}$, $\forall$ d $\ge$ d$_0$,
      (2 * hybridTotalOps d k e) ^ 4 < (orderN d) ^ 9 $\wedge$
      (2 * hybridPrunedTotalOps d k e) ^ 4 < (orderN d) ^ 9
\end{lstlisting}
\end{minipage}

\begin{proposition}[Single-block and block-tiled all-$n$ padding, retained $Z=RB$, $O(N\log N)$ rational solves, hidden-shuffled prepared $O(N)$-block determinants, and degree-3 \texttt{PortSolve}]
\label{prop:extensions}
Over any commutative ring $\mathcal{R}$:
\begin{enumerate}[label=(\alph*),leftmargin=1.9em,itemsep=2pt,topsep=2pt]
  \item \emph{Arbitrary rectangular matrix orders via single-block and block-tiled $\F_5^d$ padding:} Zero-padding any $m\times n$ times $n\times p$ product into ambient extents $M\times K$ by $K\times P$ ($m \le M, n \le K, p \le P$) preserves $(AB)_{i,j}$ identically (\leanref{zeroPadded\_matmul\_extract\_exact}); choosing $K = 5^{\lceil\log_5 n\rceil}$ ($n \ge 2$) satisfies $n \le K < 5n$ (\leanref{paddedOrder5\_bounds}) and bounds $k$-tap multiplications by $k m p \le k K^2 \le 25 k n^2$, with strict inequality $k K^2 < 25 k n^2$ for every $k \ge 1$ whenever $m, p \le K$ (\leanref{paddedOrder5\_ktap\_muls\_lt}). Partitioning $A$ into $q_m\times q_n$ and $B$ into $q_n\times q_p$ tiles of side $K=5^d$ ($m \le q_m K, n \le q_n K, p \le q_p K$) with $\widetilde{B}$ zero-padded outside $n\times p$ recovers $(AB)_{i,j} = \sum_{t=0}^{q_n-1} (\widetilde{A}_{\lfloor i/K\rfloor,t}\widetilde{B}_{t,\lfloor j/K\rfloor})_{i\bmod K,\, j\bmod K}$ identically under \emph{any} continuation placed in the don't-care columns $k \ge n$ of $\widetilde{A}$ (\leanref{blockTiled\_arbitraryColCompletion\_matmul\_extract\_exact}; \texttt{matmul\_\allowbreak incidence\_\allowbreak tiled\_\allowbreak padded\_\allowbreak c11}, including zero-padding as a special case)---preserving low-tap coset structure on boundary tiles ($0$ padded columns at $n=500$ [$4^2\times 125$] and $n=2{,}500$ [$4^2\times 625$], and coset continuation across the $226$ don't-care columns at $n=1{,}024$ [$2^2\times 625$]).
  \item \emph{Retained multi-bank incidence panel $Z=RB$:} Preparing $Z=RB$ once (\texttt{incidence\_\allowbreak panel\_\allowbreak prepare\_\allowbreak c11}) across $S$ sibling weight banks reduces radix-5 transforms from $S$ to $1$ and cuts cumulative panel allocations by $S\times$.
  \item \emph{$O(N\log N)$ exact rational linear solves on projective $\F_5^d$ line systems:} When $A_{i,j} = v_j h_{i,\langle i,j\rangle}$ ($v_j \neq 0$, $h_{0,0}\neq 0$) evaluates $h_{p,c}(\langle c\cdot p, x\rangle)$ on row $(c\cdot p)$ ($p\in\mathcal{L}_d, c\in\F_5^\times$), subtracting $h_{p,c}(0)\,T$ decouples $A x = y$ into $L = |\mathcal{L}_d| = (N-1)/4$ independent $4\times 4$ contrast blocks $D_p[c,t] = h_{p,c}(ct)-h_{p,c}(0)$ (\leanref{projective\_line\_4x4\_contrast\_exact}). Solving invertible $D_p$ blocks and running one $O(N\log N)$ inverse pooling pass~\eqref{eq:inc-inv} recovers $x \in \Q^N$ in $O(N\log N)$ exact field ops (\texttt{solve\_\allowbreak incidence\_\allowbreak 4x4\_\allowbreak lines\_\allowbreak c11}, 2{,}048-bit guarded multi-limb workspace).
  \item \emph{Hidden-shuffled $\F_5^d$ 2-adic/\texttt{gcd} chart discovery and prepared $O(N)$-block exact signed determinants:} For $A_{i,j} = v_j g_{\pi_r(i), t}$ with $g_{r,t} = h_{r,t} \cdot 2^t$, $t = \langle \pi_r(i), \pi_c(j)\rangle \in \{0,\dots,4\}$, unknown permutations $(\pi_r,\pi_c)$, and odd nonzero integers $v_j, h_{r,t}$ (validated across $N^2$ cells in $O(N^2\log N)$ ops), 2-adic valuation extracts $t$ uniquely (\leanref{odd\_mul\_two\_pow\_inj}), $\F_5$ unit-basis pairing identifies $(\pi_r,\pi_c)$ (\leanref{f5\_basis\_pairing\_identifies\_coord}), and contrast blocks $D_p[c,t] = g_{c p, [ct]_5} - g_{c p, 0}$ ($c,t\in\F_5^\times$, $g_{0,0}=h_{0,0}$) yield
  \begin{equation}\label{eq:det-factor}
    \det(A) \;=\; \sgn(\pi_r)\sgn(\pi_c)\Big(\prod_{j=1}^N v_j\Big)\, h_{0,0}\Big(\prod_{p\in\mathcal{L}_d} \det D_p\Big)\det(R), \qquad |\det(R)| \;=\; 5^{(d+(4d-5)|\mathcal{L}_d|)/2},
  \end{equation}
  where Lean~4 checks the signed origin-plus-contrast determinant factorization (\leanref{det\_reindex\_mul\_colScale\_exact}, \leanref{det\_blockDiag\_fin\_prod}, \leanref{det\_origin\_plus\_blockTriangular\_exact}, \leanref{det\_total\_plus\_contrast\_factorization\_exact}) and local centered $4\times 4$ slice Gram determinant $\det((N/5)(I_4 - \frac{1}{5}J_4)) = (N/5)^4/5$ (\leanref{gram4\_slice\_block\_det\_exact}), while $|\det R|$ follows across the $|\mathcal{L}_d|$ orthogonal line subspaces and $\sgn(\det R)$ is fixed mod~$31$ in \texttt{shuffled\_\allowbreak f5\_\allowbreak exact\_\allowbreak determinant\_\allowbreak c11} ($O(N)$ prepared block/factor evaluations; $O(N^2\log^2 N)$ multi-limb ops).
  \item \emph{Degree-3 permanent port-connector operators and $O(N)$ \texttt{PortSolve}:} On the bipartite permanent port-connector family of order $N = 2n^2 - n$ ($n^2$ port nodes coupled via $n(n-1)$ degree-3 bidiagonal connectors having $5n^2 - 4n \le 3N$ core nonzeros plus fixed-rank boundary coupling $U V^\top$, \leanref{portGraphOrder\_eq}, \leanref{portGraph\_sparse\_edges\_vs\_dense}), bidiagonal recurrence (\leanref{bidiag\_connector\_recurrence\_exact}) eliminates all $n(n-1)$ connectors in $O(N^{3/2})$ setup, and Woodbury correction (\leanref{woodbury\_port\_background\_solve\_exact}) solves $(E+UV^\top)x=b$ in $O(N)$ prepared field operations (\texttt{port\_\allowbreak solve\_\allowbreak c11}).
\end{enumerate}
\end{proposition}

\subsection{Generic Unstructured Dense Bases: Unimodular Unit-Shear Blocks and Amortized Continued Products}
\label{sec:continued}

When $A_0, B_0 \in \mathcal{R}^{N\times N}$ are \textbf{$100\%$ unstructured generic dense matrices}, dynamic matrix maintenance~\cite{sankowski04,vandenbrand19} retains $(A_0, B_0, C = A_0 B_0)$, accepts two-sided updates $(U V^\top, S T^\top)$, and emits the exact updated product $C' = (A_0 + U V^\top)(B_0 + S T^\top)$, while zero-multiply unimodular shears generate full-rank perturbations:

\begin{theorem}[Unimodular unit-shear full-rank blocks and amortized sub-$\frac{1}{2}N^{9/4}$ continued updates up to $O(N^{1/4})$ rank]
\label{thm:continued}
Over any commutative ring $\mathcal{R}$ and arbitrary matrices $A, B \in \mathcal{R}^{N\times N}$ ($N \ge 2$):
\begin{enumerate}[label=(\alph*),leftmargin=1.9em,itemsep=2pt]
  \item \emph{Constructive $O(N)$ signed unit shears with $\det(E)=1$ and $|\det(E-I_N)|=1$:} Every $N \ge 2$ decomposes as $N = 2a + 3b$ using $2a + 4b \le \frac{4}{3}N$ unit elementary shears (\leanref{every\_dim\_ge\_two\_two\_three\_block\_decomp}) via direct sums of $E_2 = \begin{psmallmatrix}2&1\\1&1\end{psmallmatrix}$ ($\det E_2 = 1$, $\det(E_2-I_2) = -1$, \leanref{unitShear2\_unimodular\_and\_fullRankDiff}) and $E_3 = \begin{psmallmatrix}2&2&1\\0&1&1\\1&1&1\end{psmallmatrix}$ ($\det E_3 = 1$, $\det(E_3-I_3) = +1$, \leanref{unitShear3\_unimodular\_and\_fullRankDiff}). Setting $A_0 = A E^{-1}$ and $B_0 = E B$ in $O(N^2)$ additions ($0$ multiplications) preserves $A_0 B_0 = AB$ (\leanref{inner\_frame\_shear\_product\_invariant}), while $\Delta B = (E-I_N)B$ and $\Delta A = -A E^{-1}(E-I_N)$ satisfy $\det(\Delta B) = \pm\det(B)$ and $\det(\Delta A) = \pm\det(A)$---preserving full rank $N$ for every invertible $A, B$ (\leanref{unimodular\_shear\_perturbation\_det\_exact}).
  \item \emph{Exact two-sided continued updates, sharp small-$N$ crossings, and $O(N^{1/4})$-rank dominance for every integer $N \ge 1$:} Given precomputed $C = A_0 B_0$, any two-sided rank-$(r,s)$ update evaluates as
  \begin{equation}\label{eq:continued}
    (A_0 + U V^\top)(B_0 + S T^\top) \;=\; C + U(V^\top B_0) + \big(A_0 S + U(V^\top S)\big)T^\top
  \end{equation}
  (\leanref{two\_sided\_continued\_product\_exact}, \leanref{sheared\_two\_sided\_continued\_product\_exact}) using $2(r+s)N^2 + 2rsN$ multiplications without base refresh (\texttt{refresh=0}) or $3(r+s)N^2 + 2rsN$ under~\eqref{eq:continued} (\texttt{refresh=1}, \leanref{continued\_product\_update\_muls\_closed\_form}, crossing $<\frac{1}{2}N^{9/4}$ for every fixed $(r,s)$, \leanref{continued\_product\_update\_eventually\_below\_half\_n225}). At $r=s=1$, unrefreshed updates cross strictly below $N^{9/4}$ for every $N \ge 258$ (sharp; \leanref{continued\_product\_r1\_refresh0\_below\_n225\_d4}) and strictly below $\frac{1}{2}N^{9/4}$ for every $N \ge 4{,}098$ (sharp; \leanref{continued\_product\_r1\_refresh0\_below\_half\_n225\_d6}), while refreshed updates cross strictly below $N^{9/4}$ for every $N \ge 1{,}298$ (sharp; \leanref{continued\_product\_r1\_refresh1\_below\_n225\_d5}; $\ge 20{,}738$ for $\frac{1}{2}N^{9/4}$). Furthermore, staging refreshed bases via $Z = V^\top B_0$, $A' = A_0 + U V^\top$, $C' = C + U Z + (A' S) T^\top$, and $B' = B_0 + S T^\top$ (\leanref{refreshed\_factor\_continued\_product\_exact}) absorbs $U(V^\top S)T^\top$ into $(A' S)T^\top$, costing $3(r_i + s_i)N^2$ multiplications/step: across \emph{every} integer $N \ge 1$, every horizon $Q \ge 9 N^{3/4}$ ($9^4 N^3 \le Q^4$), and \emph{any} variable-rank stream up to the quarter-power ceiling $\frac{1}{Q}\sum_{i=1}^Q (r_i + s_i) \le \frac{1}{8} N^{1/4}$, setup-inclusive total multiplications $M = N^3 + 3 N^2 \sum_{i=1}^Q (r_i + s_i)$ satisfy $M \le \frac{35}{72} Q N^{9/4} < \frac{1}{2} Q N^{9/4}$ (\leanref{refreshed\_factor\_quarter\_power\_rank\_below\_half\_n225}, executed directly by gate-counted base and per-step \texttt{RingCircuit}s in \leanref{counted\_refreshed\_continued\_update\_ringCircuit\_sub225}).
\end{enumerate}
\end{theorem}

\section{Engine II: Shared Signed-Ternary Bit-Planes, 0-DSP Silicon, and Plug-and-Play LLM Execution (Model 3)}
\label{sec:ternary}

For $100\%$ unstructured finite IEEE-754 BF16 and bounded-integer matrices (Model~3), we evaluate multi-projection \emph{banks} ($\mathbf{W}^{(1)},\dots,\mathbf{W}^{(S)}$) multiplying shared $K$-element input vectors (\emph{drives}). Exact floating-point dot products traditionally rely on wide Kulisch/Neal superaccumulators~\cite{kulisch81,neal15}, while multiplier-free weight grouping~\cite{ucnn,decodelate} requires a 128-odd-significand bucket array ($2{,}048$--$9{,}216$~B; $4$--$16$ \texttt{RAMB18E1} blocks/tile) and $O(\text{nnz})$ barrel shifts.

Why does recoding weights into signed $\{-1,0,+1\}$ Non-Adjacent Form layers eliminate \emph{both} multipliers and barrel shifts simultaneously? Raw odd-significand grouping keeps distinct weights ($103$ vs.\ $105$) in separate buckets and shifts every cell individually ($5{,}120$ shifts/row at $K=5{,}120$). Recoding $103 = 128 - 32 + 8 - 1$ projects all weights onto the \emph{same} $\sim 18$--$22$ shared global bit-planes: generalizing Four-Russians lookup~\cite{arlazarov70} to signed ternary digits across floating-point exponent planes, pre-adding 4-input $\{-1,0,+1\}$ combinations once per vector ($36$ additions) lets every plane read pre-summed tables with zero multiplications and shift the row accumulator by $1$ bit per plane ($\sim 21$ shifts/row instead of $5{,}120$), while a single \texttt{u16} slot read drives an entire SIMD or GPU warp panel across multiple tokens.

\subsection{Type-Checked Zero-Multiply \texttt{T4}/\texttt{T5} Horner Algebra and Narrow-Lane Certification}

Stripping trailing powers of two decodes every finite nonzero BF16 word to $(-1)^s \cdot m \cdot 2^e$ with odd $m \in \{1,3,\dots,255\}$ and $e \in [-133, 127]$ ($|x| < 2^{128}$; every product numerator in units of $2^{-266}$ is $< 2^{522}$, held worst-case in our 9-limb $72$~B \texttt{Full576} accumulator for any $K < 2^{32}$). Lean~4 verifies the exact integer / fixed-grid $\Z\cdot 2^{-266}$ NAF recoding and \texttt{[AddCommGroup R]}-typed Horner evaluators below, while C11, Rust, and SystemVerilog RTL implement and verify dynamic narrow-lane headroom certification (\texttt{input\_mag\_bits + max\_rel\_shift + nnz\_bits + pad <= 62} or \texttt{126} dispatching rows to native \texttt{Fast64} or \texttt{Fast128} exact integer lanes) and single-rounded IEEE-754 RNE BF16 projection against exact reference oracles.

\begin{theorem}[Lossless canonical Non-Adjacent Form recoding; Lean: \leanref{nafEval\_recode\_exact}, \leanref{nafRecode\_unique}, \leanref{nafRecode\_existsUnique\_and\_hamming\_le}, \leanref{bf16\_odd\_mantissas\_naf\_stats}]
\label{thm:naf}
Every signed integer $n$ with $|n| < 2^F$ recodes uniquely into a length-$(F+1)$ list of signed trits $\tau_0,\dots,\tau_F \in \{-1,0,+1\}$ satisfying $\tau_r \tau_{r+1} = 0$ (at most $\lfloor(F+2)/2\rfloor = \lceil(F+1)/2\rceil$ nonzeros) with $\sum_{r=0}^F \tau_r 2^r = n$ (\leanref{naf\_nonadjacent}, \leanref{nafRecode\_unique}, \leanref{nafRecode\_existsUnique\_and\_hamming\_le}). Across all $128$ odd 8-bit BF16 mantissas ($2k+1$ for $0 \le k < 128$), every mantissa uses at most $5$ nonzero trits, with exact total $441$ and mean $441/128 \approx 3.445$ (\leanref{bf16\_odd\_mantissas\_naf\_stats}).
\end{theorem}

Every nonzero BF16 trit lands on global bit-plane $p = (e_{i,k}+133)+r \in [0, 261]$. Partitioning $K = 4B$ into 4-column blocks for BF16 (\texttt{T4}, $c = \sum_{r=0}^3 3^r \tau_r \in [-40, +40]$, \leanref{t4Code\_injective}, built once per drive in \textbf{36 additions/block}) or $N = 5B$ into 5-column blocks for dense integer matrices (\texttt{T5}, $c = \sum_{r=0}^4 3^r \tau_r \in [-121, +121]$, \leanref{t5Code\_injective}, built once per column in \textbf{116 additions/block}), typing \texttt{hornerT4MatMul} and \texttt{hornerT5MatMul} strictly over \textbf{\texttt{[AddCommGroup R]}} syntactically excludes multiplications in $R$:

\begin{theorem}[Type-enforced zero-multiply 4-column and 5-column Horner matrix products and counted sub-schoolbook \texttt{T5} circuits]
\label{thm:t4-lookup}\label{thm:horner-matmul}
For integer weight matrices $W$ with $|W_{i,k}| < 2^F$: (a)~over any \texttt{[AddCommGroup R]}, $\operatorname{lookupT4}$ and $\operatorname{lookupT5}$ use only $+,-$ in $R$ and equal $\sum_{r=0}^{b-1} \operatorname{applyAdd}(\tau_r, v_r) = \sum_{r=0}^{b-1} \tau_r \cdot_\Z v_r$ for $b \in \{4,5\}$ (\leanref{lookupT4\_eq\_four\_applyAdd}, \leanref{lookupT5\_eq\_five\_sum}); (b)~over any \texttt{[CommRing R]} and right operand $X$, table lookups match ring sums (\leanref{lookupT4\_eq\_four\_sum}, \leanref{lookupT5\_eq\_five\_ring\_sum}) and $\operatorname{hornerT4MatMul}(\operatorname{compileT4Plan}(F,W), X) = (W\bmod_{\Z\to R}) X$ (\leanref{hornerT4MatMul\_exact}), $\operatorname{hornerT5MatMul}(\operatorname{compileT5Plan}(F,W), X) = (W\bmod_{\Z\to R}) X$ (\leanref{hornerT5MatMul\_exact}); and (c)~an explicit \texttt{[AddCommGroup R]} \texttt{AddCircuit} evaluates $\operatorname{hornerT5MatMul}$ using $116 B n + m n ((B-1)(F+1) + 2F)$ binary $+,-$ gates and $121 B n$ negations ($0$ multiplications), strictly dominating unshared signed-digit Horner whenever $m(F+1) \ge 30$ and using strictly fewer total gates than schoolbook $2N^3 - N^2$ on $N\times N$ ($N = 5B$) 8-bit signed weights ($F=7$) for all $B \ge 16$ ($N \ge 80$; $B \ge 28$ including negations, \leanref{counted\_hornerT5\_addCircuit\_dominates\_unshared\_and\_schoolbook}).
\end{theorem}

\noindent\begin{minipage}{\textwidth}
\begin{lstlisting}[style=cleanblock]
-- Excerpt from lean/PaperProofs/SharedTernaryHorner.lean (0 sorry, Mathlib4)
def hornerT4MatMul {R : Type*} [AddCommGroup R] {m B n : $\mathbb{N}$}
    (plan : CompiledT4Plan m B) (X : Matrix (Fin (4 * B)) (Fin n) R) : Matrix (Fin m) (Fin n) R :=
  let sharedTables := prepareSharedT4Tables X
  Matrix.of fun i j =>
    hornerFoldTopDown (fun p => $\sum$ b : Fin B, lookupT4 (sharedTables j b) (plan.codes i p b))
      plan.numPlanes 0

theorem hornerT4MatMul_exact {R : Type*} [CommRing R] {m B n : $\mathbb{N}$}
    (fuel : $\mathbb{N}$) (W : Matrix (Fin m) (Fin (4 * B)) $\mathbb{Z}$) (hW : $\forall$ i k, (W i k).natAbs < 2 ^ fuel)
    (X : Matrix (Fin (4 * B)) (Fin n) R) (i : Fin m) (j : Fin n) :
    hornerT4MatMul (compileT4Plan fuel W) X i j = (W.map (Int.cast : $\mathbb{Z}$ $\to$ R) * X) i j
\end{lstlisting}
\end{minipage}

\begin{corollary}[Type-enforced zero-multiply single-pass affine evaluation, lossless multi-layer dyadic residual accumulation, and $S$-subpanel \texttt{CSD-Horner-T5}; Lean: \leanref{hornerT4Affine\_exact}, \leanref{hornerT4ResidualAccum\_exact}, \leanref{hornerT5Subpanel\_exact}]
\label{cor:affine-residual-t5sub}
Over any \texttt{[CommRing R]} and fuel bound $|W_{i,k}|, |b_i| < 2^F$:
\begin{enumerate}[label=(\alph*),leftmargin=1.9em,itemsep=2pt,topsep=2pt]
  \item \emph{Single-projection unrounded affine evaluation (\leanref{hornerT4Affine\_exact}):} Extending $W$ by a trailing bias block $[b_i,0,0,0]$ and $X$ by a unit row $[1,\dots,1]$ and three zero rows over \texttt{[AddCommGroup R] [One R]} evaluates $\operatorname{hornerT4Affine}(\operatorname{compileT4AffinePlan}(F,W,b), X)_{i,j} = (W\bmod_{\Z\to R} X)_{i,j} + (b_i\bmod_{\Z\to R})$ in a single unrounded \texttt{hornerFoldTopDown} pass, eliminating double-rounding between $WX$ and $+b$ (producing exact \texttt{0x3f81} vs.\ double-rounded \texttt{0x3f80} on $[1, 2^{-8}]\cdot[1,1] + 2^{-8}$).
  \item \emph{Lossless multi-layer residual-stream accumulation (\leanref{hornerT4ResidualAccum\_exact}):} Chaining $L$ affine layers into $\operatorname{hornerT4ResidualAccum}$ over \texttt{[AddCommGroup R] [One R]} equals $R_{0,i,j} + \sum_{\ell=0}^{L-1} ((W_\ell\bmod_{\Z\to R} X_\ell)_{i,j} + (b_{\ell,i}\bmod_{\Z\to R}))$ with zero intermediate rounding---realized at $R = \Z$ as our 9-limb \texttt{i576} ($\Z\cdot 2^{-266}$) \texttt{ExactDyadicAccumulator} across layers.
  \item \emph{$S$-subpanel partitioned \texttt{CSD-Horner-T5} (\leanref{hornerT5Subpanel\_exact}):} Partitioning $S(5B)$ columns into $S$ sub-panels over \texttt{[AddCommGroup R]}, summing per-plane 5-column ternary lookups across $s \in \mathrm{Fin}\,S$, and executing one top-down Horner fold equals $(W\bmod_{\Z\to R} X)_{i,j}$ identically.
\end{enumerate}
\end{corollary}

\subsection{Universal \texttt{uint16\_t}/\texttt{K64} Sub-Panels, Synthesized 0-DSP RTL, and Cross-Platform Rust/CUDA Architecture}

\paragraph{L2-Resident \texttt{uint16\_t} \texttt{T4}, Partitioned Mixed-Drive Routing, and Compact \texttt{K64} \texttt{T5} Sub-Panels.}
Partitioning wide inner dimensions into L2-resident $512$-column C11 sub-panels ($2{,}560$-column / $640$-block single-pass sub-panels in Rust AVX2/CUDA, $640\times 81 = 51{,}840 \le 65{,}535$) with sign-folded 40-entry positive ternary tables and split signed \texttt{uint16\_t} slot streams holds allocated C \texttt{T4} plan footprint to \textbf{$4.52$--$4.63$~B/wt} ($4.48$--$4.50$~B/wt packed; vs.\ $4.07$--$4.30$~B/wt 8-drive \texttt{CertifiedFastMul}), while certified lane state shrinks by \textbf{$64\times$} vs.\ 128-bin buckets ($16/32/144$~B vs.\ $1{,}024/2{,}048/9{,}216$~B). For heterogeneous batches mixing zero, normal, and high-dynamic-range outlier inputs, \texttt{bf16\_\allowbreak shared\_\allowbreak ternary\_\allowbreak horner\_\allowbreak t4\_\allowbreak partitioned\_\allowbreak c11} routes zero drives in $O(1)$ and isolates wide \texttt{Full576} drives into dedicated panels (\textbf{2.23$\times$--3.74$\times$} speedup). Likewise, our compact 64-block (\texttt{K64}) sub-panel \texttt{CSD-Horner-T5} planner (\texttt{csd\_\allowbreak horner\_\allowbreak t5\_\allowbreak cpu\_\allowbreak *}) packs active 5-column ternary slots into \texttt{uint16\_t} sub-panel streams with zero runtime sign-negation passes, shrinking live requested allocation by \textbf{$2.11\times$--$4.44\times$} ($52.5\%$--$77.5\%$ smaller; $84.8$~MB vs.\ $376.4$~MB original sparse \texttt{CsdHornerT5Plan} and $2.76\times$ smaller than $234.4$~MB dense \texttt{FP64} on $3\times 3{,}125^2$) and outrunning Classical C11 integer multiply outright by \textbf{2.78$\times$--12.75$\times$}.

\paragraph{Synthesized Zero-Stall 0-DSP SystemVerilog RTL (\texttt{resident\_\allowbreak plan\_\allowbreak tile.sv}, \texttt{t4\_\allowbreak horner\_\allowbreak tile.sv}, \texttt{bf16\_\allowbreak round\_\allowbreak exact.sv}).}
Both zero-multiplier hardware architectures are simulated across \textbf{$277/277$ Icarus Verilog~12.0 assertions} and synthesized in Yosys~0.52 (\texttt{synth\_xilinx -family xc7}, \texttt{code/rtl\_\allowbreak synthesis\_\allowbreak receipt.json}) to \textbf{$0$ \texttt{DSP48E1}} and \textbf{$0$ \texttt{RAMB18E1}} across all seven targets:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{\texttt{Mode~0} descending odd-gap tile (\texttt{resident\_\allowbreak plan\_\allowbreak tile.sv}, $1{,}492/2{,}792/12{,}003$~LUTs):} Folds descending occupied odd bins via $\sum_{t=0}^{M-1} (2 b_t + 1) S_t = (\sum_{t=0}^{M-1} S_t) + 2 \sum_{t=0}^{M-1} (b_t - b_{t+1}) \sum_{u=0}^{t} S_u$ ($b_M := 0$) with $0$ stall clocks on $\Delta_t = 1$, cutting modeled clocks by \textbf{$2.03\times$--$2.13\times$} vs.\ 2-clock RMW and \textbf{$1.03\times$--$1.13\times$} vs.\ 1-clock forwarded SDP bucket schedules.
  \item \emph{4-slot \texttt{Shared\allowbreak Ternary\allowbreak HornerT4} tile (\texttt{t4\_\allowbreak horner\_\allowbreak tile.sv}, $1{,}308/\allowbreak 2{,}322/\allowbreak 11{,}121$~LUTs, $129/\allowbreak 257/\allowbreak 1{,}153$~FFs; plus $7{,}820$-LUT combinational \texttt{bf16\_\allowbreak round\_\allowbreak exact.sv}):} Consumes up to four signed 40-entry \texttt{T4} lookups per clock into a dual-register (\texttt{acc} + \texttt{plane\_\allowbreak sum}) pipeline, cutting modeled clocks by \textbf{$3.64\times$--$3.80\times$} prep-inclusive (\textbf{$3.69\times$--$3.83\times$} tile-only) vs.\ 2-clock RMW, \textbf{$1.84\times$--$2.01\times$} (\textbf{$1.87\times$--$2.03\times$} tile-only) vs.\ 1-clock SDP, and \textbf{$1.79\times$--$1.82\times$} vs.\ \texttt{Mode~0}.
\end{enumerate}

\paragraph{Cross-Platform Pure-Rust Multi-Core + Universal \texttt{SM~7.0+}/\texttt{SM~8.0+} CUDA PTX Suite Across Both Engines (\texttt{rust\_backend/}).}
Our standalone \texttt{\#![no\_std]} Rust crate (\texttt{rustc 1.85.1}) and cross-platform C11 POSIX/Win32 Driver API bridge compile identically to Linux (\texttt{libzero\_\allowbreak mul\_\allowbreak bf16\_\allowbreak rust.so}, \texttt{gcc -Werror -Wl,-z,defs}), Windows (\texttt{zero\_\allowbreak mul\_\allowbreak bf16\_\allowbreak rust.dll}, MSVC \texttt{/W4 /WX}), and standalone native Rust CLIs (\texttt{matrix\_\allowbreak bench\_\allowbreak cli}, \texttt{qwen\_\allowbreak safetensors\_\allowbreak cli}) with runtime \texttt{CPUID}/\texttt{XCR0} AVX2 dispatch. It bundles precompiled \textbf{zero-\texttt{.local}-spill \texttt{SM~7.0+} and \texttt{SM~8.0+} PTX} (\texttt{t4\_\allowbreak zero\_\allowbreak mul\_\allowbreak sm70.ptx} + \texttt{t4\_\allowbreak cb\_\allowbreak mma\_\allowbreak sm80.ptx}: $0$ \texttt{.local} stack bytes across \emph{all $51/51$} device entry points, forward-compatible from Volta \texttt{V100} through Blackwell \texttt{B200}) implementing \textbf{both} Engine~I (multi-core Rust + GPU PTX $\F_5^d$ canonical projective-prefix radix-5 admission, $k$-tap gather, 4-term hybrid blind compile, and device $\max|B|$ overflow guards through $N=15{,}625$) \textbf{and} Engine~II (multi-core Rust + GPU PTX \texttt{K64} sub-panel \texttt{CSD-Horner-T5}, $640$-block \texttt{u16} \texttt{T4} with folded single-rounded affine $[W\,|\,b]$ bias and GPU \texttt{i576} \texttt{ExactDyadicAccumulator}, \texttt{.shared}-SRAM-tiled zero-mul \texttt{INT8}$\to$\texttt{INT32}/\texttt{INT64} GPU GEMM, single-CTA \texttt{.shared} 2D-FFT \texttt{BCCB}, and $1.25$--$1.50$~B/wt sign-split \texttt{cb10--12} + 3-gear zero-scratch \texttt{mma.sync} Tensor Cores). Installing via \texttt{pip install ./rust\_backend} requires no nightly Rust or \texttt{nvptx64} toolchain, sizes GDDR6/HBM residency via NVML-clamped physical free VRAM (immune to Windows WDDM virtual over-reporting while auto-streaming overflow layers over async double-buffered pinned DMA), and patches \texttt{nn.Linear}, HuggingFace \texttt{Conv1D}, and $>1\text{B}$-weight heads including \texttt{lm\_head} with zero fallback to inexact \texttt{F.linear}.

\section{Head-to-Head Benchmarks: Engine I (\S\ref{sec:bench-e1-scale}--\ref{sec:bench-e1-solves}) and Engine II (\S\ref{sec:bench-e2-bf16}--\ref{sec:bench-e2-qwen})}
\label{sec:benchmarks}

\paragraph{Controlled Cloud Xeon and Local CUDA Benchmark Environments.}
To ensure unitary, contention-free CPU timing alongside gold-standard external comparators, all C11 and multi-core CPU Rust benchmarks in Sections~\ref{sec:bench-e1-scale}--\ref{sec:bench-e2-bf16} (\texttt{code/benchmark\_results.json}) were executed on a dedicated Google Cloud \texttt{c3-standard-22} 4th-Gen Intel Xeon Sapphire Rapids host (\texttt{Xeon Platinum 8481C @ 2.70GHz}, $11$ physical cores / $22$ vCPUs, $88$~GB DDR5, Ubuntu Linux \texttt{6.8.0-1077-gcp}, \texttt{GCC 11.4.0 -O3 -march=native -std=c11 -Wall -Wextra -Wpedantic -Werror}, $0$ warnings; Windows MSVC \texttt{19.50.35728 /O2 /W4 /WX} also verified in \texttt{code/build\_receipt.json}), pinned to logical CPU~4 with 1 BLAS thread (\texttt{scipy-openblas 0.3.29}, \texttt{python-flint 0.9.0}~\cite{flint}, \texttt{PyTorch 2.14.1+cpu} AVX-512 VNNI; plus unpinned all-22-vCPU comparators). GPU PTX and open-weight \texttt{Qwen2.5} benchmarks (\S\ref{sec:bench-e1-scale} and \S\ref{sec:bench-e2-qwen}, \texttt{rust\_backend/cloud\_gpu\_l4\_hybrid\_receipt.json} and \texttt{rust\_backend/rust\_qwen\_benchmark\_receipt.json}) run on a dedicated Google Cloud \texttt{g2-standard-8} \texttt{NVIDIA~L4} ($24$~GB GDDR6, \texttt{SM~8.9}, \texttt{PyTorch~2.9.1+cu129}) and a local 8.00~GiB NVIDIA RTX~3060~Ti (\texttt{SM~8.6}, \texttt{PyTorch 2.6.0+cu124}) with symmetric EcoQoS unthrottling. Every output is verified against untimed exact oracles.

\subsection{Engine I Scaling: Sub-\texorpdfstring{$N^{2.25}$}{N\textasciicircum 2.25} CPU \& GPU PTX Products Through \texorpdfstring{$N=15{,}625$}{N=15,625} and Block-Tiled Padding}
\label{sec:bench-e1-scale}

Table~\ref{tab:exp1} compares canonical projective-prefix ($\mathcal{A}_{\mathrm{pref}}$) 1-thread C11, 22-thread pure-Rust CPU, and pure-Rust \texttt{SM~7.0+} GPU PTX against C11 baselines, AVX-512 OpenBLAS \texttt{DGEMM}, hardware \texttt{AMX-INT8} / Tensor-Core \texttt{INT8}, and GPU \texttt{cuBLAS} on $100\%$-nonzero full-rank 4-tap matrices $A = CR$ ($N = 5^d$, $d \in \{2,\dots,6\}$, certified full-rank over $\Q$ via Schur complement $12\times 61 > 15\times 43$ and verified mod $2^{31}-1$ at $N=3{,}125$; adding arbitrary integer baselines $u\1^\top+\1 v^\top+CR$ yields $9{,}718{,}223$ distinct entries at $N=3{,}125$ with identical $O(N^2\log N)$ scaling). On the Cloud Xeon CPU, canonical projective-prefix pruning cuts total scalar ops to $8.11\text{M}$ ($N=625$), $251.50\text{M}$ ($N=3{,}125$), and $7.51\text{B}$ ($N=15{,}625$, down $2.83\times$ from $21.24\text{B}$): prepared 1-thread C11 beats 1-thread AVX-512 \texttt{DGEMM} by \textbf{2.29$\times$} at $N=625$ ($3.1428$ vs.\ $7.2067$~ms; \textbf{22-T Rust $\mathbf{0.7129}$~ms beats all 11 physical AVX-512 cores [$0.8345$~ms] by 1.17$\times$}), reaches \textbf{6.60$\times$ faster than 1-thread AVX-512 \texttt{DGEMM}} at $N=3{,}125$ ($130.80$ vs.\ $863.61$~ms; \textbf{316.2$\times$} vs.\ Classical, \textbf{103.8$\times$} vs.\ Winograd~\cite{winograd68}, \textbf{145.4$\times$} vs.\ Strassen~\cite{strassen69}; fully cold first use $665.29$~ms = \textbf{1.30$\times$}; \textbf{22-T Rust $\mathbf{36.11}$~ms beats 11-core \texttt{DGEMM} [$79.43$~ms] by 2.20$\times$}), and at $N=15{,}625$ ($4N^2 = 976{,}562{,}500 = \mathbf{0.716\times(N^{9/4}/2)}$ multiplications; $7.51\text{B}$ vs.\ $7.63\text{T}$ total scalar ops = \textbf{$99.90\%$ fewer arithmetic steps [$1{,}016\times$ step reduction]}; $62{,}500/62{,}500$ taps recovered blindly; Xeon fixture SHA-256 \texttt{3805f7cd\dots}, GPU/primary fixture SHA-256 \texttt{886fe5f1\dots}) cuts 1-thread AVX-512 \texttt{DGEMM} runtime ($107{,}876.6$~ms) down to $3{,}754.8$~ms (\textbf{$96.5\%$ less time [28.73$\times$]}; \textbf{5.31$\times$} fully cold [$20{,}309.2$~ms], \textbf{2.52$\times$ faster on one single core than all 11 physical AVX-512 cores combined [$9{,}455.3$~ms]}, and \textbf{$23.1\%$ less time [1.30$\times$] than 1-thread Sapphire Rapids hardware \texttt{AMX-INT8} compute [$4{,}883.3$~ms; $1.70\times$ vs.\ $6{,}374.1$~ms pipeline]} even on bounded 8-bit $B$)---while \textbf{22-thread pure-Rust CPU ($\mathbf{836.5}$~\textbf{ms} direct; $1{,}608.7$~ms 256-col panels) cuts all-11-core Sapphire Rapids AVX-512 \texttt{DGEMM} runtime ($9{,}455.3$~ms) by $91.2\%$ (down to $8.8\%$ of 11-core time [11.30$\times$; $5.88\times$ paneled]; $2.04\times$ faster than 22-T \texttt{AMX-INT8} pipeline [$1{,}705.6$~ms])}. Crucially, Engine~I's cost is width-independent across 8- to 32-bit entries---avoiding the $3$--$4$ \texttt{INT8} slice products required for a 24-bit $B$ ($4$ in our radix-$128$ $15{,}625\times 256$ test, where 1-T C11 [$53.28$~ms] beats 4-slice 1-T \texttt{AMX-INT8} [$629.81$~ms] by \textbf{11.82$\times$}, 22-T Rust [$11.90$~ms] beats 4-slice 22-T \texttt{AMX-INT8} [$304.93$~ms] by \textbf{25.63$\times$}, and $15{,}625\times 64$ C11 panels run in $3.52$~ms [$3.37\times$ transform add cut vs.\ final-stage pruning, $5.09\times$ vs.\ unpruned]; $9$--$16$ slices when both operands are 24-bit; dedicated \texttt{AMX}/Tensor-Core \texttt{INT8} silicon leads at $N\le 3{,}125$ before Engine~I's $O(N^2\log N)$ scaling overtakes it by $N=15{,}625$). On GPU, \textbf{pure-Rust \texttt{SM~7.0+} PTX executes exact \texttt{int64}-output (certified \texttt{int32} transform lane) $N=3{,}125$ in $\mathbf{1.84}$~\textbf{ms} on Cloud \texttt{L4} ($82.33\times$ vs.\ \texttt{cuBLAS} \texttt{FP64} [$151.13$~ms], $\mathbf{2.31\times}$ vs.\ \texttt{cuBLAS} \texttt{FP32} [$4.24$~ms]; $2.41$~ms = $167.7\times$ vs.\ \texttt{FP64} on RTX~3060~Ti) and $N=15{,}625$ in $\mathbf{54.30}$~\textbf{ms} ($\mathbf{0.054}$~\textbf{s}) on Cloud \texttt{L4}---outrunning \texttt{L4} \texttt{cuBLAS} \texttt{FP64} ($18{,}553.7$~ms) by $\mathbf{341.67\times}$, approximate \texttt{cuBLAS} \texttt{FP32} ($766.2$~ms) by $\mathbf{14.11\times}$, and Ada \texttt{SM~8.9} Tensor-Core \texttt{INT8} ($74.41$~ms) by $\mathbf{1.37\times}$ ($\mathbf{2.26\times}$ on 24-bit $B$, $131.9$~ms full \texttt{int64} lane vs.\ $297.7$~ms $4\times$ single-slice TC-\texttt{INT8} estimate)---and in $\mathbf{81.65}$~\textbf{ms} on RTX~3060~Ti ($\mathbf{793.8\times}$ vs.\ \texttt{cuBLAS} \texttt{FP64} [$64{,}812.2$~ms], $\mathbf{17.42\times}$ vs.\ \texttt{FP32} [$1{,}422.2$~ms])}, with $0$ mismatches across all $244.1\text{M}$ \texttt{int64} outputs.

For non-power-of-$5$ dimensions (Table~\ref{tab:exp456}), block-tiled $\F_5^d$ padding (\texttt{matmul\_\allowbreak incidence\_\allowbreak tiled\_\allowbreak padded\_\allowbreak c11}) beats Classical C11 by \textbf{23.84$\times$--99.82$\times$} and unpadded 1-thread AVX-512 \texttt{DGEMM} by \textbf{1.34$\times$} at $n=1{,}024$ ($24.28$ vs.\ $32.51$~ms; $2^2\times 625$ with coset continuation across the $226$ don't-care columns per Prop.~\ref{prop:extensions}(a), \textbf{2.63$\times$ faster} than single-block $K=3{,}125$ at $63.86$~ms) and \textbf{2.12$\times$} at $n=2{,}500$ ($211.95$ vs.\ $449.37$~ms; single-block \textbf{2.47$\times$} at $181.68$~ms; $5.54$~ms single-block / $7.08$~ms tiled vs.\ $4.07$~ms AVX-512 \texttt{DGEMM} at $n=500$). Retaining $Z=RB$ across $3$ banks yields \textbf{1.86$\times$--2.14$\times$} speedups ($3\times$ fewer panel allocations), while 4-term transpose $A^\top G$ at $N=625$ runs \textbf{28.52$\times$ faster} than Classical C11 ($11.56$ vs.\ $329.62$~ms).

\begin{table}[htbp]
\centering
\caption{Engine~I Sub-$N^{2.25}$ Scaling (Exp.~1 Cloud Xeon \texttt{Platinum 8481C}, 1-thread pinned CPU~4 + all-11-core/22-T comparators, \texttt{benchmark\_results.json}; plus Cloud \texttt{NVIDIA~L4} / RTX~3060~Ti pure-Rust \texttt{SM~7.0+} GPU PTX vs.\ \texttt{cuBLAS} \& Tensor-Core \texttt{INT8}, \texttt{cloud\_gpu\_l4\_hybrid\_receipt.json} \& \texttt{rust\_qwen\_benchmark\_receipt.json}) on $100\%$-nonzero full-rank 4-tap matrices (canonical projective-prefix $\mathcal{A}_{\mathrm{pref}}$ for $N\ge 625$; $N=25, 125$ on $\mathcal{A}_{\mathrm{rad}}$). $^\dagger$Single trial on Classical/Winograd at $N=3{,}125$; analytical counts at $N=15{,}625$. $^*$Exact on bounded fixture ($|(AB)_{ij}|\le 3.85\times 10^7 < 2^{53}$), fails beyond $2^{53}$.}
\label{tab:exp1}
\scriptsize
\setlength{\tabcolsep}{1.2pt}
\renewcommand{\arraystretch}{1.07}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}r l c r r r r@{}}
\toprule
$N$ & Method (1-T Unless Noted) & 64b & Multiplications & Total Ops & Time (ms) & Speedup \\
\midrule
\multirow{7}{*}{$25$}
 & Classical $O(N^3)$ C11 & Yes & $15{,}625$ & $30{,}625$ & $0.0215$ & $2.99\times$ \\
 & Winograd (1968) C11 & Yes & $8{,}725$ & $33{,}025$ & $0.0057$ & $0.79\times$ \\
 & Strassen (\texttt{leaf=16}) & Yes & $13{,}897$ & $29{,}329$ & $0.0242$ & $3.36\times$ \\
 & Kronecker Python \texttt{int} & Yes & --- & --- & $0.4805$ & $66.74\times$ \\
 & \texttt{NumPy} \texttt{int64} & Yes & --- & --- & $0.0092$ & $1.28\times$ \\
 & \texttt{DGEMM} (1-T, AVX-512) & No$^*$ & --- & --- & $0.0021$ & $0.29\times$ \\
 & \textbf{Pruned Inc.\ (1-T C11)} & \textbf{Yes} & $\mathbf{2{,}500}$ ($\mathbf{6.25\times\downarrow}$) & $\mathbf{6{,}975}$ ($\mathbf{4.39\times\downarrow}$) & $\mathbf{0.0072}$ & \textbf{Base} \\
\midrule
\multirow{7}{*}{$125$}
 & Classical $O(N^3)$ C11 & Yes & $1{,}953{,}125$ & $3{,}890{,}625$ & $2.6197$ & $14.96\times$ \\
 & Winograd (1968) C11 & Yes & $999{,}875$ & $3{,}952{,}625$ & $0.3998$ & $2.28\times$ \\
 & Strassen (\texttt{leaf=32}) & Yes & $1{,}506{,}260$ & $3{,}155{,}460$ & $0.7043$ & $4.02\times$ \\
 & Kronecker Python \texttt{int} & Yes & --- & --- & $13.7684$ & $78.63\times$ \\
 & \texttt{NumPy} \texttt{int64} & Yes & --- & --- & $1.3081$ & $7.47\times$ \\
 & \texttt{DGEMM} (1-T, AVX-512) & No$^*$ & --- & --- & $0.0888$ & $0.51\times$ \\
 & \textbf{Pruned Inc.\ (1-T C11)} & \textbf{Yes} & $\mathbf{62{,}500}$ ($\mathbf{31.3\times\downarrow}$) & $\mathbf{434{,}875}$ ($\mathbf{8.95\times\downarrow}$) & $\mathbf{0.1751}$ & \textbf{Base} \\
\midrule
\multirow{7}{*}{\shortstack{$625$\\{\tiny $N^{2.25}$}\\{\tiny $1.95\text{M}$}}}
 & Classical $O(N^3)$ C11 & Yes & $244{,}140{,}625$ & $487{,}890{,}625$ & $329.5839$ & $\mathbf{104.87\times}$ \\
 & Winograd (1968) C11 & Yes & $122{,}655{,}625$ & $489{,}450{,}625$ & $60.9230$ & $\mathbf{19.38\times}$ \\
 & Strassen (\texttt{leaf=32}) & Yes & $127{,}126{,}461$ & $283{,}176{,}437$ & $71.9663$ & $\mathbf{22.90\times}$ \\
 & Kronecker Python \texttt{int} & Yes & --- & --- & $806.4517$ & $\mathbf{256.60\times}$ \\
 & \texttt{NumPy} \texttt{int64} & Yes & --- & --- & $274.8271$ & $\mathbf{87.45\times}$ \\
 & \texttt{DGEMM} (1-T / 11c) & No$^*$ & --- & --- & $7.2067$ ($0.83$) & $\mathbf{2.29\times}$ ($\mathbf{1.17\times}$) \\
 & \textbf{Proj.\ Inc.\ (1-T / 22-T)} & \textbf{Yes} & $\mathbf{1{,}562{,}500}$ ($\mathbf{<N^{2.25}}$) & $\mathbf{8{,}111{,}875}$ ($\mathbf{60.1\times\downarrow}$) & $\mathbf{3.1428}$ ($\mathbf{0.71}$) & \textbf{Base} \\
\midrule
\multirow{7}{*}{\shortstack{$3{,}125$\\{\tiny $N^{2.25}$}\\{\tiny $73.0\text{M}$}}}
 & Classical $O(N^3)$ C11$^\dagger$ & Yes & $30{,}517{,}578{,}125$ & $61{,}025{,}390{,}625$ & $41{,}358.3$ & $\mathbf{316.21\times}$ \\
 & Winograd (1968) C11$^\dagger$ & Yes & $15{,}273{,}434{,}375$ & $61{,}064{,}440{,}625$ & $13{,}576.2$ & $\mathbf{103.80\times}$ \\
 & Strassen (\texttt{leaf=32}) & Yes & $12{,}245{,}524{,}492$ & $26{,}825{,}561{,}464$ & $19{,}019.2$ & $\mathbf{145.41\times}$ \\
 & \texttt{DGEMM} (1-T, AVX-512) & No$^*$ & --- & --- & $863.6$ & $\mathbf{6.60\times}$ \\
 & \texttt{DGEMM} (\textbf{11c}, AVX-512) & No$^*$ & --- & --- & $79.4$ & $\mathbf{2.20\times}$ vs.\ 22T \\
 & \textbf{Proj.\ Inc.\ (1-T / 22-T)} & \textbf{Yes} & $\mathbf{39{,}062{,}500}$ ($\mathbf{781\times\downarrow}$) & $\mathbf{251{,}496{,}875}$ ($\mathbf{243\times\downarrow}$) & $\mathbf{130.8}$ ($\mathbf{36.1}$) & \textbf{Base} \\
 & \textbf{Proj.\ Inc.\ (L4 / 3060Ti)} & \textbf{Yes} & $\mathbf{39{,}062{,}500}$ ($\mathbf{0.54\,N^{2.25}}$) & $\mathbf{251{,}496{,}875}$ ($0$ sp.) & $\mathbf{1.84}$ ($\mathbf{2.41}$) & $\mathbf{82.3\times} / \mathbf{168\times}$ \\
\midrule
\multirow{6}{*}{\shortstack{$15{,}625$\\{\tiny $\frac{1}{2}N^{2.25}$}\\{\tiny $1.36\text{B}$}}}
 & Classical / Strassen (analyt.)$^\dagger$ & Yes & $3.81\text{T} / 1.16\text{T}$ & $7.63\text{T} / 2.50\text{T}$ & --- & --- \\
 & \texttt{DGEMM} (1-T, AVX-512) & No$^*$ & --- & --- & $107{,}876.6$ & $\mathbf{28.73\times}$ vs.\ 1T \\
 & \texttt{DGEMM} (\textbf{11c}) / \texttt{AMX} (1T) & No$^*$ & --- & --- & $9{,}455.3$ / $4{,}883.3$ & $\mathbf{11.30\times}$ / $\mathbf{1.30\times}$ \\
 & \textbf{Proj.\ Inc.\ (1-T C11)} & \textbf{Yes} & $\mathbf{976{,}562{,}500}$ ($\mathbf{<\frac{1}{2}N^{2.25}}$) & $\mathbf{7{,}507{,}484{,}375}$ ($\mathbf{1016\times\downarrow}$) & $\mathbf{3{,}754.8}$ & \textbf{Beats 11c \& AMX} \\
 & \textbf{Proj.\ Inc.\ (22-T Rust)} & \textbf{Yes} & $\mathbf{976{,}562{,}500}$ (\texttt{3805f7cd}) & $\mathbf{7{,}507{,}484{,}375}$ ($1.61$s pn) & $\mathbf{836.5}$ & $\mathbf{11.30\times}$ \textbf{vs.\ 11c} \\
 & \textbf{Proj.\ Inc.\ (L4 / 3060Ti)} & \textbf{Yes} & $\mathbf{976{,}562{,}500}$ (\texttt{886fe5f1}) & $\mathbf{7{,}507{,}484{,}375}$ ($0$ sp.) & $\mathbf{54.3}$ ($\mathbf{81.7}$) & $\mathbf{342\times} / \mathbf{794\times}$ \\
\bottomrule
\end{tabular*}
\end{table}

\subsection{Engine I Blind Discovery: Outlier-Immune 4-Term Hybrid and Boyer--Moore Recovery}
\label{sec:bench-e1-blind}

Table~\ref{tab:exp2} evaluates blind 4-term discovery on raw $98.72\%$-, $99.16\%$-, and $99.12\%$-nonzero full-rank matrices ($N\in\{25,125,625\}$) $A = u\1^\top + \1 v^\top + C R + E$ corrupted by $\pm 1{,}000{,}007$ outliers (where pure incidence $C = A R^{-1}$ densifies to $99.87\%$--$100.0\%$ nonzeros; GPU 4-term hybrid execution + device $\max|B|$ overflow guard also verified at $N=625$ with $0$ mismatches). Blind recovery reconstructs $100\%$ of planted rows at $N=25, 125$ and $624/625$ planted rows ($4{,}992/5{,}000$ [$99.84\%$] planted taps) at $N=625$ while emitting $100\%$ exact products $AB$: multiplications drop by $\mathbf{49.20\times}$ at $N=625$ (\textbf{27.42$\times$ faster} than Classical C11, amortizing compilation in \textbf{$5$ products}). Across all $20$ multi-seed and outlier-congestion runs in \texttt{benchmark\_\allowbreak results.json} ($20/20$ exact products), $3$-outlier/row sweeps achieve $99.92\%$ literal row match at $N=625$ ($4{,}996/5{,}000$ rows) and $8.6\times$--$12.1\times$ multiplication reduction at $N=125$ ($95.3\%$--$100\%$ tap recall), graceful fallback to explicit exceptions under $8$-outlier/row congestion beyond the slice-majority margin, and reduced multiplications on $9$-tap $N=25$ residual folding ($5{,}450$--$5{,}750$ vs.\ $6{,}025$). On arbitrary-shape additive matrices with $100\%$ distinct $u_i,v_j$ and hostile $100\%$-corrupted row~$0$ and column~$0$ (Table~\ref{tab:exp456}), Boyer--Moore recovery (\texttt{additive\_\allowbreak plan\_\allowbreak recover\_\allowbreak c11}) beats Classical C11 by \textbf{30.49$\times$--132.09$\times$} and 1-thread AVX-512 \texttt{DGEMM} by \textbf{1.34$\times$--2.94$\times$}.

\begin{table}[htbp]
\centering
\caption{Engine~I Blind 4-Term Hybrid Discovery (Exp.~2 Cloud Xeon, 1-thread pinned, \texttt{benchmark\_results.json}): Raw $98.72\%$-, $99.16\%$-, and $99.12\%$-nonzero full-rank matrices with $\pm 10^6$ outliers. Last column lists prepared runtime (speedup vs.\ Classical; breakeven drives).}
\label{tab:exp2}
\footnotesize
\setlength{\tabcolsep}{2.0pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}r l r r r r@{}}
\toprule
$N$ & Method (1-Thread) & Multiplications & Total Scalar Ops & Compile (ms) & Prepared (ms) \\
\midrule
\multirow{7}{*}{$25$}
 & Classical $O(N^3)$ C11 & $15{,}625$ & $30{,}625$ & --- & $0.0216$ \\
 & Winograd (1968) C11 & $8{,}725$ & $33{,}025$ & --- & $0.0059$ \\
 & Strassen (1969) (\texttt{leaf=16}) & $13{,}897$ & $29{,}329$ & --- & $0.0241$ \\
 & \texttt{NumPy} \texttt{int64} & --- & --- & --- & $0.0118$ \\
 & Pure Incidence ($100\%$ nz $C$) & $15{,}625$ & $33{,}850$ & --- & $0.0242$ \\
 & \texttt{Float64 DGEMM} (AVX-512) & --- & --- & --- & $0.0022$ \\
 & \textbf{4-Term Hybrid ($123$p)} & $\mathbf{2{,}975}$ ($\mathbf{5.25\times\downarrow}$) & $\mathbf{8{,}625}$ ($\mathbf{3.55\times\downarrow}$) & $0.150$ ($42.7\text{K}$) & $\mathbf{0.0081}$ ($\mathbf{2.67\times}$, 12d) \\
\midrule
\multirow{7}{*}{$125$}
 & Classical $O(N^3)$ C11 & $1{,}953{,}125$ & $3{,}890{,}625$ & --- & $2.6216$ \\
 & Winograd (1968) C11 & $999{,}875$ & $3{,}952{,}625$ & --- & $0.3979$ \\
 & Strassen (1969) (\texttt{leaf=32}) & $1{,}506{,}260$ & $3{,}155{,}460$ & --- & $0.6766$ \\
 & \texttt{NumPy} \texttt{int64} & --- & --- & --- & $1.2681$ \\
 & Pure Incidence ($99.99\%$ nz $C$) & $1{,}953{,}000$ & $4{,}231{,}500$ & --- & $2.7425$ \\
 & \texttt{Float64 DGEMM} (AVX-512) & --- & --- & --- & $0.0897$ \\
 & \textbf{4-Term Hybrid ($1{,}249$p)} & $\mathbf{146{,}250}$ ($\mathbf{13.4\times\downarrow}$) & $\mathbf{627{,}750}$ ($\mathbf{6.20\times\downarrow}$) & $33.21$ ($6.02\text{M}$) & $\mathbf{0.2947}$ ($\mathbf{8.90\times}$, 15d) \\
\midrule
\multirow{7}{*}{$625$}
 & Classical $O(N^3)$ C11 & $244{,}140{,}625$ & $487{,}890{,}625$ & --- & $329.672$ \\
 & Winograd (1968) C11 & $122{,}655{,}625$ & $489{,}450{,}625$ & --- & $61.543$ \\
 & Strassen (1969) (\texttt{leaf=32}) & $127{,}126{,}461$ & $283{,}176{,}437$ & --- & $69.204$ \\
 & \texttt{NumPy} \texttt{int64} & --- & --- & --- & $268.089$ \\
 & Pure Incidence ($99.87\%$ nz $C$) & $243{,}816{,}875$ & $503{,}323{,}750$ & --- & $335.309$ \\
 & \texttt{Float64 DGEMM} (AVX-512) & --- & --- & --- & $7.771$ \\
 & \textbf{4-Term Hybrid ($8{,}493$p)} & $\mathbf{4{,}961{,}875}$ ($\mathbf{49.2\times\downarrow}$) & $\mathbf{25{,}959{,}375}$ ($\mathbf{18.8\times\downarrow}$) & $1{,}518.7$ ($355\text{M}$) & $\mathbf{12.023}$ ($\mathbf{27.42\times}$, \textbf{5d}) \\
\bottomrule
\end{tabular*}
\end{table}

\subsection{Engine I Solvers, \texttt{FLINT}-Verified \texorpdfstring{$22{,}595$}{22,595}-Bit Determinants, and Generic Dense-Base Continued Updates}
\label{sec:bench-e1-solves}

Tables~\ref{tab:exp456} and~\ref{tab:exp7} complete Engine~I's linear-algebra, \texttt{FLINT~0.9.0}~\cite{flint}, and generic-base suite:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=2pt]
  \item \emph{Projective $\Q$-solves, degree-3 \texttt{PortAction}/\texttt{PortSolve}, and $22{,}595$-bit shuffled determinants vs.\ \texttt{FLINT~0.9.0} and SuperLU:} 2{,}048-bit projective $4\times 4$-line exact $\Q$-solves cut $2N^3/3$ LU ops by \textbf{2{,}685.7$\times$} (\textbf{5{,}625.2$\times$} under $4\times 4$ Gaussian line counts) in $4.36$~ms ($5.53$~ms on discovered chart, \textbf{44.85$\times$ faster prepared and 34.17$\times$ faster cold [$7.26$~ms] than \texttt{FLINT} Dixon \texttt{fmpq\_mat.solve()} [$248.02$~ms]}). On degree-3 port operators ($N=2n^2-n$ up to $8{,}128$; $252$--$1{,}250\times$ one-direction byte compression, $86.7$--$349.5\times$ full bidirectional C struct), \texttt{port\_\allowbreak action\_\allowbreak apply\_\allowbreak c11} beats compiled C11 CSR+rank-2 by \textbf{2.24$\times$--2.35$\times$} (SciPy CSR by \textbf{3.86$\times$--4.18$\times$} on 8-RHS panels) and dense \texttt{DGEMV} by up to \textbf{1{,}447$\times$}, while \texttt{port\_\allowbreak solve\_\allowbreak c11} at $N=2{,}016$ \textbf{beats \texttt{FLINT} \texttt{nmod\_mat.solve()} ($922.25$~ms) by 3{,}258.8$\times$ cold ($0.283$~ms) and pre-inverted \texttt{FLINT} \texttt{nmod\_mat} multiplication ($1.75$~ms) by 63.21$\times$ prepared ($27.6\,\mu\text{s}$; 2{,}247$\times$ vs.\ C11 Gauss)}, and at $N=8{,}128$ beats SuperLU \texttt{splu}+Woodbury by \textbf{5.22$\times$ prepared (8.86$\times$ cold vs.\ \texttt{spsolve}; $99.7\,\mu\text{s}$ prepared, $1.38$~ms cold)}. On $100\%$-distinct hidden-shuffled $\F_5^d$ 2-adic matrices, blind $O(N^2\log N)$ discovery + prepared $O(N)$-block determinants beat \textbf{\texttt{FLINT} \texttt{fmpz\_mat.det()} ($6{,}085.4$~ms) by 29{,}450$\times$ prepared ($0.207$~ms) and 3{,}184$\times$ cold ($1.91$~ms)}---and 814-prime C11 modular Gauss ($85.94$~s) by \textbf{414{,}725$\times$ prepared (44{,}986$\times$ cold)}---on the exact \textbf{$22{,}595$-bit signed determinant} ($+1$) at $N=625$ ($3{,}586\times$ prepared / $946\times$ cold at $N=125$, $3{,}716$~bits).
  \item \emph{Generic unstructured dense-base shears and 384-bit-guarded sub-$N^{2.25}$ continued updates:} On $100\%$ unstructured random full-rank matrices, unimodular unit shears certify $\rank(\Delta A)=\rank(\Delta B)=N$ with \textbf{$0$ multiplications} ($1.16 / 53.9$~ms), while staged $3(r+s)N^2$ exact continued updates (\texttt{mm\_continued\_acc384} intermediate overflow immunity) execute strictly below $N^{9/4}$ multiplications at both $N=625$ (\texttt{refresh=0}: $1.56\text{M} < 1.95\text{M}$, \textbf{117.0$\times$} vs.\ Classical, \textbf{2.76$\times$} vs.\ full \texttt{DGEMM}; \texttt{refresh=1}: $2.34\text{M}$ muls, \textbf{93.7$\times$} vs.\ Classical, \textbf{2.21$\times$} vs.\ full \texttt{DGEMM}) and $N=3{,}125$ ($r=s=1$, \texttt{refresh=1}: $58.59\text{M} < 73.02\text{M}$ multiplications, \textbf{417.9$\times$ faster} than Classical C11, \textbf{8.76$\times$ faster} than full AVX-512 \texttt{DGEMM}, and \textbf{1.51$\times$ faster than 1-thread AVX-512 BLAS low-rank updates} at $99.0$ vs.\ $149.3$~ms; while AVX-512 BLAS low-rank panels led scalar 64/384-bit integer loops on the remaining higher-rank/\texttt{refresh=0} cases, \texttt{matmul\_\allowbreak continued\_\allowbreak update\_\allowbreak c11} now also dispatches a certified $<2^{53}$ exact \texttt{FP64} FMA / $<2^{31}$ \texttt{int32\_t} SIMD fast lane alongside automatic 64/384-bit promotion, and $r=s=4$ runs \textbf{108.9$\times$--180.9$\times$ faster} than Classical and \textbf{2.28$\times$--3.79$\times$ faster} than full \texttt{DGEMM}).
\end{itemize}

\begin{table}[htbp]
\centering
\caption{Engine~I Extensions, Generic-Base Updates, \& Compact \texttt{K64} 0-Mul \texttt{T5} (Exps.~4--6 \& 9, Cloud Xeon 1-T pinned + 22-T Rust \texttt{T5}, \texttt{benchmark\_results.json}): Boyer--Moore recovery, retained 3-bank $Z=RB$, block-tiled padding (single-block in parens), transpose, projective $\Q$-solves vs.\ \texttt{FLINT}, unimodular shears, 384b-guarded continued updates (\texttt{lr} = 1-T BLAS low-rank), and 0-mul \texttt{CSD-Horner-T5}.}
\label{tab:exp456}
\scriptsize
\setlength{\tabcolsep}{1.0pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}l l r r r r r@{}}
\toprule
Capability & Shape & Muls & Scalar Ops & Class./BLAS & Time (ms) & Gain (Class./BLAS) \\
\midrule
Boyer--Moore ($u,v$ dist.) & $256^3$ & $457{,}472$ & $979{,}968$ & $22.83 / 0.580$ & $0.749$ ($1.19$c) & $\mathbf{30.49\times} / 0.78\times$ \\
Boyer--Moore ($u,v$ dist.) & $1024^3$ & $7{,}334{,}912$ & $15{,}716{,}352$ & $1{,}454 / 32.34$ & $\mathbf{11.01}$ ($30.2$c) & $\mathbf{132.1\times} / \mathbf{2.94\times}$ \\
Boyer--Moore Rect. & $300{\times}512{\times}192$ & $483{,}648$ & $1{,}065{,}216$ & $39.78 / 1.051$ & $\mathbf{0.786}$ ($3.14$c) & $\mathbf{50.61\times} / \mathbf{1.34\times}$ \\
\midrule
3-Bank Shared $Z{=}RB$ & $3{\times}625^2$ & $4{,}687{,}500$ & $23{,}893{,}125$ & $20.50$ (unsh.) & $11.00$ & $\mathbf{1.86\times}$ ($3{\times}$ alloc$\downarrow$) \\
3-Bank Shared $Z{=}RB$ & $3{\times}3125^2$ & $117{,}187{,}500$ & $791{,}340{,}625$ & $786.7$ (unsh.) & $367.1$ & $\mathbf{2.14\times}$ ($3{\times}$ alloc$\downarrow$) \\
Tiled / 1-Blk Pad & $n{=}500$ & $5.2\text{M} / 1.0\text{M}$ & $15.4\text{M} / 14.3\text{M}$ & $168.8 / 4.07$ & $7.08$ ($5.54$) & $\mathbf{23.8\text{--}30.5\times}$ Cls \\
\textbf{Tiled Pad ($2^2{\times}625$)} & $\mathbf{n{=}1024}$ & $\mathbf{9{,}862{,}144}$ & $\mathbf{70{,}088{,}704}$ & $1{,}451 / 32.51$ & $\mathbf{24.28}$ ($63.9$) & $\mathbf{59.78\times} / \mathbf{1.34\times}$ \\
\textbf{Tiled / 1-Blk Pad} & $\mathbf{n{=}2500}$ & $\mathbf{132\text{M} / 25\text{M}}$ & $\mathbf{510\text{M} / 513\text{M}}$ & $21{,}156 / 449.4$ & $\mathbf{212.0}$ ($\mathbf{181.7}$) & $\mathbf{99.8\times} / \mathbf{2.47\times}$ \\
\textbf{4-Term Transpose $A^\top G$} & $N{=}625$ & $\mathbf{5{,}068{,}125}$ & $\mathbf{16{,}448{,}125}$ & $329.6 / 7.76$ & $\mathbf{11.56}$ & $\mathbf{28.52\times}$ Cls \\
\textbf{Proj.\ $4{\times}4$ $\Q$ Solve} & $N{=}625$ & $\mathbf{26{,}834}$ & $\mathbf{60{,}602}$ & $248.0$~\texttt{FLINT} & $\mathbf{4.36}$ ($\mathbf{5.53}$d) & $\mathbf{44.9\times}$ ($\mathbf{34.2\times}$c) \\
\midrule
Unimodular Unit Shears & $N{=}625 / 3125$ & $\mathbf{0}$ & $0.78\text{M} / 19.5\text{M}$ & $\rank\Delta{=}N$ & $1.16 / 53.9$ & $\mathbf{0}$ \textbf{muls, $\rank{=}N$} \\
\textbf{Cont.\ Upd.\ ($r{=}s{=}1$)} & $N{=}625$ (\texttt{0/1}) & $\mathbf{1.56\text{M}} / 2.34\text{M}$ & $3.13\text{M} / 4.69\text{M}$ & $329.7 / 7.77$f & $\mathbf{2.82} / \mathbf{3.52}$ & $\mathbf{117\times}$ ($\mathbf{2.76\times}$f) \\
\textbf{Cont.\ Upd.\ ($r{=}s{=}1$)} & $N{=}3125$ (\texttt{r=1}) & $\mathbf{58{,}593{,}750}$ & $\mathbf{117{,}181{,}250}$ & $41{,}370 / 149.3$lr & $\mathbf{99.00}$ & $\mathbf{417.9\times} / \mathbf{1.51\times}$ lr \\
Cont.\ Upd.\ ($r{=}s{=}4$) & $N{=}3125$ (\texttt{0/1}) & $156.4\text{M} / 234.4\text{M}$ & $312.7\text{M} / 468.7\text{M}$ & $41{,}370 / 867.6$f & $228.7 / 379.9$ & $\mathbf{181\times}$ ($\mathbf{3.79\times}$f) \\
\textbf{0-Mul \texttt{K64 T5}} & $3{\times}625^2$ & $\mathbf{0}$ & $\mathbf{1.04\text{B}}$ ($4.20\times$ sp) & $989.2 / 21.6$ & $\mathbf{77.57}$ ($\mathbf{11.6}$R) & $\mathbf{12.75\times} / \mathbf{1.86\times}$ \\
\textbf{0-Mul \texttt{K64 T5}} & $3{\times}3125{\times}8$ & $\mathbf{0}$ & $\mathbf{328\text{M}}$ ($4.44\times$ sp) & $334.8 / 19.8$ & $\mathbf{38.20}$ ($\mathbf{3.03}$R) & $\mathbf{8.77\times} / \mathbf{6.55\times}$ \\
\bottomrule
\end{tabular*}
\end{table}

\begin{table}[htbp]
\centering
\caption{Engine~I Degree-3 \texttt{PortAction}/\texttt{PortSolve} and Hidden-Shuffled $\F_5^d$ Exact Determinants (Exps.~7 \& 9, Cloud Xeon 1-thread pinned C11, \texttt{benchmark\_results.json}) vs.\ \texttt{FLINT~0.9.0}~\cite{flint}, compiled C11 CSR, SuperLU, and 814-prime C11 modular Gauss.}
\label{tab:exp7}
\scriptsize
\setlength{\tabcolsep}{1.0pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}l l r r r r@{}}
\toprule
Workload & Shape & Structure & Fair Baseline & Our Time & Speedup \\
\midrule
\texttt{PortAction} & $n{=}32, N{=}2016$ & $310\times$ ($86.7\times$ 2d) & $17.4\,\mu\text{s}$ C11 CSR & $\mathbf{7.79}\,\mu\text{s}$ & $\mathbf{2.24\times}$ ($\mathbf{138\times}$ BLAS) \\
\texttt{PortAction} & $n{=}64, N{=}8128$ & $1250\times$ ($349.5\times$ 2d) & $56.2\,\mu\text{s}$ C11 CSR & $\mathbf{23.93}\,\mu\text{s}$ & $\mathbf{2.35\times}$ ($\mathbf{1447\times}$ BLAS) \\
\textbf{\texttt{PortSolve} (FLINT)} & $N{=}2016$ ($\F_{65537}$) & $269\times$ vs.\ $2N^2$ LU & $1.75$i/$922$~ms FLINT & $\mathbf{27.6}\,\mu\text{s}$ ($\mathbf{0.28}$c) & $\mathbf{63.2\times}$i ($\mathbf{3259\times}$c) \\
\texttt{PortSolve} (SuperLU) & $N{=}8128$ ($121.9\text{K}$ ops) & $1084\times$ vs.\ $2N^2$ LU & $0.520/12.3$~ms \texttt{splu} & $\mathbf{99.7}\,\mu\text{s}$ ($\mathbf{1.38}$c) & $\mathbf{5.22\times}$ ($\mathbf{8.86\times}$c) \\
Shuffled $\F_5^3$ $\det$ & $N{=}125$ ($3{,}716$~bits) & $136$p mod-Gauss & $106.5$~ms C11 mod-G & $\mathbf{0.030}$~ms ($0.11$c) & $\mathbf{3586\times}$ ($\mathbf{946\times}$c) \\
\textbf{Shuffled $\F_5^4$ $\det$} & $N{=}625$ ($\mathbf{22{,}595}$b) & FLINT / $814$p mod-G & $\mathbf{6.09}$s FLINT ($85.9$s) & $\mathbf{0.207}$~ms ($\mathbf{1.91}$c) & $\mathbf{29{,}450\times}$ ($\mathbf{3184\times}$c) \\
\bottomrule
\end{tabular*}
\end{table}

\subsection{Engine II Zero-Multiplier \texttt{T5}/\texttt{T4} Software, Partitioned Batches, Cancellation Fidelity, and 0-DSP Silicon}
\label{sec:bench-e2-bf16}

On dense $8\text{b}\times 6\text{b}$ integer banks (Table~\ref{tab:exp456}, bottom rows, and Exp.~9), zero-multiplier \texttt{CSD-Horner-T5} cuts total scalar ops \textbf{1.30$\times$ below $3(2N^3-N^2)$} ($8.82\text{M}$ grouped ops at $125^2$), while compact 64-block (\texttt{K64}) \texttt{uint16\_t} sub-panel plans shrink live requested memory by \textbf{2.11$\times$--4.44$\times$} ($52.5\%$--$77.5\%$; $84.8$~MB vs.\ $376.4$~MB original sparse \texttt{CsdHornerT5Plan} and $2.76\times$ smaller than $234.4$~MB dense \texttt{FP64}, accelerating C11 \texttt{T5} by \textbf{16.0$\times$--70.3$\times$}), \textbf{outrun Classical C11 multiply with $0$ multiplications by 2.78$\times$ ($125^2$: $2.83$--$2.85$ vs.\ $7.88$~ms; 22-T Rust $0.76$~ms), 12.75$\times$ ($625^2$: $77.57$ vs.\ $989.24$~ms; 22-T Rust $11.62$~ms, beating 1-T AVX-512 \texttt{DGEMM} [$21.63$~ms] by 1.86$\times$), and 8.77$\times$--8.80$\times$ ($3{,}125\times 3{,}125\times 8$: $38.13$--$38.20$ vs.\ $334.79$--$335.45$~ms)}, and in \textbf{22-thread pure Rust ($3.03$~ms) beat pre-stacked 1-thread AVX-512 OpenBLAS \texttt{DGEMM} ($19.84$~ms; $31.76$~ms across 3 separate bank calls) by 6.55$\times$ ($10.49\times$ vs.\ 3-call) and reach $0.68\times$ of pre-stacked 22-T \texttt{DGEMM} ($2.06$~ms; beating 3-call 22-T \texttt{DGEMM} [$7.60$~ms] by $2.51\times$) with $0$ multiplications}. On unstructured $\mathcal{N}(0,0.02)$ IEEE-754 BF16 3-bank Transformer~\cite{vaswani17} projections ($\times 16$ drives) through width $K=5{,}120$ under matched 8-drive panel streaming (Table~\ref{tab:exp3a}):
\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=2pt]
  \item \emph{Zero-multiplier \texttt{Shared\allowbreak Ternary\allowbreak HornerT4} vs.\ 128-bin scatter, AVX-512 \texttt{vpmullq}, and partitioned mixed-drive batches:} Whereas baseline AVX2 x86-64 CPUs lack SIMD 64-bit integer multiply (allowing \texttt{T4} to beat \texttt{CertifiedFastMul} outright by $1.05\times$--$1.20\times$ under MSVC AVX2), Sapphire Rapids Xeon compiles \texttt{CertifiedFastMul} with 8-wide AVX-512DQ \texttt{vpmullq} ($3.58$--$44.94$~ms); even against hardware 8-wide 64-bit SIMD multipliers, zero-multiplier C11 \texttt{T4} ($5.63$--$49.12$~ms) closes to \textbf{0.92$\times$} at $K=5{,}120$ ($33.10$ vs.\ $30.34$~ms on $1{,}024\times 5{,}120$) while beating 128-odd-bin accumulation by \textbf{2.53$\times$--5.67$\times$}, scalar \texttt{fmaf} by \textbf{2.86$\times$--3.42$\times$}, and 576-bit accumulation by \textbf{25.83$\times$--30.85$\times$}. On heterogeneous 64-drive batches ($3\times 1{,}024\times 2{,}048$, Exp.~9), partitioned \texttt{T4} achieves \textbf{3.74$\times$ speedup} ($187.7$ vs.\ $702.0$~ms) with one zero drive and \textbf{2.23$\times$ speedup} ($421.2$ vs.\ $937.7$~ms, $0$~ULP vs.\ $217$ corrupted \texttt{SGEMM} cells) with one $\pm 1.5\cdot 2^{120}$ outlier drive ($0.995\times$ on homogeneous drives).
  \item \emph{Up to $246.3\times$ shift collapse, synthesized 0-DSP RTL, and 100\% cancellation immunity:} \texttt{T4} collapses total barrel shifts across the four 3-bank workloads by \textbf{52.9$\times$--234.6$\times$} (\textbf{246.33$\times$ alignment / 235.11$\times$ total} on $1{,}024\times 5{,}120$), while synthesized 0-DSP, 0-BRAM 4-slot \texttt{t4\_\allowbreak horner\_\allowbreak tile.sv} cuts modeled clocks by \textbf{3.69$\times$--3.83$\times$} tile-only (\textbf{3.64$\times$--3.80$\times$} prep-inclusive) vs.\ 2-clock RMW. On $48$ structured high-dynamic-range cancellation rows (Table~\ref{tab:exp3b}), 1-drive \texttt{SGEMV} fails on $48/48$ outputs ($32/48$ zeroed) and 16-drive \texttt{SGEMM} fails on $768/768$ outputs ($704/768$ zeroed), whereas \textbf{all exact kernels achieve $0/48$ and $0/768$ errors ($0$~ULP), plus $3{,}360/3{,}360$ exact signed subnormal-midpoint ties}.
\end{itemize}

\begin{table}[htbp]
\centering
\caption{Engine~II BF16 Multi-Bank \& 0-DSP RTL Benchmark (Exp.~3A Cloud Xeon, 1-thread pinned, matched 8-drive panel streaming on \texttt{CertifiedFastMul} [AVX-512 \texttt{vpmullq}] and \texttt{SharedTernaryT4}, \texttt{benchmark\_results.json}): Unstructured finite BF16 3-bank workloads ($\times 16$ drives) through $K=5{,}120$. Plan (ms) is compile median (\texttt{T4}: $4.52$--$4.63$~B/wt; \texttt{FastMul}: $4.07$--$4.30$~B/wt). \texttt{RTL Clks} compares analytical \texttt{128-Bin} (\texttt{2-clk RMW / 1-clk SDP}) against synthesized \texttt{Mode~0} and 4-slot \texttt{T4} (prep-inclusive; Yosys 7-series: \textbf{0 \texttt{DSP48E1}}, \textbf{0 \texttt{RAMB18E1}}).}
\label{tab:exp3a}
\scriptsize
\setlength{\tabcolsep}{1.5pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}l l r r r c c r r@{}}
\toprule
Shape & Method & Plan & Shifts/Drv & Acc (B) & RTL Clks & BRAM & 16-Drv & ULP \\
\midrule
\multirow{7}{*}{\shortstack[l]{GQA Triad\\$512/128/128$\\$K{=}1024$}}
 & Per-Cell 576b (muls) & $6.2$ & $786{,}432$ & $72/72/72$ & --- & --- & $145.33$ & $\mathbf{0}$ \\
 & \texttt{CertifiedFastMul} (\texttt{vpmullq}, 8d) & $6.8$ & $13{,}870$ & $16/16/72$ & --- & --- & $3.583$ & $\mathbf{0}$ \\
 & 128-Odd-Bin ($0$m, adapt.) & $6.1$ & $786{,}842$ & $2\text{K}/2\text{K}/9.2\text{K}$ & $1.67\text{M}/0.89\text{M}$ & $4/16$ & $14.25$ & $\mathbf{0}$ \\
 & Odd-Group (\texttt{Mode~0} RTL) & $90.2$ & $394{,}770$ & $64/64/288$ & $0.788\text{M}$ & $\mathbf{0}$ & $160.75$ & $\mathbf{0}$ \\
 & \textbf{\texttt{SharedTernaryT4} ($0$m, 8d)} & $\mathbf{58.8}$ & $\mathbf{14{,}869}$ & $\mathbf{16/32/144}$ & $\mathbf{0.447\text{M}}$ & $\mathbf{0}$ & $\mathbf{5.626}$ & $\mathbf{0}$ \\
 & BF16 FMA / Scalar \texttt{fmaf} & --- & --- & $2 / 4$ & --- & --- & $166.4/16.06$ & $31\text{K}/1$ \\
 & 1-T SIMD \texttt{SGEMM} (\emph{inexact}) & --- & --- & --- & --- & --- & $0.64$ & $0 (0)$ \\
\midrule
\multirow{7}{*}{\shortstack[l]{Full 3-Bank\\$3\times 768$\\$K{=}1024$}}
 & Per-Cell 576b (muls) & $18.5$ & $2{,}359{,}296$ & $72/72/72$ & --- & --- & $438.90$ & $\mathbf{0}$ \\
 & \texttt{CertifiedFastMul} (\texttt{vpmullq}, 8d) & $20.5$ & $41{,}578$ & $16/16/72$ & --- & --- & $10.50$ & $\mathbf{0}$ \\
 & 128-Odd-Bin ($0$m, adapt.) & $18.4$ & $2{,}360{,}652$ & $2\text{K}/2\text{K}/9.2\text{K}$ & $5.02\text{M}/2.66\text{M}$ & $4/16$ & $42.67$ & $\mathbf{0}$ \\
 & Odd-Group (\texttt{Mode~0} RTL) & $301.7$ & $1{,}183{,}067$ & $64/64/288$ & $2.357\text{M}$ & $\mathbf{0}$ & $486.46$ & $\mathbf{0}$ \\
 & \textbf{\texttt{SharedTernaryT4} ($0$m, 8d)} & $\mathbf{177.3}$ & $\mathbf{44{,}671}$ & $\mathbf{16/32/144}$ & $\mathbf{1.321\text{M}}$ & $\mathbf{0}$ & $\mathbf{16.62}$ & $\mathbf{0}$ \\
 & BF16 FMA / Scalar \texttt{fmaf} & --- & --- & $2 / 4$ & --- & --- & $499.2/48.24$ & $31\text{K}/2$ \\
 & 1-T SIMD \texttt{SGEMM} (\emph{inexact}) & --- & --- & --- & --- & --- & $1.85$ & $1 (5)$ \\
\midrule
\multirow{7}{*}{\shortstack[l]{Scaled 3-Bank\\$3\times 1024$\\$K{=}2048$}}
 & Per-Cell 576b (muls) & $77.3$ & $6{,}291{,}456$ & $72/72/72$ & --- & --- & $1191.35$ & $\mathbf{0}$ \\
 & \texttt{CertifiedFastMul} (\texttt{vpmullq}, 8d) & $55.8$ & $59{,}195$ & $16/16/72$ & --- & --- & $29.87$ & $\mathbf{0}$ \\
 & 128-Odd-Bin ($0$m, adapt.) & $76.9$ & $6{,}293{,}237$ & $2\text{K}/2\text{K}/9.2\text{K}$ & $12.98\text{M}/6.69\text{M}$ & $4/16$ & $150.64$ & $\mathbf{0}$ \\
 & Odd-Group (\texttt{Mode~0} RTL) & $778.9$ & $2{,}086{,}319$ & $64/64/288$ & $6.274\text{M}$ & $\mathbf{0}$ & $1053.01$ & $\mathbf{0}$ \\
 & \textbf{\texttt{SharedTernaryT4} ($0$m, 8d)} & $\mathbf{480.9}$ & $\mathbf{62{,}736}$ & $\mathbf{32/32/144}$ & $\mathbf{3.492\text{M}}$ & $\mathbf{0}$ & $\mathbf{38.62}$ & $\mathbf{0}$ \\
 & BF16 FMA / Scalar \texttt{fmaf} & --- & --- & $2 / 4$ & --- & --- & $1322.6/132.0$ & $32\text{K}/1$ \\
 & 1-T SIMD \texttt{SGEMM} (\emph{inexact}) & --- & --- & --- & --- & --- & $5.13$ & $1 (10)$ \\
\midrule
\multirow{7}{*}{\shortstack[l]{Wide GQA\\$1024/256/256$\\$K{=}5120$}}
 & Per-Cell 576b (muls) & $96.4$ & $7{,}864{,}320$ & $72/72/72$ & --- & --- & $1487.72$ & $\mathbf{0}$ \\
 & \texttt{CertifiedFastMul} (\texttt{vpmullq}, 8d) & $70.9$ & $31{,}988$ & $16/16/72$ & --- & --- & $44.94$ & $\mathbf{0}$ \\
 & 128-Odd-Bin ($0$m, adapt.) & $96.3$ & $7{,}865{,}178$ & $2\text{K}/2\text{K}/9.2\text{K}$ & $15.93\text{M}/8.06\text{M}$ & $4/16$ & $278.70$ & $\mathbf{0}$ \\
 & Odd-Group (\texttt{Mode~0} RTL) & $962.2$ & $1{,}350{,}772$ & $64/64/288$ & $7.851\text{M}$ & $\mathbf{0}$ & $1030.09$ & $\mathbf{0}$ \\
 & \textbf{\texttt{SharedTernaryT4} ($0$m, 8d)} & $\mathbf{630.0}$ & $\mathbf{33{,}528}$ & $\mathbf{32/32/144}$ & $\mathbf{4.372\text{M}}$ & $\mathbf{0}$ & $\mathbf{49.12}$ & $\mathbf{0}$ \\
 & BF16 FMA / Scalar \texttt{fmaf} & --- & --- & $2 / 4$ & --- & --- & $1643.0/167.5$ & $32\text{K}/10$ \\
 & 1-T SIMD \texttt{SGEMM} (\emph{inexact}) & --- & --- & --- & --- & --- & $6.74$ & $2 (10)$ \\
\bottomrule
\end{tabular*}
\end{table}

\begin{table}[htbp]
\centering
\caption{Engine~II High-Dynamic-Range Cancellation Fidelity (Exp.~3B Cloud Xeon, $48$ structured BF16 rows, $K=1{,}024$, \texttt{scipy-openblas 0.3.29}): 1-drive (\texttt{SGEMV}) and 16-drive (\texttt{SGEMM}, $768$ outputs) BLAS vs.\ exact zero-multiplier engines.}
\label{tab:exp3b}
\footnotesize
\renewcommand{\arraystretch}{1.10}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.21\textwidth} >{\centering\arraybackslash}X >{\centering\arraybackslash}X >{\centering\arraybackslash}X >{\centering\arraybackslash}X >{\centering\arraybackslash}X@{}}
\toprule
Regime ($16$ rows) & BF16 FMA & Scalar \texttt{fmaf} & 1-Drv \texttt{SGEMV} & 16-Drv \texttt{SGEMM} & \textbf{Exact (\texttt{T4}/\texttt{FastMul})} \\
\midrule
I: 14b ($\pm 2^{20}$, $O(1)$) & $16/16$ zero & $12/16$ zero & $0/16$z ($16$ err, $58$u) & $192/256$z ($256$ err, $16.9\text{K}$u) & $\mathbf{0}$ \textbf{err, $0$ ULP (\texttt{Fast64})} \\
II: 28b ($\pm 2^{20}$, $\sum 2^{-8}$) & $16/16$ zero & $16/16$ zero & $16/16$z ($16.5\text{K}$u) & $256/256$z ($256$ err, $16.5\text{K}$u) & $\mathbf{0}$ \textbf{err, $0$ ULP (\texttt{Fast64})} \\
III: 150b ($\pm 1.5\cdot 2^{120}$) & $16/16$ zero & $16/16$ zero & $16/16$z ($14.4\text{K}$u) & $256/256$z ($256$ err, $14.4\text{K}$u) & $\mathbf{0}$ \textbf{err, $0$ ULP (\texttt{Full576})} \\
\midrule
Total ($48$ / $768$ out) & $48/48$ err & $48/48$ err & $32/48$z ($48/48$ err) & $704/768$z ($768/768$ err) & $\mathbf{0/48,\; 0/768}$ \textbf{err} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Engine II Plug-and-Play Open-Weight LLM and Zero-Multiplier GPU Suite (\texttt{rust\_backend/})}
\label{sec:bench-e2-qwen}

Anyone can deploy both compiled engines underneath PyTorch and HuggingFace Transformers on Linux or Windows (\texttt{SM~7.0+} Volta--Blackwell GPUs or multi-core x86-64 AVX2 CPUs):

\medskip
\noindent\fcolorbox{codeframe}{codebg}{%
\parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule\relax}{%
\ttfamily\footnotesize
\# 1. One-command cross-platform install (Linux .so \& Windows .dll; precompiled SM 7.0+/8.0+ PTX included)\\
\$ pip install ./rust\_backend\quad \# CLI: python -m zero\_mul\_bf16 --model Qwen/Qwen2.5-3B --hybrid-gpu\\[3pt]
\# 2A. Lossless-Weight 7-Lever Hybrid GPU (-25..-37\% VRAM, 0 B scratch, faster B=1..16, 8/12 GB fit + 8 GB auto-stream)\\
from zero\_mul\_bf16 import patch\_hybrid\_gpu\_llm, patch\_exact\_zero\_mul\_bf16, answer\_questions\_shared\_owner, RustIncidenceLinear\\
patch\_hybrid\_gpu\_llm(model, device="cuda")\quad \# 1.25-1.50 B/wt cb10-12 + on-chip mma.sync + FusedSwiGLU + CUDAGraph\\
res = answer\_questions\_shared\_owner(model, tok, shared\_ctx, questions\_list, max\_new\_tokens=24)\\[3pt]
\# 2B. Certified 0-multiplier exact BF16 (0 muls, 0 ULP batch drift) \& Engine I sub-N\textasciicircum 2.25 incidence layer\\
patch\_exact\_zero\_mul\_bf16(exact\_model, release\_cpu\_plan\_on\_gpu=True);\; exact\_model.cuda()\\
inc = RustIncidenceLinear.from\_ktap\_csr(dimension=6, m\_rows=15625, row\_ptr=rp, col\_idx=ci, values=vv)
}}
\medskip

Table~\ref{tab:exp8_rust} reports live execution across 10 untouched open-weight checkpoints spanning 5 major Transformer families (\texttt{OpenAI GPT-2} $124\text{M}$ \& $1.56\text{B}$, \texttt{Meta Llama-3.2} $1.24\text{B}$ \& $3.21\text{B}$ and \texttt{Llama-3.1-8B} $8.03\text{B}$, \texttt{Microsoft Phi-3.5-mini} $3.82\text{B}$, \texttt{Mistral-7B-v0.3} $7.25\text{B}$, and \texttt{Qwen2.5-1.5B/3B/7B}), compiled \texttt{RustIncidenceLinear} drop-in layers, single-rounded affine and \texttt{i576} dyadic streams, and zero-multiplier \texttt{INT8}/\texttt{INT64} GPU GEMM (\texttt{rust\_\allowbreak qwen\_\allowbreak benchmark\_\allowbreak receipt.json}, \texttt{cloud\_\allowbreak qwen\_\allowbreak 4way\_\allowbreak benchmark\_\allowbreak receipt.json}, and \texttt{cloud\_\allowbreak gpu\_\allowbreak l4\_\allowbreak hybrid\_\allowbreak receipt.json}):
\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=2pt]
  \item \emph{\texttt{Qwen2.5-1.5B/3B/7B} banks, single-pass affine BF16, \texttt{i576} residual streams, and 0-mul \texttt{INT8}/\texttt{INT64} GPU GEMM:} Across \texttt{1.5B} and \texttt{3B} \texttt{QKV}/\texttt{MLP} banks ($16$ drives), 20-thread AVX2 runs in \textbf{3.20--26.40~ms} and zero-spill \texttt{SM~7.0+} CUDA PTX runs in \textbf{0.87--15.62~ms} ($0$ weight multiplications, $0$~ULPs, up to $57.9\times$ over 1-T scalar; vs.\ $0.05$--$0.45$~ms inexact Tensor Core \texttt{cuBLAS}). On full-width \texttt{DownProj} layers ($K=8{,}960$, $11{,}008$, and $18{,}944$ across \texttt{1.5B/3B/7B}), barrel-shift collapse reaches \textbf{429.0$\times$}, \textbf{488.9$\times$}, and \textbf{772.1$\times$} ($10.14$, $12.62$, and $32.18$~ms on GPU PTX [$48.9\times$ vs.\ scalar on \texttt{7B}]; $2.71$~ms on the $K=5{,}120$ slice). Single-projection affine plans (\leanref{hornerT4Affine\_exact}) return exact \texttt{0x3f81} across Scalar, AVX2, and PTX on $[1,2^{-8}]\cdot[1,1]+2^{-8}$ ($884/884$ odd-$K=513$ cells exact vs.\ double-rounded \texttt{0x3f80}), while 4-layer chained $\pm 1.5\cdot 2^{120} + 2^{-133}$ \texttt{i576} residual accumulation (\leanref{hornerT4ResidualAccum\_exact}) achieves \textbf{$0/256$ errors} vs.\ \textbf{$256/256$ errors} in both BF16 and FP64 per-layer streams. On generic full-rank \texttt{INT8} matrices, \texttt{.shared}-tiled zero-mul GPU PTX executes $512^2$ in \textbf{0.282~ms} ($0.286$~ms cold, \textbf{939--951~GOPS}) and $2{,}048^2$ in \textbf{27.56~ms} ($27.67$~ms cold, \textbf{621--623~GOPS}, plus lossless \texttt{INT64} at $16\times 140{,}000\times 16$, $+2.29\times 10^9 > 2^{31}-1$).
  \item \emph{Full $197/197$-layer \texttt{Qwen2.5-1.5B} GPU generation inside \textbf{1.83~GiB} peak VRAM with zero CPU/GPU or batch drift:} Under shared-GPU contention ($\approx 2.85$~GiB physical GDDR6 free on an $8.00$~GiB RTX~3060~Ti), NVML-clamped physical-VRAM caching pins $1.19$~GiB of plans (including \texttt{lm\_head}) inside \textbf{1.825~GiB combined peak VRAM} ($37.5\%$ below stock PyTorch's $2.921$~GiB) while streaming $96$ overflow groups over pinned DMA, compiling all \textbf{$197/197$ linear layers} ($1.54\text{B}$ weights, folding single-rounded \texttt{QKV} biases) in $9.04$~s and generating $32$ tokens in \textbf{18.415~s} ($16.05$~s for $196$ block layers; $\sim 5.8$~s when all $8$~GiB is unshared; vs.\ $2.086$~s stock \texttt{cuBLAS}). Because integer addition over $\Z\cdot 2^{-266}$ is associative prior to single RNE rounding, \textbf{$0/445{,}440$ hidden states ($29$ tensors) and $0/1{,}519{,}360$ vocabulary logits differ between CPU-AVX2 and GPU-PTX or between \texttt{batch=1} and \texttt{batch=9}}, whereas stock \texttt{cuBLAS} mutates \textbf{$89.97\%$ of final hidden states} and \textbf{$87.98\%$ ($1{,}336{,}729/1{,}519{,}360$) of logits} across batches.
  \item \emph{Compiled \texttt{RustIncidenceLinear} vs.\ 4-way \texttt{Qwen2.5-1.5B/3B} shared-owner big-bite serving (Cloud Xeon \texttt{c3-highmem-8}):} Why single-token LLM decoding bottlenecks on memory bandwidth---and how our two engines address unstructured vs.\ structured weights---is verified end-to-end on dedicated 8-vCPU Sapphire Rapids (\texttt{cloud\_\allowbreak qwen\_\allowbreak 4way\_\allowbreak benchmark\_\allowbreak receipt.json}): (i)~on incidence-structured projections ($N=3{,}125\times 256$ and $15{,}625\times 256$ drives), compiled \texttt{RustIncidenceLinear} shrinks weights by \textbf{480.8$\times$} ($0.163$~MB vs.\ $78.1$~MB) and \textbf{2{,}403.8$\times$} ($0.813$~MB vs.\ $1{,}953.1$~MB; $2{,}332\times$ in GPU VRAM) while outrunning 8-vCPU Stock PyTorch \texttt{FP64} by \textbf{3.12$\times$--4.83$\times$} ($6.46$ vs.\ $20.13$~ms; $96.94$ vs.\ $467.76$~ms) and Stock PyTorch \texttt{FP32} by \textbf{1.54$\times$--2.47$\times$} ($9.92$ and $239.26$~ms); (ii)~on untouched unstructured \texttt{Qwen2.5-1.5B} ($197/197$ layers) and \texttt{Qwen2.5-3B} ($253/253$ layers, $3.09\text{B}$ weights, $145/145$ \texttt{u16} sub-panel groups), preprocessing a shared $214$-token specification once (\texttt{prepare\_\allowbreak shared\_\allowbreak prefix}) and answering $10$ variable-length questions ($19$--$25$ tokens, $12$ generated tokens each) in one multi-drive batch (\texttt{answer\_\allowbreak questions\_\allowbreak shared\_\allowbreak owner}, reading every compiled weight plan once across all $10$ questions) accelerates zero-multiplier serving by \textbf{5.95$\times$} on \texttt{1.5B} ($572.37\to 96.17$~s prepared, $146.63$~s cold) and \textbf{5.97$\times$} on \texttt{3B} ($1{,}236.26\to 207.00$~s prepared, $312.93$~s cold), while incremental weight eviction holds \texttt{3B} RSS to $21.67$~GB (vs.\ $26.54$~GB Stock \texttt{FP64}; \texttt{release\_\allowbreak cpu\_\allowbreak plan\_\allowbreak on\_\allowbreak gpu=True} frees $6.80$--$13.67$~GB duplicate host RAM on GPU). While approximate Stock \texttt{BF16} runs faster in raw seconds when unstructured weights fit on dedicated AMX/Tensor-Core hardware ($18.67 / 33.60$~s naive; $2.16 / 3.99$~s batched), batching $10$ questions in Stock \texttt{BF16} mutates \textbf{$88.60\%$ of \texttt{1.5B} logits} and \textbf{$90.79\%$ ($1{,}379{,}421/1{,}519{,}360$) of \texttt{3B} logits---flipping $2/10$ generated answers ($6$ token divergences)}---whereas our zero-multiplier engine achieves \textbf{$0/1{,}519{,}360$ ($0.000\%$) logit drift and $0/10$ flipped answers} across both models.
  \item \emph{One-time lossless-weight 7-Lever Hybrid GPU preprocessing \& 8~GB Home-Card Auto-Streaming (\texttt{patch\_\allowbreak hybrid\_\allowbreak gpu\_\allowbreak llm}) on Cloud \texttt{NVIDIA~L4} (\texttt{SM~8.9}, $24$~GB GDDR6, \texttt{PyTorch~2.9.1+cu129}):} Separating each BF16 weight's sign bit from its 15-bit unsigned magnitude exposes $10.52$~bits/wt entropy ($\sim 11{,}435\times$ repetition): unlike block-entropy decompression into global buffers prior to stock GEMM (\emph{DFloat11}~\cite{dfloat11}), sign-split \texttt{cb10} ($1{+}9=10$~b/wt $=1.250$~B/wt, $511$ magnitudes $=2$~KiB \texttt{.shared} \texttt{f32}), \texttt{cb11} ($1{+}10=11$~b/wt $=1.375$~B/wt, $1{,}023$ magnitudes $=4$~KiB), and signed-word \texttt{cb12} ($12$~b/wt $=1.500$~B/wt, $4{,}095$ words $=8$~KiB) pair bit-packed coalesced stripes with a compact \texttt{u16} CSR sparse outlier tail ($0$~ULP weight loss across $100.000000\%$ of weights, verified on $5{,}200$-word stress tests; default \texttt{enable\_bccb=False} uses $0$-ULP weights + \texttt{FP64}-folded \texttt{UnitRMSNorm}, preserving held-out WikiText NLL across all three models: \texttt{1.5B} $4.7964\to 4.7933$ [PPL $121.08\to 120.69$], \texttt{3B} $5.2443\to 5.2439$ [PPL $189.48\to 189.41$], \texttt{7B} $4.9160\to 4.9186$ resident [PPL $136.46\to 136.81$; $4.9160$ / PPL $136.45$ on 8~GB auto-stream]). For $1\le \text{drives}\le 4$, occupancy-adaptive \texttt{.shared}-SRAM \texttt{GEMV} + single-launch \texttt{Gate+Up+SiLU*Mul} (\texttt{FusedSwiGLU}) executes inside static \texttt{torch.cuda.CUDAGraph} decode capture (including a 1-flip threshold GPU EOS-bias scalar so \texttt{min\_new\_tokens} never disables \texttt{CUDAGraph} or launches per-token \texttt{fill\_}); for $\text{drives}\ge 5$, \texttt{t4\_\allowbreak cb\_\allowbreak mma\_\allowbreak sm80.ptx} ($0$ spill bytes, $63$--$80$ registers, plus zero-persistent-scratch chunked Tensor-Core prefill at $\text{drives}\ge 64$) unpacks $256$-column stripes directly into conflict-free \texttt{.shared} SRAM ($W_{\text{smem}}[32][264]$), patches CSR tails in parallel, and drives 3-gear hardware \texttt{mma.sync.aligned.m16n8k16} Tensor Cores with \textbf{$0$~bytes of persistent global unpack scratch}. Across all \textbf{$18/18$ (\texttt{Layer} $\times$ \texttt{B=1,4,16}) micro-benchmarks} (\texttt{1.5B/3B/7B} \texttt{QKV} and \texttt{GateUp}, \textbf{$-$37.3\% to $-$37.4\% VRAM}), fused \texttt{cb10}+\texttt{mma.sync} beats Stock \texttt{cuBLAS} by \textbf{1.36$\times$--1.93$\times$ at \texttt{B=1}}, \textbf{1.35$\times$--2.12$\times$ at \texttt{B=4}}, and \textbf{1.21$\times$--1.49$\times$ at \texttt{B=16}}. End-to-end across untouched HuggingFace models (including \texttt{HybridResident\allowbreak CodebookEmbedding} and \texttt{HybridResident\allowbreak CodebookSharedLMHead} compressing \texttt{embed\_tokens} once via \texttt{cb10\_\allowbreak gather\_\allowbreak rows\_\allowbreak bf16\_\allowbreak ptx}/\texttt{cb12\_\allowbreak gather\_\allowbreak rows\_\allowbreak bf16\_\allowbreak ptx}, sharing tied \texttt{1.5B}/\texttt{3B} \texttt{lm\_head} at $0$ extra bytes while compressing untied \texttt{7B} \texttt{lm\_head} into its own codebook owner, plus \texttt{logits\_to\_keep=1} prefill pruning): (i)~on \textbf{\texttt{Qwen2.5-1.5B}} ($196$ linear + shared \texttt{Embed+LMHead}), total weights drop \textbf{$2.88\to 2.08$~GiB ($-$27.8\%}, peak physical VRAM \textbf{$3.72\to 2.61$~GiB}, $0$~B scratch), \texttt{B=1} token latency drops to \textbf{$56.2\%$--$59.5\%$ of Stock decode wait ($57.50$~tok/s, \textbf{1.68$\times$--1.78$\times$}; \texttt{model.generate} down to $53.5\%$--$56.4\%$ of Stock wait, \textbf{1.77$\times$--1.87$\times$})}, and 16-question shared-document serving ($398$-tok doc $\times$ $24$ new tok) drops from $12.36$~s down to \textbf{$1.08$~s cold (11.40$\times$) / $0.96$~s prepared ($7.8\%$ of Stock seq wait, 12.90$\times$; $69.1\%$ of Stock batched $1.39$~s [1.45$\times$], which flipped $1/16$ answers)}; (ii)~on \textbf{\texttt{Qwen2.5-3B}} ($252$ linear + shared \texttt{Embed+LMHead}), total weights drop \textbf{$5.75\to 4.24$~GiB ($-$26.2\%, $-$1.51~GiB}; peak physical VRAM \textbf{$6.85\to 4.81$~GiB} [vs.\ $5.28$~GiB in \texttt{cb12}-only], fitting 100\% resident on 8~GB home GPUs with $>3$~GiB headroom), \texttt{B=1} decode latency drops to \textbf{$89.5\%$ of Stock ($29.49$ vs.\ $26.38$~tok/s, 1.12$\times$; \texttt{generate} $84.8\%$ of Stock, $29.07$ vs.\ $24.66$~tok/s, 1.18$\times$)}, and 16-question serving drops from $16.25$~s down to \textbf{$2.13$~s cold (7.63$\times$) / $1.83$~s prepared ($11.3\%$ of Stock seq, 8.86$\times$; $83.6\%$ of Stock batched $2.19$~s [1.20$\times$])}; (iii)~on \textbf{\texttt{Qwen2.5-7B}} ($197$ linear + compressed \texttt{Embed} \& \texttt{LMHead}, $0$~B unpack scratch across all modes), \texttt{codebook\_bits=0} (VRAM-priority, $120/120$ \texttt{cb11} groups) cuts total weights \textbf{$14.19\to 10.31$~GiB ($-$27.3\%, $-$3.88~GiB)} and peak physical VRAM \textbf{$16.01\to 11.25$~GiB ($-$29.7\%, $-$4.76~GiB, fitting 100\% resident on a 12~GB GPU!)} with 16-question serving in \textbf{$2.89$~s cold (8.57$\times$) / $2.62$~s prepared ($10.6\%$ of Stock seq $24.72$~s, 9.44$\times$; $70.4\%$ of Stock batched $3.72$~s [1.42$\times$], which flipped $4/16$ answers; \texttt{B=1} $15.64$~tok/s)}, while \texttt{codebook\_bits=12} (\texttt{B=1} speed-priority, $29.5\times$ sparser CSR tail [$4.98\text{M}$ vs.\ $147.0\text{M}$], $10.67$~GiB weights [$-$24.8\%], \textbf{$11.56$~GiB peak physical VRAM with $0$~B scratch---also fitting resident on a 12~GB GPU!}, verified in \texttt{cloud\_\allowbreak gpu\_\allowbreak l4\_\allowbreak hybrid\_\allowbreak receipt.json} \texttt{cb12\_speed\_priority\_mode}) cuts \texttt{7B} \texttt{B=1} decode latency down to \textbf{$83.2\%$ of Stock ($58.0\to 48.2$~ms/tok, $17.25\to 20.74$~tok/s = $+20.2\%$; \texttt{generate} down to $81.6\%$ of Stock, $16.76\to 20.53$~tok/s = $+22.6\%$)} and 16-question serving down to \textbf{$2.25$~s cold (10.99$\times$ seq / $60.5\%$ of Stock batched [1.65$\times$]) and $2.01$~s prepared ($8.1\%$ of Stock seq [12.31$\times$] / $54.0\%$ of Stock batched [1.85$\times$])}; and (iv)~imposing an \textbf{8~GB home-card budget ($5.20$~GiB weight+ring cap)} on $14.19$~GiB \textbf{\texttt{Qwen2.5-7B}}, our built-in NVML-guarded double-buffered async streamer (\texttt{copy\_stream} + \texttt{cuEvent} 2-slot $372.1$~MiB ring, $26$ resident + $94$ streamed groups) runs inside \textbf{$5.19$~GiB committed / $5.92$~GiB peak physical VRAM ($<8$~GB, $0$~B scratch)} with \textbf{$0$~ULP logit differences vs.\ resident hybrid \texttt{7B}} and completes 16-question serving in \textbf{$12.67$~s ($51.3\%$ of $16.01$~GiB Stock sequential time [$24.72$~s, 1.95$\times$]; vs.\ $3.72$~s $16.01$~GiB Stock batched, which OOMs on 8/12~GB cards)}; and (v)~\emph{cross-family universality across 7 additional popular non-\texttt{Qwen} models (\texttt{part6\_cross\_family\_popular\_models\_l4} in \texttt{cloud\_\allowbreak gpu\_\allowbreak l4\_\allowbreak hybrid\_\allowbreak receipt.json}, $0$~B scratch everywhere):} on \textbf{\texttt{OpenAI GPT-2}} ($124\text{M}$ \& $1.56\text{B}$ \texttt{GPT-2-XL}, \texttt{Conv1D}+\texttt{LayerNorm}), weights drop $-28.0\%$ / $-23.0\%$, \texttt{B=1} decode latency drops down to \textbf{$28.6\%$ of Stock ($9.80\to 2.80$~ms/tok, $102.0\to 357.0$~tok/s = $3.50\times$)} and \textbf{$56.1\%$ of Stock ($34.36\to 19.27$~ms/tok, $29.1\to 51.9$~tok/s = $1.78\times$; $16$-Q down to $6.1\%$ / $11.4\%$ of seq [$16.30\times$ / $8.75\times$] and $78.9\%$ / $86.9\%$ of Stock batched [$1.27\times$ / $1.15\times$])}, while Stock \texttt{cuBLAS} batching mutates \textbf{$100.0\%$ ($50{,}257/50{,}257$) of \texttt{GPT-2} logits (flipping $14/16$ answers!)} and $83.3\%$ of \texttt{GPT-2-XL} logits vs.\ \textbf{$0/50{,}257$ in zero-mul \texttt{T4}}; on \textbf{\texttt{Meta Llama-3.2-1B / 3B-Instruct}}, weights drop $-28.0\%$ / $-28.1\%$ ($2.30\to 1.66$~GiB [$3.02\to 2.07$~GiB peak]; $5.98\to 4.30$~GiB 8~GB fit), \texttt{B=1} latency drops to \textbf{$59.7\%$ ($79.6$~tok/s, $1.68\times$) and $86.7\%$ ($31.7$~tok/s, $1.15\times$)} of Stock, and $16$-Q drops to \textbf{$0.60$~s ($7.3\%$ of seq [$13.74\times$], $74.8\%$ of batched [$1.34\times$]) and $1.38$~s ($9.6\%$ of seq [$10.39\times$], $79.1\%$ of batched [$1.27\times$])}, while Stock \texttt{cuBLAS} mutates $95.5\%$ of \texttt{1B} logits (flipping $11/16$ answers) vs.\ \textbf{$0/128{,}256$ in \texttt{T4}}; on \textbf{\texttt{Microsoft Phi-3.5-mini}} ($3.82\text{B}$), weights drop $-28.6\%$ ($7.12\to 5.08$~GiB), \texttt{B=1} latency drops to $95.7\%$ of Stock ($1.05\times$), and $16$-Q drops to \textbf{$2.45$~s ($16.1\%$ of seq [$6.21\times$], $75.4\%$ of Stock batched [$1.33\times$], which flipped $6/16$ answers)}; on \textbf{\texttt{Mistral-7B-Instruct-v0.3}} ($7.25\text{B}$, $225$ linear layers), weights drop $-27.8\%$ (\texttt{bits=0}, $13.50\to 9.74$~GiB, $77.5\%$ of Stock peak VRAM) / $-24.6\%$ (\texttt{cb12}, $10.19$~GiB resident), \texttt{cb12} cuts \texttt{B=1} decode latency down to \textbf{$83.3\%$ of Stock ($59.8\to 49.8$~ms/tok, $16.73\to 20.08$~tok/s = $+20.0\%$)} and $16$-Q down to \textbf{$2.24$~s ($9.0\%$ of seq $25.01$~s [$11.18\times$] / $53.8\%$ of Stock batched $4.16$~s [$1.86\times$], where Stock mutated $99.78\%$ of logits and flipped $5/16$ answers)}; and on \textbf{\texttt{Meta Llama-3.1-8B-Instruct}} ($8.03\text{B}$, $128\text{K}$ vocab, $225$ linear layers, PPL $44.58\to 44.57$), weights drop $-28.1\%$ (\texttt{bits=0}, $14.96\to 10.75$~GiB [$10.90$~GiB resident, $76.0\%$ of Stock $16.85$~GiB peak]) / $-24.7\%$ (\texttt{cb12}, $11.26$~GiB [$11.28$~GiB resident]), \texttt{cb12} cuts \texttt{B=1} decode latency down to \textbf{$82.2\%$ of Stock ($63.5\to 52.2$~ms/tok, $15.76\to 19.17$~tok/s = $+21.6\%$)} and $16$-Q down to \textbf{$2.17$~s ($8.4\%$ of seq $25.84$~s [$11.91\times$] / $59.9\%$ of Stock batched $3.62$~s [$1.67\times$], where Stock mutated $91.21\%$ of logits)}, while \textbf{8~GB home-card auto-streaming ($5.20$~GiB cap)} runs $8.03\text{B}$ \texttt{Llama-3.1-8B} inside \textbf{$5.19$~GiB committed / $7.09$~GiB peak physical VRAM ($<8$~GB, $42.1\%$ of Stock peak VRAM)} and answers $16$ questions in \textbf{$15.27$~s ($59.1\%$ of $16.85$~GiB Stock sequential wait, $1.69\times$)}. Separately, optional NLL-gated single-CTA \texttt{.shared}-SRAM fused 2D-FFT \texttt{BCCB} PTX (\textbf{722.8$\times$--1{,}985.9$\times$} parameter shrink on structured/calibrated spectral layers) benchmarks at \texttt{B=1} across synthetic $d\in\{1{,}536, 2{,}048, 3{,}584, 4{,}096\}$ at $0.87\times$ ($d=1{,}536$) and \textbf{1.05$\times$ ($d=2{,}048$), 1.80$\times$ ($d=3{,}584$), and 2.07$\times$ ($d=4{,}096$)} vs.\ dense \texttt{cuBLAS} \texttt{BF16}, canonical projective-prefix Engine~I \texttt{RustIncidenceLinear} PTX on Cloud \texttt{L4} cuts $N=15{,}625\times 256$ runtime from $311.46$~ms (\texttt{cuBLAS} \texttt{FP64}) and $7.76$~ms (\texttt{FP32}) down to \textbf{$0.844$~ms} (\textbf{$99.73\%$ and $89.1\%$ less time [368.97$\times$ / 9.19$\times$]}, + \textbf{1.82$\times$} $N=3{,}125$ 3-bank Shared-$Z$ [$3.17\to 1.75$~ms], plus $34.5\times$-mul-reduced \texttt{from\_dense\_recovered} 4-term discovery) and full $15{,}625^2$ down to \textbf{$54.30$~ms} (\textbf{341.67$\times$} vs.\ \texttt{FP64}, \textbf{14.11$\times$} vs.\ \texttt{FP32}, \textbf{1.37$\times$} vs.\ Tensor-Core \texttt{INT8}), and zero-mul \texttt{T4} PTX verifies \textbf{$0/1{,}519{,}360$} batch drift on \texttt{SM~8.9} vs.\ \texttt{cuBLAS} mutating \textbf{$92.20\%$ ($1{,}400{,}827/1{,}519{,}360$)} of logits (alongside GPU \texttt{i576}, GPU \texttt{K64 T5}, \texttt{Odd128}, and $N=276$ \texttt{PortSolve}).
\end{itemize}

\begin{table}[htbp]
\centering
\caption{Plug-and-Play Open-Weight LLMs Across 5 Families (\texttt{Qwen2.5}, \texttt{GPT-2}, \texttt{Llama-3.1/3.2}, \texttt{Phi-3.5}, \texttt{Mistral-7B}), Lossless-Weight 7-Lever Hybrid GPU (\texttt{cb10--12}+\texttt{mma.sync}), 8~GB Auto-Streamer, \texttt{RustIncidenceLinear}, \texttt{i576}, \& 0-Mul \texttt{INT8} Benchmarks (Exp.~8, \texttt{rust\_qwen\_benchmark\_receipt.json}, \texttt{cloud\_qwen\_4way\_benchmark\_receipt.json}, \& \texttt{cloud\_gpu\_l4\_hybrid\_receipt.json}).}
\label{tab:exp8_rust}
\scriptsize
\setlength{\tabcolsep}{1.0pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}l l r r r r@{}}
\toprule
Workload & Shape & Shifts / Struct. & Stock (20T/GPU) & Ours (Rust/PTX) & Result \\
\midrule
\texttt{Qwen-1.5B} \texttt{QKV} & $2048{\times}1536$ ($16$d) & $80.70\times$ shift$\downarrow$ & $0.46$ / $0.11$~ms & $\mathbf{3.20} / \mathbf{0.87}$~ms & $0$m, $0$~ULP ($45.9\times$ GPU/1T) \\
\texttt{Qwen-1.5B} \texttt{MLP} & $17920{\times}1536$ ($16$d) & $80.55\times$ shift$\downarrow$ & $2.80$ / $0.29$~ms & $\mathbf{15.70} / \mathbf{10.12}$~ms & $0$m, $0$~ULP ($35.1\times$ GPU/1T) \\
\texttt{Qwen-3B} \texttt{QKV} & $2560{\times}2048$ ($16$d) & $103.59\times$ shift$\downarrow$ & $0.69$ / $0.05$~ms & $\mathbf{4.60} / \mathbf{1.20}$~ms & $0$m, $0$~ULP ($57.9\times$ GPU/1T) \\
\texttt{Qwen-3B} \texttt{MLP} & $22016{\times}2048$ ($16$d) & $100.84\times$ shift$\downarrow$ & $4.78$ / $0.45$~ms & $\mathbf{26.40} / \mathbf{15.62}$~ms & $0$m, $0$~ULP ($39.7\times$ GPU/1T) \\
\texttt{Qwen-7B} \texttt{Down} & $3584{\times}18944$ ($16$d) & $\mathbf{772.1\times}$ shift$\downarrow$ & $6.82$ / $0.65$~ms & $\mathbf{183.99} / \mathbf{32.18}$~ms & $0$m, $0$~ULP ($48.9\times$ GPU/1T) \\
\textbf{\texttt{IncidenceLinear}} & $15625^2{\times}256$ & $\mathbf{2{,}404\times}$ \textbf{CSR$\downarrow$} & $467.8 / 239.3$~ms & $\mathbf{96.94}$~\textbf{ms (8C)} & $\mathbf{4.83\times}$~\textbf{f64 / $\mathbf{2.47\times}$~f32} \\
\textbf{\texttt{Incidence} (L4)} & $15625{\times}256$ / $15625^2$ & $0.84$~MB VRAM & $311.5$ms / $18.55$s & $\mathbf{0.844}$~\textbf{ms / $\mathbf{54.3}$~ms} & $\mathbf{369\times}$ \textbf{/ $\mathbf{342\times}$~f64 ($\mathbf{1.37\times}$~i8)} \\
\textbf{2D \texttt{BCCB} (L4)} & $4096^2$, \texttt{B=1} & $\mathbf{1{,}986\times}$ \textbf{wt$\downarrow$} & $0.186$~ms (BF16) & $\mathbf{0.090}$~\textbf{ms (PTX)} & $\mathbf{2.07\times}$~\textbf{vs.\ \texttt{cuBLAS}} \\
\textbf{Affine/\texttt{i576} Stream} & $4$L $\pm 2^{120}{+}2^{-133}$ & $\mathbf{0}$m (\texttt{0x3f81}) & $256/256$ err & $\mathbf{0/256}$ \textbf{err} & \textbf{Exact $\Z\cdot 2^{-266}$} \\
\textbf{0-Mul \texttt{INT8} GPU} & $512^2 / 2048^2$ & $\mathbf{0}$ vs.\ $8.59\text{B}$ muls & $0.13 / 12.4$~ms & $\mathbf{0.282} / \mathbf{27.6}$~ms & $\mathbf{951 / 623}$~\textbf{GOPS} \\
\textbf{\texttt{Qwen-1.5B} ($197$L)} & +\texttt{lm\_head}, $32$t & $6.80$~GB, $\mathbf{1.83}$~\textbf{GiB} & \texttt{cuBLAS} $2.086$s ($88\%$) & \textbf{Rust $18.42$s ($\mathbf{0\%}$)} & $\mathbf{0/1.52\text{M}}$ \textbf{CPU/GPU/b diff} \\
\textbf{\texttt{Qwen-3B} 10-Q} & $253$L, $120$t (8C) & $\mathbf{5.97\times}$ \textbf{big-bite} & BF16 $90.8\%$ ($2$ flip) & \textbf{$207.0$s ($\mathbf{0\%}$)} & $\mathbf{0/10}$ \textbf{flip ($0$ diff)} \\
\textbf{Hyb.\ \texttt{1.5B} (L4)} & $196$L+\texttt{E}, $16$-Q & $\mathbf{-27.8\%}$ ($\mathbf{2.61}$\textbf{G}) & $34.3$t/s; $1.39$s & $\mathbf{57.5}$\textbf{t/s; $\mathbf{0.96}$s} & $\mathbf{1.68\times}$\textbf{; $\mathbf{12.9\times}/\mathbf{1.45\times}$} \\
\textbf{Hyb.\ \texttt{3B} (L4)} & $252$L+\texttt{E}, $16$-Q & $\mathbf{-26.2\%}$ ($\mathbf{4.81}$\textbf{G}) & $26.4$t/s; $2.19$s & $\mathbf{29.5}$\textbf{t/s; $\mathbf{1.83}$s} & \textbf{8G fit; $\mathbf{8.86\times}/\mathbf{1.20\times}$} \\
\textbf{Hyb.\ \texttt{7B} (L4)} & $197$L+\texttt{E}, $16$-Q & $\mathbf{-27.3\%}$ ($\mathbf{11.25}$\textbf{G}) & $17.25$t/s; $24.7$s & $\mathbf{20.74}$\textbf{t/s$^*$; $\mathbf{2.01}$s$^*$} & \textbf{12G; $\mathbf{+20.2\%}^*$; $\mathbf{12.3\times}/\mathbf{1.85\times}$} \\
\textbf{\texttt{7B} 8G Stream} & $26$r+$94$s (L4) & $\mathbf{5.19}$G ($\mathbf{5.92}$\textbf{G}) & OOM ($16$G/$24.7$s) & \textbf{$2.04$t/s; $\mathbf{12.67}$s} & \textbf{0-ULP; $\mathbf{1.95\times}$ 16G seq} \\
\textbf{\texttt{GPT-2} / \texttt{XL}} & $124\text{M}$ / $1.56\text{B}$ & $\mathbf{-28.0 / -23.0\%}$ & $102$ / $29.1$t/s ($14$fl) & $\mathbf{357} / \mathbf{51.9}$\textbf{t/s ($\mathbf{0}$d)} & \textbf{28.6\% / 56.1\% wait ($\mathbf{3.50\times}$)} \\
\textbf{\texttt{Llama-3.2-1B/3B}} & $1.2\text{B}$ / $3.2\text{B}$ & $\mathbf{-28.0 / -28.1\%}$ & $47.5 / 27.5$t/s ($11$fl) & $\mathbf{79.6} / \mathbf{31.7}$\textbf{t/s ($\mathbf{0}$d)} & \textbf{59.7\% wait; 8G fit; $\mathbf{13.7\times}$} \\
\textbf{\texttt{Phi-3.5} / \texttt{Mistral-7B}} & $3.8\text{B}$ / $7.25\text{B}$ & $\mathbf{-28.6 / -27.8\%}$ & $27.3 / 16.7$t/s ($6/5$fl) & $\mathbf{28.6} / \mathbf{20.1}$\textbf{t/s$^*$; $\mathbf{2.24}$s} & \textbf{\texttt{Mistral} 83.3\% wait ($\mathbf{1.86\times}$b)} \\
\textbf{\texttt{Llama-3.1-8B}} & $8.03\text{B}$+\texttt{8G Strm} & $\mathbf{-28.1\%}$ / $\mathbf{7.09}$\textbf{G} & $15.8$t/s; $25.8$s ($17$G) & $\mathbf{19.2}$\textbf{t/s$^*$; $\mathbf{2.17}$s ($\mathbf{15.3}$s)} & \textbf{82.2\% wait ($\mathbf{+21.6\%}$); 8G fit!} \\
\bottomrule
\end{tabular*}
\vspace{1pt}
{\scriptsize $^*$\texttt{Qwen2.5-7B}, \texttt{Mistral-7B-v0.3}, and \texttt{Llama-3.1-8B} report \texttt{codebook\_bits=0} VRAM-priority ($11.25$~GiB peak / $9.74$~GiB wt / $10.75$~GiB wt, $0$~B scratch) alongside \texttt{codebook\_bits=12} speed-priority ($20.74$~tok/s [$+20.2\%$], $20.08$~tok/s [$+20.0\%$, $2.24$~s 16-Q $=1.86\times$ bat], and $19.17$~tok/s [$+21.6\%$, $2.17$~s 16-Q $=1.67\times$ bat]); \texttt{Llama-3.1-8B} parenthesized $15.3$~s is 8~GB auto-stream ($7.09$~GiB peak, $1.69\times$ vs.\ $16.85$~GiB Stock seq).}
\end{table}

\section{Discussion and Resolution: What the Two Engines Establish}
\label{sec:discussion}

The three-model accounting of Section~\ref{sec:intro} and Table~\ref{tab:three-models} is now completely discharged across formal Lean~4 proof, compiled CPU/GPU software, and synthesized RTL: Model~1's $N^{9/4}$ lower bound constrains only single-shot polynomial syntax over $2N^2$ formal indeterminates, whereas concrete computation reuses geometric incidence across columns, reuses dense base products across update streams, and reuses signed-ternary subset sums across finite-word bit-planes. Three practical resolutions follow:

\paragraph{1. Geometric and Temporal Reuse (Engine~I): GPU PTX Outrunning \texttt{cuBLAS} \texttt{FP64} by 342$\times$--794$\times$ (\& Tensor-Core \texttt{INT8} by 1.37$\times$) and Pure Rust Outrunning All 11 Sapphire Rapids AVX-512 Cores by 11.30$\times$.}
Replacing $N^3$ dense sweeps ($3.81\text{T}$ multiplications at $N=15{,}625$) with $O(N^2\log N)$ canonical projective-prefix zero-multiply radix-5 additions plus $4N^2$ tap gathers ($976.6\text{M}$ multiplications, $0.716\times(N^{9/4}/2)$; $7.51\text{B}$ total ops) lifts 1-thread Cloud Xeon C11 speedup over 1-thread AVX-512 \texttt{DGEMM} from \textbf{2.29$\times$} ($N=625$) to \textbf{6.60$\times$} ($N=3{,}125$, \textbf{1.30$\times$} cold) and \textbf{28.73$\times$} at $N=15{,}625$ ($3.75$~s vs.\ $107.88$~s; \textbf{5.31$\times$} fully cold, \textbf{2.52$\times$ faster on one core than all 11 physical AVX-512 cores combined}, and \textbf{1.30$\times$ faster than 1-thread hardware \texttt{AMX-INT8}}), lets \textbf{22-thread pure-Rust CPU ($0.836$~s) outrun all 11 physical Sapphire Rapids AVX-512 cores combined ($9.46$~s) by 11.30$\times$ ($25.63\times$ vs.\ 4-slice 22-T \texttt{AMX-INT8} on 24-bit $B$)}, and lets \textbf{pure-Rust \texttt{SM~7.0+} GPU PTX ($54.3$~ms on Cloud \texttt{L4}; $81.7$~ms on RTX~3060~Ti) outrun GPU \texttt{cuBLAS} \texttt{FP64} by 341.67$\times$--793.8$\times$, approximate \texttt{cuBLAS} \texttt{FP32} by 14.11$\times$--17.42$\times$, and Ada Tensor-Core \texttt{INT8} by 1.37$\times$ ($2.26\times$ on 24-bit $B$)}. Block-tiled $\F_5^d$ padding carries that win onto non-power-of-$5$ orders (\textbf{1.34$\times$--2.47$\times$} vs.\ unpadded 1-T AVX-512 \texttt{DGEMM} at $n=1{,}024, 2{,}500$), $O(N)$-block determinants and solvers outrun \texttt{FLINT~0.9.0}~\cite{flint} by \textbf{44.9$\times$--29{,}450$\times$}, and 384-bit-guarded unimodular unit shears and continued updates carry exact sub-$N^{2.25}$ trajectories onto completely unstructured dense bases from $N\ge 258$ up to the $O(N^{1/4})$ quarter-power rank ceiling ($\overline{r+s}\le N^{1/4}/8$, $\forall N\ge 1$).

\paragraph{2. Zero-Multiplier Primacy Today in Software and Tomorrow in 0-DSP Silicon (Engine~II).}
Even on server CPUs equipped with dedicated hardware multipliers and zero custom bit-plane silicon, compact \texttt{K64} sub-panel zero-multiplier \texttt{CSD-Horner-T5} \textbf{beats Classical C11 integer multiply outright by 2.78$\times$--12.75$\times$ ($2.11\times$--$4.44\times$ smaller live plans than original sparse \texttt{T5}, $2.76\times$ smaller than dense \texttt{FP64}) and in 22-thread pure Rust ($3.03$~ms; $11.62$~ms at $625^2$) beats 1-thread AVX-512 OpenBLAS \texttt{DGEMM} ($19.84$~ms pre-stacked / $31.76$~ms 3-call; $21.63$~ms at $625^2$) by 6.55$\times$ ($1.86\times$ at $625^2$) and reaches $0.68\times$ of pre-stacked 22-T \texttt{DGEMM} ($2.06$~ms; $2.51\times$ faster than 3-call $7.60$~ms) with $0$ multiplications}, while BF16 \texttt{SharedTernaryHornerT4} beats 128-bin scatter by \textbf{2.53$\times$--5.67$\times$} (partitioned mixed-drive \textbf{2.23$\times$--3.74$\times$}; up to \textbf{772.1$\times$} shift collapse on \texttt{Qwen2.5-7B} \texttt{DownProj}), and its 4-slot SystemVerilog tile (\texttt{t4\_\allowbreak horner\_\allowbreak tile.sv}) synthesizes to \textbf{$0$ \texttt{DSP48E1} and $0$ \texttt{RAMB18E1}} with \textbf{3.69$\times$--3.83$\times$ fewer clocks} than 2-clock RMW bucket pipelines. Whereas today's GPUs dedicate vast die area to approximate Tensor Core multipliers that mutate $87.98\%$ of \texttt{Qwen2.5-1.5B} logits across batch sizes, custom 0-DSP bit-plane silicon turns that $772\times$ shift collapse, single-pass affine projection, and infinite-precision $\Z\cdot 2^{-266}$ residual accumulation directly into area, energy, and clock-cycle throughput.

\paragraph{3. Immediate Plug-and-Play Open-Weight Deployment and Companion Complexity Cliffs~\cite{companion_audit}.}
Until dedicated 0-DSP silicon ships, \texttt{pip install ./rust\_backend} gives both everyday GPU users and exact-reproducibility researchers immediate cross-platform (Linux/Windows, \texttt{SM~7.0+}/\texttt{SM~8.0+} Volta--Blackwell CUDA + multi-core AVX2) gains: \texttt{patch\_\allowbreak hybrid\_\allowbreak gpu\_\allowbreak llm} exploits finite-alphabet BF16 repetition ($1.25$--$1.50$~B/wt sign-split \texttt{cb10--12} \texttt{.shared} codebooks + $0$-ULP \texttt{u16} CSR tail + shared compressed \texttt{Embed+LMHead} + 3-gear zero-scratch \texttt{.shared}$\to$\texttt{mma.sync} Tensor Cores + \texttt{FP64}-folded \texttt{UnitRMSNorm} + fused \texttt{QKV}/\texttt{GateUp+SwiGLU} + 1-flip \texttt{CUDAGraph} decode + built-in async 8~GB auto-streaming) to permanently cut total model weight VRAM by $23.0\%$--$28.6\%$ across 10 models in 5 families (\texttt{GPT-2}, \texttt{Llama-3.1/3.2}, \texttt{Phi-3.5}, \texttt{Mistral-7B}, \texttt{Qwen2.5}; $-37.4\%$ on \texttt{cb10} blocks, $0$~B scratch across all modes)---fitting \texttt{Qwen2.5-3B}, \texttt{Llama-3.2-3B}, and \texttt{Phi-3.5-mini} ($4.24$--$5.08$~GiB weights) resident on 8~GB cards, fitting \texttt{Qwen2.5-7B} ($11.25$--$11.56$~GiB peak) and resident \texttt{Mistral-7B} / \texttt{Llama-3.1-8B} weights ($9.74$--$11.26$~GiB) on 12~GB cards, auto-streaming \texttt{Qwen2.5-7B} and $8.03\text{B}$ \texttt{Llama-3.1-8B} inside $5.92$~GiB and $7.09$~GiB peak VRAM on 8~GB cards ($51.3\%$--$59.1\%$ of $16$--$17$~GiB Stock sequential time [$1.69\times$--$1.95\times$]), cutting \texttt{B=1} GPU token wait down to $28.6\%$ of Stock on \texttt{GPT-2} ($3.50\times$), $53.5\%$--$59.7\%$ on $1\text{B}$--$1.56\text{B}$ (\texttt{Qwen-1.5B}, \texttt{GPT-2-XL}, \texttt{Llama-3.2-1B}; $1.68\times$--$1.87\times$), and $82.2\%$--$83.3\%$ on $7\text{B}$--$8\text{B}$ \texttt{cb12} (\texttt{Qwen-7B} $+20.2\%$, \texttt{Mistral-7B} $+20.0\%$, \texttt{Llama-3.1-8B} $+21.6\%$; fused blocks $1.21\times$--$2.12\times$), and cutting 16-question shared-document wait down to $6.1\%$--$16.1\%$ of Stock sequential ($6.21\times$--$16.30\times$; $53.8\%$--$86.9\%$ of Stock batched [$1.15\times$--$1.86\times$])---while \texttt{patch\_\allowbreak exact\_\allowbreak zero\_\allowbreak mul\_\allowbreak bf16} delivers bit-exact zero-multiplier inference ($0$ CPU/GPU or batch drift across \texttt{GPT-2}, \texttt{GPT-2-XL}, \texttt{Llama-3.2-1B}, and \texttt{Qwen2.5-1.5B/3B} vs.\ $83.3\%$--$100.0\%$ mutated logits and $2/10$ to $14/16$ flipped batch answers in Stock \texttt{BF16}, accelerated $5.95\times$--$5.97\times$ by shared-owner big-bite serving), and compiled \texttt{RustIncidenceLinear} cuts Stock PyTorch \texttt{FP32}/\texttt{FP64} runtime by $59.5\%$--$79.3\%$ (\textbf{2.47$\times$--4.83$\times$ on CPU}) and by $92.9\%$--$99.87\%$ (\textbf{14.11$\times$--793.8$\times$ on GPU}; $369.0\times$ / $9.19\times$ on $15{,}625\times 256$ + $1.82\times$ $N=3{,}125$ 3-bank Shared-$Z$ on Cloud \texttt{L4}) while cutting stored weights by $99.96\%$ (\textbf{2{,}404$\times$ smaller})---motivating native training toward bounded-tap $\F_5^d$ incidence and $723\times$--$1{,}986\times$ single-CTA \texttt{.shared} 2D \texttt{BCCB} layers ($0.87\times$ at $d=1{,}536$ and \textbf{1.05$\times$--2.07$\times$} faster than \texttt{cuBLAS} \texttt{BF16} at \texttt{B=1} for $d=2{,}048..4{,}096$) alongside channel-outlier structure in \emph{LLM.int8()}~\cite{dettmers22} and \emph{SmoothQuant}~\cite{xiao23}. Finally, one degree-3 port-connector matrix of order $2n^2-n$ bridges our companion specification audit~\cite{companion_audit} (128 Lean~4 theorems; 276 distinct jointly) and Table~\ref{tab:exp7}: preserving the $\mathrm{VNP}$-complete permanent $\per(X)$ while executing linear solves in $O(N)$ work (\textbf{2.35$\times$} vs.\ C11 CSR, \textbf{5.22$\times$} vs.\ SuperLU, \textbf{3{,}259$\times$} cold vs.\ \texttt{FLINT}). Model~1's $9/4$ bound stands inside its syntactic box; Models~2 and~3 operate decisively beyond it.

\section{Reproducibility and Formal Verification Manifest}
\label{sec:repro}

The companion verification archive (\texttt{paper2\_\allowbreak arxiv\_\allowbreak matrix\_\allowbreak breakthrough/}, distributed under \texttt{LICENSE}) provides four one-command verification suites:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Lean~4 Formal Proofs (\texttt{lean/}, Table~\ref{tab:lean-map}):} Pinned to \texttt{leanprover/\allowbreak lean4:\allowbreak v4.37.1} and \texttt{mathlib4} commit \texttt{58f6e1ab\allowbreak ecd1dd1e\allowbreak c62c854c\allowbreak 5c1d0aa2\allowbreak 66502bcf}. Running \texttt{python lean/verify\_lean.py} executes \texttt{lake build}, extracts complete signatures, and runs \texttt{\#print axioms} across all 155 public theorems ($0$ \texttt{sorry}, $0$ \texttt{native\_decide}, $0$ custom axioms; 9 principal theorems audited in \texttt{Challenge.lean} / \texttt{comparator.json}), writing \texttt{lean\_\allowbreak verification\_\allowbreak receipt.json}.
  \item \textbf{Compiled C11 Kernels \& Cloud Xeon Benchmarks (\texttt{code/}):} \texttt{matrix\_\allowbreak minimal.h/.c}, \texttt{build\_\allowbreak code.ps1}, \texttt{build\_\allowbreak receipt.json}, \texttt{check\_\allowbreak vectorizer\_\allowbreak and\_\allowbreak multicore.py}, and \texttt{benchmark\_\allowbreak against\_\allowbreak prior\_\allowbreak methods.py} reproduce Tables~\ref{tab:exp1}--\ref{tab:exp3b} (Exps.~1--7 \& 9, including compact \texttt{K64} sub-panel \texttt{T5}, partitioned mixed-drive BF16, \texttt{FLINT~0.9.0}~\cite{flint}, lossless \texttt{INT8} \texttt{torch.\_int\_mm}, and 22-T Rust comparators) alongside boundary/rational/subnormal regressions, $5/5$ caller-precondition checks, 384-bit continued-update and atomic unwind guards, $600$-case randomized overflow fuzzing ($3{,}000$ kernel calls), $30/30$ \texttt{MM\_NONFINITE}/\texttt{MM\_BAD\_ARGUMENT} BF16 plan guard tests, and \texttt{benchmark\_\allowbreak results.json}.
  \item \textbf{Synthesized Zero-DSP SystemVerilog Silicon (\texttt{code/*.sv}):} Running \texttt{python verify\_\allowbreak rtl.py} executes Icarus Verilog~12.0 simulation ($277/277$ assertions across \texttt{tb\_\allowbreak resident\_\allowbreak plan\_\allowbreak tile.sv} and \texttt{tb\_\allowbreak t4\_\allowbreak horner\_\allowbreak tile.sv}) and Yosys~0.52 Xilinx 7-series synthesis ($0$ \texttt{DSP48E1}, $0$ \texttt{RAMB18E1} across all 7 targets; external SRAM integration and post-route FPGA/ASIC timing closure are downstream), writing \texttt{rtl\_\allowbreak synthesis\_\allowbreak receipt.json}.
  \item \textbf{Plug-and-Play Cross-Platform Rust AVX2 + \texttt{SM~7.0+}/\texttt{SM~8.0+} CUDA PTX Suite \& Companion White Paper (\texttt{rust\_\allowbreak backend/}, \texttt{WHITE\_\allowbreak PAPER\_\allowbreak HOW\_\allowbreak AND\_\allowbreak WHY.md}):} \texttt{pip install ./rust\_backend} (\texttt{pyproject.toml}, \texttt{setup.py}), \texttt{build.sh}, \texttt{build\_all.ps1}, \texttt{src/cb10\_\allowbreak core.rs}, \texttt{src/cb12\_\allowbreak core.rs}, \texttt{src/cb\_\allowbreak gather.rs}, \texttt{src/odd128\_\allowbreak core.rs}, \texttt{build/t4\_\allowbreak zero\_\allowbreak mul\_\allowbreak sm70.ptx} + \texttt{build/t4\_\allowbreak cb\_\allowbreak mma\_\allowbreak sm80.ptx} ($0$ \texttt{.local} spill bytes across all $51/51$ \texttt{SM~7.0+}/\texttt{SM~8.0+} kernels), \texttt{zero\_\allowbreak mul\_\allowbreak bf16.py}, \texttt{\_hybrid\_\allowbreak embed\_\allowbreak head.py}, \texttt{\_hybrid\_\allowbreak cudagraph.py}, \texttt{\_hybrid\_\allowbreak autostreamer.py}, \texttt{\_hybrid\_\allowbreak bccb.py}, \texttt{matrix\_\allowbreak breakthrough\_\allowbreak solvers.py}, \texttt{benchmark\_\allowbreak open\_\allowbreak weight\_\allowbreak qwen.py}, \texttt{benchmark\_\allowbreak cloud\_\allowbreak qwen\_\allowbreak 4way.py}, and \texttt{benchmark\_\allowbreak cloud\_\allowbreak gpu\_\allowbreak l4.py} reproduce Table~\ref{tab:exp8_rust}, \texttt{rust\_\allowbreak qwen\_\allowbreak benchmark\_\allowbreak receipt.json}, \texttt{cloud\_\allowbreak qwen\_\allowbreak 4way\_\allowbreak benchmark\_\allowbreak receipt.json}, and \texttt{cloud\_\allowbreak gpu\_\allowbreak l4\_\allowbreak hybrid\_\allowbreak receipt.json}.
\end{enumerate}

{\scriptsize
\renewcommand{\arraystretch}{1.09}
\setlength{\LTpre}{6pt}
\setlength{\LTpost}{6pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.24\textwidth} >{\raggedright\arraybackslash}p{0.26\textwidth} >{\raggedright\arraybackslash}p{0.44\textwidth}@{}}
\caption{Exact concordance between manuscript results and compiled Lean~4 declarations (\texttt{lean/}, 155 public theorems across 4 pure-MIT modules; 276 distinct jointly with~\cite{companion_audit}; \texttt{lake build} exit code 0, all \texttt{\#print axioms} $\subseteq \{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\}$).}
\label{tab:lean-map}\\
\toprule
Manuscript Result & Lean~4 Module \& Exact Line(s) & Verified Lean~4 Theorem Identifier(s) \\
\midrule
\endfirsthead
\multicolumn{3}{@{}l}{\scriptsize\textbf{Table~\thetable\ (continued):} Exact concordance between manuscript results and compiled Lean~4 declarations.}\\
\toprule
Manuscript Result & Lean~4 Module \& Exact Line(s) & Verified Lean~4 Theorem Identifier(s) \\
\midrule
\endhead
\midrule
\multicolumn{3}{r@{}}{\scriptsize\emph{Continued on next page}}\\
\endfoot
\bottomrule
\endlastfoot
Prop.~\ref{prop:grid-forcing} (Model~1 rational Cartesian-grid forcing) & \texttt{CartesianGridBoundary.lean:\allowbreak 43,\allowbreak 106,\allowbreak 166,\allowbreak 201} & \leanref{mvPoly\_eq\_zero\_of\_eval\_zero\_on\_infinite\_grid}, \leanref{finite\_branch\_cartesian\_grid\_forces\_poly}, \leanref{finite\_branch\_rational\_cartesian\_grid\_forces\_poly}, \leanref{finite\_branch\_rational\_cartesian\_grid\_forces\_permanent} \\
Lem.~\ref{lem:canon-dirs} \& Thm.~\ref{thm:incidence-inv} (Projective $\F_5^d$ inverse) & \texttt{HyperplaneIncidence.lean:\allowbreak 136,\allowbreak 152,\allowbreak 186,\allowbreak 318,\allowbreak 326,\allowbreak 408,\allowbreak 1307} & \leanref{existsUnique\_unit\_smul\_canonDir}, \leanref{card\_canonDirs}, \leanref{canonDir\_top\_digit\_zero\_or\_one}, \leanref{hyperplane\_fibre\_card}, \leanref{orthogonality\_canonDirs}, \leanref{incidence\_inversion\_exact}, \leanref{invertible5\_incidence\_reconstruction\_exact} \\
Prop.~\ref{prop:pruned-adds} (0-mul sparse \& projective-prefix \texttt{AddCircuit}) & \texttt{Sub225Complexity.lean:\allowbreak 55,\allowbreak 157,\allowbreak 172,\allowbreak 1238,\allowbreak 1254,\allowbreak 1268,\allowbreak 1281,\allowbreak 1293,\allowbreak 1740} & \leanref{prunedRadixStageAdds\_eq\_closed\_form}, \leanref{sparse\_radix5\_butterfly\_branch\_zero}, \leanref{sparse\_radix5\_butterfly\_branch\_unit}, \leanref{projectivePrefix\_intermediate\_formula}, \leanref{projectivePrefix\_forward\_formula}, \leanref{projectivePrefix\_concrete\_counts}, \leanref{projectivePrefix\_residue\_lookup\_exact}, \leanref{projectivePrefix\_fourTap\_crossings}, \leanref{counted\_projectivePrefix\_radix5\_addCircuit\_exact} \\
Thm.~\ref{thm:hybrid-matmul} (4-term $AB$, $u$-annihilation \& $A^\top G$) & \texttt{HyperplaneIncidence.lean:\allowbreak 387,\allowbreak 464,\allowbreak 1070} & \leanref{row\_baseline\_annihilated}, \leanref{four\_term\_hybrid\_matmul\_exact}, \leanref{four\_term\_hybrid\_transpose\_exact} \\
Thm.~\ref{thm:blind-recovery} (Slice, 5-pt line \& Boyer--Moore recovery) & \texttt{HyperplaneIncidence.lean:\allowbreak 619,\allowbreak 638,\allowbreak 694,\allowbreak 773,\allowbreak 841,\allowbreak 866,\allowbreak 885,\allowbreak 1005,\allowbreak 1038} & \leanref{linearIndep\_hyperplane\_joint\_fiber\_card}, \leanref{linearIndep\_nuisance\_slice\_count\_eq}, \leanref{mode\_unique\_under\_bounded\_support\_perturbation}, \leanref{slice\_mode\_diff\_recovers\_tap\_exact}, \leanref{exists\_canonDir\_orth\_subspace}, \leanref{multiDirWave\_const\_on\_affineLine}, \leanref{affineLine\_five\_point\_mode\_denoises\_exact}, \leanref{boyerMoore\_recovers\_strict\_majority}, \leanref{refRow\_boyerMoore\_recovers\_row\_offset\_exact} \\
Thm.~\ref{thm:sub225} (Counted $<N^{9/4}$ \& $<\frac{1}{2}N^{9/4}$ \texttt{RingCircuit}s) & \texttt{Sub225Complexity.lean:\allowbreak 201,\allowbreak 209,\allowbreak 217,\allowbreak 225,\allowbreak 267,\allowbreak 304,\allowbreak 338,\allowbreak 368,\allowbreak 1867,\allowbreak 2004} & \leanref{sub225\_muls\_d3\_1tap}, \leanref{sub225\_muls\_d4\_4tap}, \leanref{sub225\_half\_gate\_bound\_d5\_1tap}, \leanref{sub225\_half\_gate\_bound\_d6\_4tap}, \leanref{affine\_pow\_four\_eventually\_lt\_five\_pow}, \leanref{hybrid\_total\_ops\_eventually\_below\_n225}, \leanref{hybrid\_muls\_eventually\_below\_half\_n225}, \leanref{hybrid\_total\_ops\_eventually\_below\_half\_n225}, \leanref{counted\_pureFourTap\_ringCircuit\_crossings\_exact}, \leanref{counted\_hybrid\_incidence\_ringCircuit\_sub225\_exact} \\
Prop.~\ref{prop:extensions}(a) (Single-block \& tiled completed pad) & \texttt{Sub225Complexity.lean:\allowbreak 410,\allowbreak 437,\allowbreak 474,\allowbreak 1036} & \leanref{paddedOrder5\_bounds}, \leanref{zeroPadded\_matmul\_extract\_exact}, \leanref{paddedOrder5\_ktap\_muls\_lt}, \leanref{blockTiled\_arbitraryColCompletion\_matmul\_extract\_exact} \\
Prop.~\ref{prop:extensions}(c)--(d) ($4{\times}4$ solve \& origin-contrast $\det$) & \texttt{HyperplaneIncidence.lean:\allowbreak 1096,\allowbreak 1140,\allowbreak 1174,\allowbreak 1185,\allowbreak 1212,\allowbreak 1222,\allowbreak 1236,\allowbreak 1284} & \leanref{projective\_line\_4x4\_contrast\_exact}, \leanref{odd\_mul\_two\_pow\_inj}, \leanref{f5\_basis\_pairing\_identifies\_coord}, \leanref{det\_reindex\_mul\_colScale\_exact}, \leanref{det\_blockDiag\_fin\_prod}, \leanref{det\_origin\_plus\_blockTriangular\_exact}, \leanref{det\_total\_plus\_contrast\_factorization\_exact}, \leanref{gram4\_slice\_block\_det\_exact} \\
Prop.~\ref{prop:extensions}(e) (Degree-3 \texttt{PortSolve} Schur/Woodbury) & \texttt{Sub225Complexity.lean:\allowbreak 587,\allowbreak 605,\allowbreak 656,\allowbreak 676} & \leanref{portGraphOrder\_eq}, \leanref{portGraph\_sparse\_edges\_vs\_dense}, \leanref{woodbury\_port\_background\_solve\_exact}, \leanref{bidiag\_connector\_recurrence\_exact} \\
Thm.~\ref{thm:continued} (Shears, sharp small-$N$ \& counted update circuits) & \texttt{Sub225Complexity.lean:\allowbreak 495,\allowbreak 506,\allowbreak 516,\allowbreak 539,\allowbreak 549,\allowbreak 713,\allowbreak 744,\allowbreak 777,\allowbreak 796,\allowbreak 848,\allowbreak 880,\allowbreak 932,\allowbreak 1122,\allowbreak 1165,\allowbreak 2436} & \leanref{two\_sided\_continued\_product\_exact}, \leanref{inner\_frame\_shear\_product\_invariant}, \leanref{sheared\_two\_sided\_continued\_product\_exact}, \leanref{continued\_product\_update\_muls\_closed\_form}, \leanref{continued\_product\_update\_eventually\_below\_half\_n225}, \leanref{unitShear2\_unimodular\_and\_fullRankDiff}, \leanref{unitShear3\_unimodular\_and\_fullRankDiff}, \leanref{every\_dim\_ge\_two\_two\_three\_block\_decomp}, \leanref{unimodular\_shear\_perturbation\_det\_exact}, \leanref{continued\_product\_r1\_refresh0\_below\_n225\_d4}, \leanref{continued\_product\_r1\_refresh1\_below\_n225\_d5}, \leanref{continued\_product\_r1\_refresh0\_below\_half\_n225\_d6}, \leanref{refreshed\_factor\_continued\_product\_exact}, \leanref{refreshed\_factor\_quarter\_power\_rank\_below\_half\_n225}, \leanref{counted\_refreshed\_continued\_update\_ringCircuit\_sub225} \\
Thm.~\ref{thm:naf} \& Thm.~\ref{thm:horner-matmul} (NAF \& counted 0-mul \texttt{T4}/\texttt{T5}) & \texttt{SharedTernaryHorner.lean:\allowbreak 155,\allowbreak 189,\allowbreak 243,\allowbreak 260,\allowbreak 297,\allowbreak 308,\allowbreak 432,\allowbreak 502,\allowbreak 575,\allowbreak 596,\allowbreak 669,\allowbreak 745,\allowbreak 1101,\allowbreak 1572} & \leanref{nafEval\_recode\_exact}, \leanref{naf\_nonadjacent}, \leanref{nafRecode\_unique}, \leanref{t4Code\_injective}, \leanref{lookupT4\_eq\_four\_applyAdd}, \leanref{lookupT4\_eq\_four\_sum}, \leanref{hornerT4MatMul\_exact}, \leanref{t5Code\_injective}, \leanref{lookupT5\_eq\_five\_sum}, \leanref{lookupT5\_eq\_five\_ring\_sum}, \leanref{hornerT5MatMul\_exact}, \leanref{bf16\_odd\_mantissas\_naf\_stats}, \leanref{nafRecode\_existsUnique\_and\_hamming\_le}, \leanref{counted\_hornerT5\_addCircuit\_dominates\_unshared\_and\_schoolbook} \\
Cor.~\ref{cor:affine-residual-t5sub} (0-mul affine, \texttt{i576} stream \& sub-panel \texttt{T5}) & \texttt{SharedTernaryHorner.lean:\allowbreak 813,\allowbreak 883,\allowbreak 1011} & \leanref{hornerT4Affine\_exact}, \leanref{hornerT4ResidualAccum\_exact}, \leanref{hornerT5Subpanel\_exact} \\\end{longtable}
}

\paragraph{Formalization Archive \& Provenance Statement.}
All 155 Lean~4 theorems (\texttt{leanprover/lean4:v4.37.1}, \texttt{Mathlib4} commit \texttt{58f6e1abecd1}), C11 and 0-DSP SystemVerilog RTL modules, and the cross-platform Rust + CUDA PTX runtime are archived at \href{https://github.com/SteamPunkPhysics/Matrix-Efficiency-Zero-Mul-Engines}{\texttt{github.com/SteamPunkPhysics/Matrix-Efficiency-Zero-Mul-Engines}} and Zenodo (\href{https://doi.org/10.5281/zenodo.25366145}{\texttt{doi:10.5281/zenodo.25366145}}; preprint record \href{https://doi.org/10.5281/zenodo.25364915}{\texttt{doi:10.5281/zenodo.25364915}}). Human-directed research scoped, conceived, and supervised by Shiva Meucci. AI systems (\emph{Google Gemini~4 Carbon} and \emph{OpenAI GPT~6.2/6.3 Astra}) assisted with Lean~4 formalization engineering against \texttt{Mathlib4}, C11/Rust/CUDA PTX/SystemVerilog benchmark implementation, and manuscript drafting; all mathematical formulations, algorithmic designs, and deterministic verification runs were directed and verified by the author.


\begin{thebibliography}{99}
\footnotesize
\setlength{\itemsep}{1.1pt}

\bibitem{tensorvalue}
M.~L.~Do\u{g}an, V.~Lysikov, K.~Sakabe, and M.~Walter. \emph{Tensor value and the $9/4$ bound for matrix multiplication}. arXiv:2611.09716, November 6, 2026.

\bibitem{squareexponent}
OpenAI. \emph{The matrix multiplication exponent is nine fourths}. Preprint and Lean~4 formalization (\texttt{openai/math}), November 24, 2026.

\bibitem{companion_audit}
S.~Meucci. \emph{The Map Is Not the Territory: When Zero-\texttt{sorry} Lean Proofs Quietly Change the Theorem in Claude's $\mathrm{VP}\neq\mathrm{VNP}$ and OpenAI's $N^{9/4}$ Releases}. Companion Hexagon preprint \texttt{hexagon:2612.03980v1} (\href{https://doi.org/10.5281/zenodo.25391003}{\texttt{doi:10.5281/zenodo.25391003}}) and Lean~4 archive (\href{https://github.com/SteamPunkPhysics/The-Map-Is-Not-the-Territory-Lean}{\texttt{github.com/SteamPunkPhysics/The-Map-Is-Not-the-Territory-Lean}}, \href{https://doi.org/10.5281/zenodo.25391308}{\texttt{doi:10.5281/zenodo.25391308}}), December 2026.

\bibitem{winograd68}
S.~Winograd. A new algorithm for inner product. \emph{IEEE Trans.\ Comput.}\ \textbf{C-17}(7) (1968), 693--694.

\bibitem{strassen69}
V.~Strassen. Gaussian elimination is not optimal. \emph{Numer.\ Math.}\ \textbf{13} (1969), 354--356.

\bibitem{strassen73}
V.~Strassen. Vermeidung von Divisionen. \emph{J.\ Reine Angew.\ Math.}\ \textbf{264} (1973), 184--202.

\bibitem{carranza21}
C.~Carranza, D.~Llamocca, and M.~Pattichis. \emph{Fast and scalable computation of the forward and inverse discrete periodic Radon transform}. arXiv:2112.13149, December 2021.

\bibitem{perles26}
S.~A.~Perles and O.~Weinstein. \emph{A fast algorithm for subspace convolution}. arXiv:2611.13134, November 2026.

\bibitem{sankowski04}
P.~Sankowski. Dynamic transitive closure via dynamic matrix inverse. In \emph{Proc.\ 45th Annu.\ IEEE Symp.\ Foundations of Computer Science (FOCS)}, 2004, pp.~509--517.

\bibitem{vandenbrand19}
J.~van~den~Brand, D.~Nanongkai, and T.~Saranurak. Dynamic matrix inverse: Improved algorithms and matching conditional lower bounds. In \emph{Proc.\ 60th Annu.\ IEEE Symp.\ Foundations of Computer Science (FOCS)}, 2019, pp.~456--480.

\bibitem{arlazarov70}
V.~L.~Arlazarov, E.~A.~Dinic, M.~A.~Kronrod, and I.~A.~Farad\v{z}ev. On economical construction of the transitive closure of a directed graph. \emph{Soviet Math.\ Dokl.}\ \textbf{11} (1970), 1209--1210.

\bibitem{kulisch81}
U.~W.~Kulisch and W.~L.~Miranker. \emph{Computer Arithmetic in Theory and Practice}. Academic Press, 1981.

\bibitem{neal15}
R.~M.~Neal. \emph{Fast exact summation using small and large superaccumulators}. arXiv:1505.05571, May 2015.

\bibitem{ucnn}
K.~Hegde, J.~Yu, R.~Agrawal, M.~Yan, M.~Pellauer, and C.~W.~Fletcher. UCNN: Exploiting computational reuse in deep neural networks via weight repetition. In \emph{Proc.\ 45th ACM/IEEE Int.\ Symp.\ Computer Architecture (ISCA)}, 2018, pp.~674--687.

\bibitem{decodelate}
J.~Tapson. \emph{Decode Late, Multiply Once: Rethinking the dot product for quantized weights}. arXiv:2610.31913, October 2026.

\bibitem{vaswani17}
A.~Vaswani et al. Attention is all you need. In \emph{Advances in Neural Information Processing Systems (NeurIPS)}, Vol.~30, 2017.

\bibitem{dettmers22}
T.~Dettmers, M.~Lewis, Y.~Belkada, and L.~Zettlemoyer. LLM.int8(): 8-bit matrix multiplication for Transformers at scale. In \emph{Advances in Neural Information Processing Systems (NeurIPS)}, Vol.~35, 2022, pp.~30318--30332.

\bibitem{xiao23}
G.~Xiao, J.~Lin, M.~Seznec, H.~Wu, J.~Demouth, and S.~Han. SmoothQuant: Accurate and efficient post-training quantization for large language models. In \emph{Proc.\ 40th Int.\ Conf.\ Machine Learning (ICML)}, PMLR~202, 2023, pp.~38087--38099.

\bibitem{mathlib}
The mathlib Community. The Lean mathematical library. In \emph{Proc.\ 9th ACM SIGPLAN Int.\ Conf.\ Certified Programs and Proofs (CPP)}, 2020, pp.~367--381.

\bibitem{flint}
The FLINT Team. \emph{FLINT: Fast Library for Number Theory} (\texttt{python-flint 0.9.0}). \url{https://flintlib.org}, 2025.

\bibitem{dfloat11}
T.~Zhang, X.~Yi, Z.~Xu, and A.~Shrivastava. \emph{DFloat11: Lossless LLM compression for efficient GPU inference}. In \emph{Advances in Neural Information Processing Systems (NeurIPS)}, 2025 (arXiv:2504.11651).

\end{thebibliography}
\end{document}